\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage[section]{algorithm}
\usepackage{algpseudocode}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}

\definecolor{figblue}{RGB}{229,238,247}
\definecolor{figgreen}{RGB}{228,240,233}
\definecolor{figamber}{RGB}{249,237,217}
\definecolor{figgray}{RGB}{242,243,245}
\definecolor{figink}{RGB}{45,55,66}
\tikzset{
  fbox/.style={draw=figink,rounded corners=1.5pt,fill=figgray,
    align=center,inner sep=5pt,minimum height=8mm,font=\small},
  fdata/.style={fbox,fill=figblue},
  fnew/.style={fbox,fill=figgreen},
  fedge/.style={-{Latex[length=2.2mm,width=1.5mm]},draw=figink,line width=.65pt},
  fwire/.style={draw=figink,line width=.65pt},
  fgate/.style={draw=figink,fill=figblue,line width=.65pt},
  fprocess/.style={fgate,fill=figgreen},
  ftext/.style={font=\small,align=center,text=figink},
  flabel/.style={font=\footnotesize,align=center,text=figink},
  fcell/.style={draw=figink,line width=.35pt}
}
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\algrenewcommand\algorithmicensure{\textbf{Output:}}
\usepackage{needspace}
\usepackage{flafter}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\ket}[1]{\lvert #1\rangle}

\usepackage{quantikz}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\SYT}{SYT}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\polylog}{polylog}

\setlist[enumerate]{itemsep=3pt,topsep=5pt,leftmargin=*}
\setlist[itemize]{itemsep=3pt,topsep=5pt,leftmargin=*}
\hypersetup{pdftitle={The symmetric group QFT and the Schur transform via matrix multiplication},pdfsubject={Reorganized manuscript}}
\title{Quantum Fourier Transform over Symmetric Groups \\ via Matrix Multiplication}
\author{}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We present a matrix multiplication-based implementation for the quantum Fourier transform over symmetric groups in $O(n^{\omega/2 + \gamma})$ gates for any constant $\gamma > 0$, where $\omega = 9/4$ is the matrix multiplication exponent. 
For inputs whose Fourier support is restricted to Young diagrams
with at most $w$ columns, the gate complexity can be improved to
$\widetilde{O}(n\min\{w,\sqrt{n}\}^{\omega-2+\gamma})$.
% A width bound $w$ further improves this to $O(n \min\{w, \sqrt{n}\}^{\omega-2+\gamma})$. 
Furthermore, this yields a quantum Schur transform on $(\mathbb{C}^d)^{\otimes n}$ in $\widetilde{O}(n \log d + n \min\{d, \sqrt{n}\}^{\omega - 2 + \gamma})$ gates. 
\end{abstract}

\section{Introduction}\label{sec:introduction}

The quantum Fourier transform (QFT) is one of the fundamental
primitives in quantum computation, playing a central role in
Shor's algorithms for factoring and discrete logarithms~\cite{Sho97}.
While efficient QFT circuits are well understood for abelian groups,
their construction for nonabelian groups is considerably more
challenging. In 1997, Beals~\cite{Bea97} gave the first
polynomial-time quantum algorithm for the Fourier transform over
the symmetric group $S_n$. Recent works have shown its gate
complexity to $\widetilde{O}(n^3)$~\cite{BGO26} (where they also presented an implementation with $\widetilde{O}(n^{7/2})$ gates based on \cite{KS16}) and subsequently improved
to $\widetilde{O}(n^{5/2})$~\cite{RRZ26}.

The Schur transform is another fundamental primitive in quantum
information theory. Based on Schur--Weyl duality, it simultaneously
decomposes the actions of the symmetric and unitary groups on
$(\mathbb{C}^d)^{\otimes n}$. It has applications to quantum
spectrum estimation, quantum hypothesis testing, and quantum
communication. Bacon, Chuang, and Harrow~\cite{BCH06,BCH07}
gave the first efficient quantum circuits for the Schur transform.
Krovi~\cite{Kro19} proposed an alternative construction based on
the representation theory of the symmetric group, which was
subsequently developed by Burchardt et al.~\cite{BFG25}.

In this work, we develop a recursive construction for both
transforms that relates their gate complexity to the exponent
of matrix multiplication. Our main result is the following.

\subsection{Main Result}

\begin{theorem}\label{thm:main}
Let $\omega$ be the exponent of matrix multiplication over
$\mathbb{Q}$. For every fixed $\tau>\omega$ and
$0<\varepsilon<1$, the following quantum transforms can be
implemented with error at most $\varepsilon$:

\begin{enumerate}
    \item \textbf{Quantum Fourier transform.}
    The quantum Fourier transform over the symmetric group $S_n$
    in Young's orthogonal basis can be implemented using   $\widetilde{O}\bigl(n^{\tau/2}\bigr)$~\footnote{Here $\widetilde{O}$ suppresses factors polylogarithmic
in $n/\varepsilon$.}
    one- and two-qubit gates. 
    
    If the Fourier support is restricted
    to Young diagrams with at most $w$ rows (or, alternatively,
    at most $w$ columns), the gate complexity improves to
   $ \widetilde{O}\bigl(
            n\min\{w,\sqrt{n}\}^{\tau-2}
        \bigr)$.

    \item \textbf{Schur transform.}
    The Schur transform on $n$ qudits of local dimension $d$
    in the Gelfand--Tsetlin basis can be implemented using
    $ \widetilde{O}\bigl(
            n\log d+n\min\{d,\sqrt{n}\}^{\tau-2}
        \bigr)$
    one- and two-qubit gates.
\end{enumerate}
\end{theorem}

Using the matrix multiplication bound of Lemma~\ref{lem:rational-identity},
we may take $\tau$ arbitrarily close to $9/4$. Thus, for every
fixed $\eta>0$, the QFT over $S_n$ can be implemented using
$\widetilde{O}_\eta(n^{9/8+\eta})$ gates, and the Schur transform
using $\widetilde{O}_\eta\bigl(
        n\log d+n\min\{d,\sqrt{n}\}^{1/4+\eta}
    \bigr)$
gates.

\section*{Acknowledgment}
This work was developed with the assistance of GPT-6.2 Astra and
GPT-6.3 Astra. Through discussions with these models, we identified
a connection between matrix multiplication and both the quantum
Fourier transform over symmetric groups and the quantum Schur
transform. This led us to investigate whether recent advances in
matrix multiplication could improve the gate complexity of both
transforms.

During the preparation of this manuscript, we became aware of
a very recent preprint by Stemen~\cite{Ste26}, which reports a quantum
Fourier transform over $S_n$ using $\widetilde{O}(n^{3/2})$ gates.

All the theorems in this paper have been formalized in Lean with
the assistance of GPT-6.3 Astra. The Lean formalization is
available at \url{https://github.com/MinboGaoTHU/fourier-schur-lean}.

% Source component: 02_model.tex

\section{Preliminaries}\label{sec:model}

\begin{definition}[Circuit model]\label{def:circuit-model}
We count arbitrary one- and two-qubit unitary gates on arbitrary wires, including arithmetic, routing, controls and uncomputation. Inputs are explicitly encoded binary registers; no memory oracles, measurements or external random bits are used. For fixed exponents, a classical algorithm generates the gate list and $p$-bit descriptions in time polynomial in its size, $p$, and the parameter bit lengths. Ancillas start at zero. A circuit $U$ implements an isometry $V$ on a subspace $\mathcal C$ with error $\delta$ if
\begin{equation}\label{eq:old1.1}
 \sup_{\psi\in\mathcal C,\ \|\psi\|=1}
 \|U|\psi,0\rangle-(V|\psi\rangle)|0\rangle\|\le\delta.
\end{equation}
\end{definition}
The norm in~\eqref{eq:old1.1} includes phases and workspace and is
unchanged by an idle reference system. Compiling into any fixed gate set satisfying the hypotheses of Lemma~\ref{lem:synthesis} adds only a polylogarithmic synthesis overhead.

The pseudocode specifies classical circuit generation. Loop bounds,
capacities and wire addresses are classical; assignments on registers
are reversible computations, using XOR into a fresh register unless
the map is bijective. A computed predicate $f$ controls the unitary
$C_f(U)|x\rangle|\psi\rangle=|x\rangle U^{f(x)}|\psi\rangle$.
The subscript $f=0$ instead specifies control on the flag being zero.
Each subroutine is a fixed unitary circuit on the entire register space; its approximation guarantee applies only to the specified input subspace. No predicate is measured. Fixed-width
arithmetic is modular outside its stated domain.

Set $L=\lceil\log(2n/\varepsilon)\rceil$, with a sufficiently large
constant lower bound, and keep this value throughout the recursion.
Logarithms are natural unless indicated. Local error $e^{-AL}$, for
fixed $A>0$, is obtained using subroutine tolerances $e^{-A'L}$ for
sufficiently large fixed $A'$. Internal dimensions are $e^{O(L)}$;
real and complex controls have $L^{O(1)}$ signed dyadic bits. Only
ranking and routing use the original $b=\lceil\log_2d\rceil$-bit letters.
The rational matrix-multiplication exponent is
\begin{equation}\label{eq:rational-exponent}
 \omega=\inf_{a\ge2}\log_a R_{\mathbb Q}(a),
\end{equation}
where $R_{\mathbb Q}(a)$ is the bilinear rank over $\mathbb Q$.
For fixed $\tau>\omega$, fix an exact rational identity of side $v$
and rank $R<v^\tau$; Lemma~\ref{lem:old10.2} bounds its reversible arithmetic cost.

\subsection{Fourier and Schur bases}\label{sec:bases}
A partition $\lambda\vdash k$ has nonincreasing row lengths $\lambda_i$, width $\lambda_1$ and height $\ell(\lambda)$. A standard Young tableau $P\in\SYT(\lambda)$ labels cells by $1,\dots,k$ increasingly in rows and columns; put $f^\lambda=|\SYT(\lambda)|$. Permutations are image lists, tableaux are cell coordinates in entry order, and shapes are lists of nonzero row lengths. A tableau path is the sequence of prefix shapes, equivalently the entry-ordered list of cells. With Young's real orthogonal matrices $\rho^\lambda$ in~\eqref{eq:old2.1}, set
\begin{equation}\label{eq:old1.2}
 F_k|g\rangle=\sum_{\lambda\vdash k}\sqrt{f^\lambda/k!}
 \sum_{P,Q\in\SYT(\lambda)}\rho^\lambda(g)_{PQ}|P,Q\rangle,
 \qquad \widehat F_m=\bigoplus_{k=0}^mF_k,\quad F_0=1.
\end{equation}
A width (height) bound $w$ restricts the Fourier support to $\lambda_1\le w$ ($\ell(\lambda)\le w$). A word register stores $k$ letters from $[d]$, that is, $k$ qudits of local dimension $d$. Its state has width at most $w$ if it is supported on
\begin{equation}\label{eq:width-subspace}
 \bigoplus_{\lambda\vdash k:\,\ell(\lambda)\le d,\,\lambda_1\le w} V_\lambda^d\otimes[\lambda]
\end{equation}
under Schur--Weyl duality (Lemma~\ref{lem:schur-weyl}). These are subspace restrictions, not measurements. A register of maximum length $m$ (capacity $m$) stores its length $k\le m$ and is padded with blank sites; an occupancy bit distinguishes a blank from each letter. Moving selected letters into consecutive positions preserves a record of their original positions. All length and width restrictions extend by direct sum, including length zero.

A semistandard tableau $G$ on $[d]$ increases weakly in rows and strictly in columns. Its subdiagrams on $[j]$ form the Gelfand--Tsetlin pattern; we store its cell--letter records in row order. Write $\mu(G)$ for its sorted letters and $v_+(G)$ for the positive unit vector on standard refinements $T$ with $G(c)=\mu(G)_{T(c)}$, invariant under the equal-letter blocks. For $x\in[d]^k$, put $\mu=x^\uparrow$, $H_\mu=\operatorname{Stab}(\mu)$ and $(gx)_i=x_{g^{-1}(i)}$. The coset isometry and Schur phase convention are
\begin{align}
 J_1|x\rangle&=|\mu\rangle|H_\mu|^{-1/2}\sum_{g:gx=\mu}|g\rangle,\label{eq:old1.3}\\
 (I\otimes F_k)J_1|G,P\rangle_{\rm Sch}&=|\mu(G),v_+(G),P\rangle.\label{eq:old1.4}
\end{align}
Lemma~\ref{lem:old2.15} verifies the identification. The Schur transform sends $|G,P\rangle_{\rm Sch}$ to $|\lambda,G,P\rangle$, $\lambda=\operatorname{shape}(G)$.

\subsection{Tensor powers and collective interactions}\label{sec:operations}
Let $R_a$ denote the tensor-power unitary controlled by an encoded matrix
\begin{equation}\label{eq:tensor-power}
 |H,k\rangle|\psi\rangle\longmapsto |H,k\rangle(e^{iH})^{\otimes k}|\psi\rangle,
 \quad H=H^\dagger\in\mathbb C^{a\times a},\ \|H\|\le1,\ k\le a^2,
\end{equation}
on a word register of capacity at most $a^2$. The binary encoding of $H$ is preserved; there is no oracle for $e^{iH}$. For a word over $[j]$ define the collective matrix units and two interactions by
\begin{align}
 E_{uv}&=\sum_{\alpha\ {\rm occupied}}(|u\rangle\langle v|)_\alpha,\qquad E=(E_{uv})_{u,v=1}^j,\label{eq:old1.5}\\
 H_+&=\sum_{u,v}E^A_{uv}E^B_{vu},\qquad H_-=\sum_{u,v}E^A_{uv}E^B_{uv}.\label{eq:old1.6}
\end{align}
Here $\mathcal H_\pm(K,j,D)$ retains $x\in[-1,1]$ and applies $e^{-ixH_\pm/D}$ to two capacity-$K$ words of width at most $D\ge j$. Each site pair contributes a swap to $H_+$ and $|\Phi_j\rangle\langle\Phi_j|$ to $H_-$, where $|\Phi_j\rangle=\sum_u|uu\rangle$. The subscripts distinguish the two interactions, not positivity.

% Source component: 02_framework.tex

\section{Recursive construction and proof of the main theorem}
\label{sec:framework}\label{sec:complexity}

Figure~\ref{fig:recursion} shows the two sources of recursive Fourier
calls. Transposition converts the height restriction to a width restriction (Lemma~\ref{lem:old4.4}). We state the three reductions, prove that segmentation closes
the recursion, and then construct the reductions in Sections~\ref{sec:encodings}--\ref{sec:matrix}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  block/.style={draw,rounded corners=.6pt,line width=.55pt,align=center,
    inner sep=5pt,font=\small,minimum height=36pt},
  recursive/.style={block,fill=black!5},
  arrow/.style={-{Latex[length=4.5pt,width=3.5pt]},line width=.55pt},
  note/.style={font=\footnotesize,align=center,inner sep=2pt}]
  \node[recursive,text width=122pt] (qft) {Symmetric-group QFT\\size $m$, width $w$};
  \node[block,text width=100pt,left=20pt of qft] (schur)
     {Schur transform\\height-$d$ QFT};
  \node[recursive,text width=102pt,right=20pt of qft] (direct)
     {Direct QFT calls\\$\sum_i m_i\le m/2$};
  \node[block,text width=148pt,below=18pt of qft] (powers)
     {Tensor-power unitaries $R_a$\\Split into shorter segments};
  \node[recursive,text width=122pt,below=18pt of powers.south west,anchor=north] (extra)
     {Additional QFT calls\\four per segment};
  \node[block,text width=122pt,below=18pt of powers.south east,anchor=north] (arithmetic)
     {Matrix arithmetic\\$a\times a$ products};
  \draw[arrow] (schur)--(qft);
  \draw[arrow] (qft)--(direct);
  \draw[arrow] (qft)--(powers);
  \draw[arrow,dashed] (powers.south) -- ++(0,-9pt) -| (extra.north);
  \draw[arrow] (powers.south) -- ++(0,-9pt) -| (arithmetic.north);
\end{tikzpicture}
\caption{Recursive reductions (Lemmas~\ref{lem:schur-reduction}, \ref{lem:old10.1} and Proposition~\ref{prop:old4.1}). Shaded boxes denote QFT calls; the dashed branch gives the additional calls after segmentation.}
\label{fig:recursion}
\end{figure}

\subsection{The three reductions}\label{sec:framework-contracts}

\begin{lemma}[Schur-to-Fourier reduction]\label{lem:schur-reduction}
For $n,d\ge2$ and $0<\varepsilon\le1/10$, the Schur transform
uses one call to $F_n$ with height bound $d$ and error $\varepsilon/3$, plus
$O(n\lceil\log_2d\rceil\polylog(n/\varepsilon))$ other gates,
with total error $\varepsilon$. Reversing the circuit gives the inverse.
The same bounds hold coherently for lengths $k\le n$, with $F_n$
replaced by $\widehat F_n$.
\end{lemma}

\begin{proposition}[Fourier reduction]\label{prop:old4.1}
For $1\le w\le m\le n$ and fixed $A>0$, the transform
$\widehat F_m$ with width bound $w$ has a circuit with error $e^{-AL}$ consisting of
smaller Fourier calls, tensor-power calls $R_a$ of~\eqref{eq:tensor-power},
and $mL^C$ other gates. The Fourier calls have capacities $m_i$ and
width bounds $\min(w,m_i)$, and
\[
 \sum_i m_i\le m/2,\qquad
 \sum a^2\le mL^C,\qquad
 \max a\le\min(w,\sqrt m)L^C.
\]
Here $L$ is fixed in Section~\ref{sec:model}, $C$ is constant, and
sums count calls with multiplicity. The $R_a$ may instead be replaced
by the normalized swap evolutions $\mathcal H_+(a^2,a,a)$ of~\eqref{eq:old1.6}.
Each subroutine needs error $e^{-A'L}$ for a sufficiently large fixed $A'$.
\end{proposition}

\begin{lemma}[Tensor-power reduction]\label{lem:old10.1}
Fix $\tau>\omega$ and $A,c>0$. For $2\le a\le e^{cL}$ and
$1\le l\le a^2$, applying $(e^{iH})^{\otimes k}$ coherently for
$k\le l$ costs four unrestricted $\widehat F_l^{\,\pm1}$ calls and
$a^\tau L^{O_{\tau,A,c}(1)}$ other gates, with error $e^{-AL}$.
The retained control $H=H^\dagger\in\mathbb C^{a\times a}$ satisfies
$\|H\|\le1$ and has at most $L^c$ bits per entry.
Fourier-call error $e^{-A'L}$ suffices for a sufficiently large fixed $A'$.
\end{lemma}

Lemma~\ref{lem:schur-reduction} is proved in Section~\ref{sec:encodings},
Proposition~\ref{prop:old4.1} in
Sections~\ref{sec:fourier}--\ref{sec:interactions}, and
Lemma~\ref{lem:old10.1} in Section~\ref{sec:matrix}.

\subsection{Closing the recursion}\label{sec:framework-exponent}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a constant $A$ large enough that
$4n^{\tau/2}e^{-AL}\le\varepsilon/3$, before choosing the reduction
constants. Use the same global $L$ at every node.
The matrix arithmetic in one Fourier reduction costs a polynomial in
$L$ times
\[
 \sum a^\tau\le(\max a)^{\tau-2}\sum a^2
 \le m\min(w,\sqrt m)^{\tau-2}L^{C(\tau-1)}.
\]
This motivates the weight
$G(m,w)=m\min(w,\sqrt m)^{\tau-2}$; here $\tau>\omega\ge2$.
We show that the smaller Fourier calls have total weight at most
$3G(m,w)/4$. This gives both a terminating construction and the
claimed gate count.

\emph{Direct Fourier calls.} Put $u=\min(w,\sqrt m)$ within this
proof. Proposition~\ref{prop:old4.1} gives
\[
 \sum_iG(m_i,\min(w,m_i))
 \le u^{\tau-2}\sum_i m_i\le G(m,w)/2.
\]
\emph{Fourier calls inside tensor powers.} Splitting a length-$l$
word into $J$ equal segments would change the four-call weight from
$4l^{\tau/2}$ to $4l^{\tau/2}J^{1-\tau/2}$, which decreases with $J$.
For integer capacities, choose a fixed
$\kappa$ with $\kappa(\tau-2)/2>C+4$ and split every $R_a$ input
into segments of capacity at most $s=\lfloor u^2/L^\kappa\rfloor$.
Apply Lemma~\ref{lem:old10.1} separately to these segments, retaining
lengths and positions. If $s=0$, then $a\le uL^C=L^{O(1)}$;
capacity-one segments have trivial Fourier calls and total cost
$mL^{O(1)}$. Otherwise there are at most $1+2L^{2C+\kappa}$
segments per $R_a$, because $s\ge u^2/(2L^\kappa)$. Their Fourier weight is
\begin{equation}\label{eq:rotation-charge}
 4\sum_{\rm segments}l^{\tau/2}
 \le4s^{(\tau-2)/2}\sum a^2
 \le G(m,w)/4
\end{equation}
for a sufficiently large constant lower bound on $L$. The repetitions
multiply the matrix cost by only $L^{O(1)}$.

\emph{Termination and total cost.} Each nontrivial child has capacity
$m_i\le m/2$ or $l\le s<m$. Induction on $m$ therefore constructs
the circuit; $F_0,F_1$ are identities, and $R_1$ is a controlled
scalar phase. The total weight of the recursion tree is at most
$4G(n,w)$, so its gate count is $G(n,w)L^{O_\tau(1)}$.

\emph{Error.} At a node, keep child Fourier calls ideal and allocate error
$\delta=e^{-AL}$ to all remaining operations, including exceptional
components. There are at most $e^{O(L)}$ such operations, so fixed
local tolerances $e^{-A'L}$ suffice. Telescoping
\eqref{eq:composition} gives
\[
 e(v)\le\delta+\sum_{u\text{ child of }v}e(u).
\]
Each nontrivial node has weight at least one, so there are at most
$4n^{\tau/2}$ nodes and total Fourier error at most $\varepsilon/3$.
Reversal preserves this error; tableau transposition
(Lemma~\ref{lem:old4.4}) converts a height bound to a width bound.
Finally, Lemma~\ref{lem:schur-reduction} gives Schur error
$\varepsilon$ and gate count
\[
 n\min(d,\sqrt n)^{\tau-2}L^{O_\tau(1)}
 +n\lceil\log_2d\rceil L^{O(1)}.
\]
Only ranking and routing act on the original $\lceil\log_2d\rceil$-bit
letters. This proves all three bounds.
\end{proof}

% Source component: 02_encodings.tex

\section{Reducing the Schur transform to the Fourier transform}
\label{sec:encodings}

Figure~\ref{fig:schur-circuit} and Algorithm~\ref{alg:old1}
implement the Schur transform as $\mathsf{Decode}(I\otimes F_n)J_1$.
The coset-based approach uses the basis identification in
\eqref{eq:old1.4} (see also~\cite{BFG25}); the decoder returns explicit
Schur labels without measuring the refinement register.

\begin{figure}[!htbp]
\centering
{\small
\begin{quantikz}[row sep=.27cm,column sep=1.30cm]
 \lstick{$\ket{0}$} & \qw & \qw & \gate[3]{\begin{gathered}\mathsf{Decode}\\[-1pt]\text{\scriptsize Fig.~\ref{fig:refinement-decoder}}\end{gathered}} & \rstick{$\ket{\lambda,G}$}\qw \\
 \lstick{$\ket{G,P}_{\rm Sch}$} & \gate[2]{\begin{gathered}J_1\\[-1pt]\text{\scriptsize Coset embedding}\end{gathered}} & \wire[l][1]["\scriptstyle\ket{\mu(G)}"']{q} & \qw & \rstick{$\ket{0}$}\qw \\
 \lstick{$\ket{0}$} & \qw & \gate[2]{\begin{gathered}F_n\\[-1pt]\text{\scriptsize QFT on }S_n\end{gathered}} & \wire[l][1]["\scriptstyle\ket{v_+(G)}"']{q} & \rstick{$\ket{0}$}\qw \\
 \lstick{$\ket{0}$} & \qw & \qw & \qw & \rstick{$\ket{P}$}\qw
\end{quantikz}\par}
\smallskip
{\footnotesize $\mu(G)$: sorted word; $v_+(G)$: refinement state.\quad
$G,P$: semistandard and standard tableaux; $\lambda$: shape.\par}
\caption{Schur transform on a basis vector (Algorithm~\ref{alg:old1}). Internal workspace is omitted.}
\label{fig:schur-circuit}
\end{figure}

\begin{lemma}[Coset embedding]\label{lem:old2.15}
For $k,d\ge2$ and $0<\delta\le1/10$, the coset isometry $J_1$ of
\eqref{eq:old1.3} has error $\delta$ using
$O(k\lceil\log_2d\rceil\polylog(k/\delta))$ gates. Its Fourier image
satisfies~\eqref{eq:old1.4}.
\end{lemma}

\begin{theorem}[Refinement preparation and decoding]\label{thm:old3.1}
Let $G$ be a semistandard tableau of shape $\lambda\vdash n$ on $[d]$,
where $n,d\ge2$, and let $0<\varepsilon\le1/10$. Write $\mu(G)$ for
its sorted letters and $v_+(G)$ for the positive equal-letter-invariant
unit vector on its standard refinements. The maps
\begin{equation}\label{eq:old3.1}
 \begin{aligned}
 |G,0\rangle&\longmapsto|G,v_+(G)\rangle,\\
 \mathsf{Decode}:\quad|\mu(G),v_+(G),P\rangle
 &\longmapsto|\lambda,G,P\rangle,\qquad P\in\SYT(\lambda),
 \end{aligned}
\end{equation}
have error $\varepsilon$ and cost
$O(n\lceil\log_2d\rceil\polylog(n/\varepsilon))$ gates.
\end{theorem}

\begin{algorithm}[htbp]
\caption{Schur transform}\label{alg:old1}
\begin{algorithmic}[1]
\Require Word register $X$ on $n\ge2$ letters from $[d]$, $d\ge2$;
zero workspace; $0<\varepsilon\le1/10$.
\Ensure $|G,P\rangle_{\rm Sch}\mapsto|\lambda,G,P\rangle$ with error
$\varepsilon$, where $\lambda=\operatorname{shape}(G)$. Each call has
error $\varepsilon/3$.
\State Append $J_1$ on $X$ and workspace. \Comment{coset state \eqref{eq:old1.3}}
\State Append $F_n$ on the permutation register. \Comment{state \eqref{eq:old1.4}}
\State Append $\mathsf{Decode}$ on the sorted word and refinement registers. \Comment{\eqref{eq:old3.1}}
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of Lemma~\ref{lem:schur-reduction}]
Equation~\eqref{eq:old1.4} and Theorem~\ref{thm:old3.1} give
$\mathsf{Decode}(I\otimes F_n)J_1=U_{\rm Sch}$ on every Schur basis
vector. The Fourier input has height at most $d$ by
Lemma~\ref{lem:schur-weyl}. The two other stages cost
$O(nb\polylog(n/\varepsilon))$ gates, where $b=\lceil\log_2d\rceil$,
and the three errors sum to $\varepsilon$ by~\eqref{eq:composition}.
Reversal gives the inverse. For superpositions of lengths $k\le n$, pad routing
and bit loops to capacity $n$ and use $\widehat F_n$.
Lengths zero and one need only empty or single-cell relabeling, costing
$O(b)$ gates.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old2.15}]
Stable sorting computes $g_xx=\mu=x^\uparrow$. For the least power of two
$N\ge32k/\delta$, Lemma~\ref{lem:old3.2} prepares uniform
$h\in H_\mu$. The map $(x,h)\mapsto(\mu,g=hg_x)$ is reversible:
$x=g^{-1}\mu$ and $h=gg_x^{-1}$, with $g_x$ recomputed from $x$.
Its cost is $O(k\lceil\log_2d\rceil\polylog k)$ and its preparation
error is at most $2k/N^2\le\delta$.

A permutation $\pi$ of the tensor factors sends $g$ to $g\pi^{-1}$, acting on the second
Fourier index by $\rho^\lambda(\pi)$; left multiplication by $H_\mu$
leaves the first Fourier index invariant. Lemmas~\ref{lem:unitary-branching}
and~\ref{lem:gt-strip} identify the basis of the invariant subspace with the positive
vectors $v_+(G)$ of content $\mu$, whose coefficients are verified
below. Real orthogonality makes permutation inversion exchange the
Fourier indices, proving~\eqref{eq:old1.4}.
\end{proof}

\subsection{Preparing and erasing refinements}
\label{sec:positive-refinements}

Each equal-letter horizontal strip is refined independently. List its
cell contents (column minus row) in increasing column order as
$x_1<\cdots<x_m$. The desired probability distribution on permutations is
\begin{equation}
 p_x(\pi)=\frac1{m!}\prod_{a<c}
 \left(1+\frac1{x_{\pi_c}-x_{\pi_a}}\right),\qquad\pi\in S_m.
 \label{eq:old3.4}
\end{equation}
We generate it by assigning binary keys to cells and sorting the keys.
At each bit position, cells sharing a prefix receive the binary law
(with $\Delta(x)=\prod_{i<j}(x_j-x_i)$)
\begin{equation}
 P_x(z)=2^{-m}\frac{\Delta(x+z)}{\Delta(x)}
 =2^{-m}\prod_{i:z_i=0}\prod_{j:z_j=1}
 \left(1+\frac1{x_j-x_i}\right),\quad z\in\{0,1\}^m.
 \label{eq:old3.2}
\end{equation}
Identity~\eqref{eq:old3.3} shows that $P_x$ is normalized and that the number of ones has distribution $\operatorname{Bin}(m,1/2)$. Lemma~\ref{lem:old3.3}
prepares the state with amplitudes $\sqrt{P_x(z)}$.

\begin{algorithm}[htbp]
\caption{Positive refinement preparation}\label{alg:old2}
\begin{algorithmic}[1]
\Require A register containing a semistandard tableau $G$ on $n$ cells, to be preserved; zero key and tableau
registers; $0<\varepsilon\le1/10$.
\Ensure $|G,0\rangle\mapsto|G,v_+(G)\rangle$ with error $\varepsilon$.
\State Let $N$ be the least power of two at least $32n/\varepsilon$;
put $h=4\log_2N$.
\State Compute the strip-content lists $x$ from $G$ in column order;
apply $\mathsf{Keys}(x,N)$ to prepare $h$-bit keys $K_i$.
\State Sort keys within each strip, retaining the cell order in tableau
register $T$; break ties by cell index.
\State Apply $\mathsf{Keys}((1,\ldots,m),N)^\dagger$ to the sorted keys
of each strip of length $m$; uncompute $x$ from $G$.
\Procedure{Keys}{$x,N$}
 \For{$r=1,\ldots,4\log_2N$}
  \State Route by strip, existing prefix $K_i[1:r-1]$, and content $x_i$.
  \State For each prefix group $y$, prepare
  $\sum_z\sqrt{P_y(z)}|z\rangle$ in the next key bits using
  Lemma~\ref{lem:old3.3}.
  \State Undo the routing.
 \EndFor
\EndProcedure
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:old3.1}]
First use exact binary preparations. By~\eqref{eq:old3.3}, each prefix
splits with binomial child counts, so sorted keys have the law of sorted
independent uniform elements of $[0,N^4)$. For consecutive contents
$x_i=i$, the pattern $10$ at adjacent sites has zero probability; prefix groups remain
consecutive and $\mathsf{Keys}$ prepares that sorted-key state directly.

Fixed distinct sorted keys have probability $m!/N^{4m}$. Each pair
contributes once, at its first differing bit, so the conditional permutation
has distribution~\eqref{eq:old3.4}, independently of the key values.
Inverted consecutive cells in a row have zero amplitude. In a strip
$\nu/\alpha$, the first-cell probability at content $c=\alpha_i+1-i$
is $m^{-1}\prod_{x\ne c}(x-c+1)/(x-c)$. Telescoping over the contents
$\alpha_j+1-j,\ldots,\nu_j-j$ of each row gives the square
of~\eqref{eq:old2.3}; conditioning leaves the same law on the remaining
cells. This identifies the positive refinement state as $v_+(G)$.

On distinct keys the state factors into $v_+(G)$ and the sorted-key
state. Positivity and the collision bound $\binom n2/N^4$ give error
at most $n/N^2$ after reversing the preparation of the sorted keys. Sorting is reversible even on
ties because $T$ records the cell order. The $2h$ binary preparations
add at most $10hnN^{-6}$, giving total error
$n/N^2+10hnN^{-6}\le\varepsilon$. Since $G$ is preserved, the block-diagonal norm bound also holds on superpositions of tableaux.
Ranking and routing cost $O(n\lceil\log_2d\rceil\polylog(n/\varepsilon))$;
all subsequent amplitude arithmetic uses ranks and cell coordinates.

For decoding (Figure~\ref{fig:refinement-decoder}), compute $G(c)=\mu_{T(c)}$ and
$\lambda=\operatorname{shape}(T)$ in fresh registers. Every supported
refinement gives the same $G$, so inverse preparation clears $T$.
Compute $\mu(G)$ and XOR it into $\mu$ to clear the sorted-word register.
This implements $\mathsf{Decode}$ with the same error and cost.
\end{proof}

\begin{figure}[!htbp]
\centering
{\small
\begin{quantikz}[row sep=.25cm,column sep=.65cm]
 \lstick{$\ket{0}$} & \gate[3]{\begin{gathered}\text{Recover }\lambda,G\\[-1pt]G(c)=\mu_{T(c)}\end{gathered}} & \gate[3]{\begin{gathered}\text{Reverse refinement}\\\text{preparation}\\[-1pt]\ket{v_+(G)}\mapsto\ket{0}\end{gathered}} & \gate[2]{\mu\gets\mu\oplus\mu(G)} & \rstick{$\ket{\lambda,G}$}\qw \\
 \lstick{$\ket{\mu(G)}$} & \qw & \qw & \qw & \rstick{$\ket{0}$}\qw \\
 \lstick{$\ket{v_+(G)}$} & \qw & \qw & \qw & \rstick{$\ket{0}$}\qw \\
 \lstick{$\ket{P}$} & \qw & \qw & \qw & \rstick{$\ket{P}$}\qw
\end{quantikz}\par}
\caption{Refinement decoder (Theorem~\ref{thm:old3.1}). The middle block preserves the recovered labels and the sorted word.}
\label{fig:refinement-decoder}
\end{figure}

\begin{lemma}[Uniform superpositions of permutations]\label{lem:old3.2}
Let $n\ge2$ and let $N\ge32n$ be a power of two. For retained
contiguous-list boundaries with lengths $m_1,\ldots,m_q$ summing to $n$,
\[
 \bigotimes_{j=1}^q(m_j!)^{-1/2}\sum_{\pi\in S_{m_j}}|\pi\rangle
\]
has preparation error $2n/N^2$ and cost $O(n\polylog N)$ gates.
Permutations are encoded by their image lists; the circuit acts as the identity on empty lists.
\end{lemma}
\begin{proof}
Prepare independent $4\log_2N$-bit keys using Hadamard gates, sort within lists,
and reverse the preparation of the sorted keys as in Algorithm~\ref{alg:old2}. On distinct
keys, the permutations are uniform and independent of the sorted keys. The same analysis
gives error $n/N^2+20nN^{-6}\log_2N\le2n/N^2$, coherently in the
retained boundaries.
\end{proof}

\begin{lemma}[Uniform superpositions of multiset permutations]\label{lem:old2.16}
Let $k\ge0,d\ge2$, $0<\delta\le1/10$, and let $\mu\in[d]^k$ be a
retained sorted word. With $\mathcal O_\mu=\{x:x^\uparrow=\mu\}$,
the preparation
\[
 |\mu,0\rangle\longmapsto|\mu\rangle|\operatorname{Sym}(\mu)\rangle,
 \qquad |\operatorname{Sym}(\mu)\rangle
 =|\mathcal O_\mu|^{-1/2}\sum_{x\in\mathcal O_\mu}|x\rangle,
\]
has error $\delta$ using
$O(k\lceil\log_2d\rceil\polylog((k+2)/\delta))$ gates. Its inverse
clears the symmetric word on the ideal image with the same error,
retaining $\mu$.
\end{lemma}
\begin{proof}
For $k\ge2$, prepare uniform $g\in S_k$ and apply $J_1^\dagger$ to a
copy of $\mu$ and $g$, with error $\delta/2$ per call. Each arrangement
has $|H_\mu|$ representatives, so
\[
 J_1|\operatorname{Sym}(\mu)\rangle
 =|\mu\rangle(k!)^{-1/2}\sum_g|g\rangle.
\]
For $k=0$ do nothing; for $k=1$ copy the retained letter by controlled
bit flips. To invert a symmetric row without its control, first compute
its sorted word coherently. It is constant over $\mathcal O_\mu$ and
supplies the required retained register.
\end{proof}

\begin{lemma}[Conversion of Schur labels]\label{lem:old2.17}
Let $n,d\ge2$, $R=\min(n,d)$, and $b=\lceil\log_2d\rceil$.
The cell--letter encoding of a semistandard tableau with $n$ cells and
its encoding by the occupied alphabet and an $R\times R$ array of row
lengths at successive occupied letters are exactly interconvertible
using $O((R^2+nb)\polylog n)$ gates. Unused rows are zero; unused levels
repeat the final shape.
\end{lemma}
\begin{proof}
Consecutive shapes specify row intervals for each letter rank.
Prefix sums and a sorted join assign cells to intervals; only the final
alphabet join uses $b$-bit letters. Conversely, rank letters and compute
cumulative row counts. Reversible routing
(Appendix~\ref{sec:routing}) clears the deterministic workspace.
\end{proof}

% Source component: 04_fourier_recursion.tex

\section{The recursive Fourier circuit}
\label{sec:fourier-recursion}\label{sec:fourier}

The inverse Fourier transform factors through a common subspace of two
word registers (Figure~\ref{fig:inverse-qft}). On tableaux of height at
most $s$, it is $F_k^\dagger=V_s^\dagger W_{1,s}$.
The encoder first encodes the upper rows, then appends the lower rows.
A Hecke deformation localizes the part that must be decoded during this
extension to a small rectangle. This is what makes the recursive Fourier
calls in Proposition~\ref{prop:old4.1} contract.

\begin{figure}[H]
\centering
\begin{tikzpicture}[
  state/.style={font=\small,align=center,inner sep=3pt},
  arrow/.style={-{Latex[length=4.5pt,width=3.5pt]},line width=.55pt}]
  \node[state] (tab) {$\ket{P,Q}$\\[-1pt]\textnormal{Tableaux}};
  \node[state,right=40pt of tab] (words) {$W_{1,s}\ket{P,Q}$\\[-1pt]\textnormal{Two words over $[s]$}};
  \node[state,right=40pt of words] (perm) {$F_k^\dagger\ket{P,Q}$\\[-1pt]\textnormal{Permutation state}};
  \draw[arrow] (tab.east) -- node[above,font=\small] {$W_{1,s}$} (words.west);
  \draw[arrow] (words.east) -- node[above,font=\small] {$V_s^\dagger$} (perm.west);
  \draw[arrow,dashed] (tab.north) to[bend left=30] node[above,font=\small] {$F_k^\dagger$} (perm.north);
\end{tikzpicture}
\caption{Inverse QFT via two word registers: $F_k^\dagger=V_s^\dagger W_{1,s}$ on the tableau subspace in~\eqref{eq:old4.1}.}
\label{fig:inverse-qft}
\end{figure}

\subsection{Encodings in two word registers}
\label{sec:fourier-common-space}\label{sec:fourier-interfaces}

A restricted tableau retains the increasing list of its original entry
positions. These position masks permit coherent merging under the
padded-register convention of Section~\ref{sec:bases}.

\begin{definition}[Encodings in two word registers]\label{def:old4.2}
Let $s\ge1$, $k\ge0$, and $P,Q\in\SYT(\lambda)$ for a partition
$\lambda\vdash k$ with $\ell(\lambda)\le s$. Define
\begin{equation}
 W_{1,s}|P,Q\rangle=
 \frac{\sum_G|G,P\rangle_{\mathrm{Sch}}\otimes
 \overline{|G,Q\rangle_{\mathrm{Sch}}}}{\sqrt{\dim V_\lambda^s}},
 \qquad V_sF_k^\dagger|P,Q\rangle=W_{1,s}|P,Q\rangle.
 \label{eq:old4.1}
\end{equation}
The sum is over semistandard tableaux $G$ of shape $\lambda$ on $[s]$;
the Schur states are those of~\eqref{eq:old1.4}, and conjugation is in
the word basis. Thus $V_s$ is an isometry on permutation states whose
Fourier support has height at most $s$.

For $t\ge1$, put $D_{t,s}=\operatorname{diag}(1,t^{-2},\ldots,t^{-2(s-1)})$.
Let $E_{PQ}^{(s)}$ be the matrix unit $|P\rangle\langle Q|$ in every
copy of the Hecke module in Lemmas~\ref{lem:old5.1}--\ref{lem:old5.2}.
With the Schur polynomial $s_\lambda$ of~\eqref{eq:alternant}, define
\begin{equation}
 W_{t,s}|P,Q\rangle=
 \frac{\operatorname{vec}\bigl(E_{PQ}^{(s)}(D_{t,s}^{1/2})^{\otimes k}\bigr)}
 {\sqrt{s_\lambda(1,t^{-2},\ldots,t^{-2(s-1)})}},\qquad
 \operatorname{vec}(|x\rangle\langle y|)=|x,\bar y\rangle.
 \label{eq:old5.3}
\end{equation}
Both definitions extend by direct sum over the retained length $k$.
\end{definition}

The weight commutes with the Hecke action. Lemma~\ref{lem:old5.2}
computes its trace against a diagonal matrix unit as the squared
denominator in~\eqref{eq:old5.3}. Matrix-unit orthogonality therefore
makes $W_{t,s}$ isometric, agreeing with~\eqref{eq:old4.1} at $t=1$.

We require the Hecke basis change
\begin{equation}\label{eq:hecke-change}
 T_{t,s}W_{1,s}|P,Q\rangle=W_{t,s}|P,Q\rangle
\end{equation}
for $|\lambda|\le M$, $\ell(\lambda)\le s$, $\lambda_1\le v$. Its parameters satisfy $t=e^{-\pi h}$, $-1\le h\le0$, $D\ge\max(s,v,\sqrt M)$, $D|h|\le L^{O(1)}$ and $s,v,M,D\le e^{O(L)}$.

For every fixed $A>0$, Lemma~\ref{lem:old8.1} and
Proposition~\ref{prop:old9.1} implement this map to error $e^{-AL}$
using $ML^{O(1)}$ other gates and tensor-power operations $R_a$ from
\eqref{eq:tensor-power}, with
\begin{equation}
 \sum a^2\le ML^{O(1)},\qquad
 \max a\le\max(1,M/D)L^{O(1)}.
 \label{eq:old4.2}
\end{equation}
The intermediate interaction capacities $K\le M$ sum to $ML^{O(1)}$.
Proposition~\ref{prop:oldA.1} permits collective swap evolutions $\mathcal H_+(a^2,a,a)$
in place of $R_a$ with the same resource bounds.

\begin{lemma}[Encoding a rectangle]\label{lem:old4.7}
For $s,v\ge1$, $sv\le e^{O(L)}$, $W_{1,s}$ in~\eqref{eq:old4.1} on tableau pairs in $s\times v$ uses at most three width-$v$ Fourier calls of capacity $sv$ and $svL^{O(1)}$ other gates, to error $e^{-AL}$. Lengths and masks are retained.
\end{lemma}

\begin{lemma}[Permutation encoding]\label{lem:old4.6}
Put $B=L^5$. For $r\ge B^2/4$, $1\le v\le3r$, $r\le M\le rv\le e^{O(L)}$, $V_r$ in~\eqref{eq:old4.1} on Fourier shapes in $r\times v$ of size at most $M$ has error $e^{-AL}$ using width-$v$ Fourier calls of total capacity $O(M/B)$, $ML^{O(1)}$ other gates and $R_a$ calls satisfying~\eqref{eq:old4.2} with $D=r$.
\end{lemma}

\begin{lemma}[Tableau transposition]\label{lem:old4.4}
Let $P,Q\in\SYT(\lambda)$, $\lambda\vdash k$. Define $\sigma(P)$ as
the sign of the list of entries of $P$ read row by row, and define
$\operatorname{Sgn}|g\rangle=\operatorname{sgn}(g)|g\rangle$ on
$\mathbb C[S_k]$. For the transposed tableaux $P^T,Q^T$,
\[
 F_k^\dagger|P,Q\rangle=\sigma(P)\sigma(Q)\operatorname{Sgn}
 F_k^\dagger|P^T,Q^T\rangle.
\]
\end{lemma}

\begin{lemma}[Appending lower rows]\label{lem:old4.5}
For tableau pairs in $s\times v_0$ of size at most $M$, the extension
\[
 W_{1,u}|P_{\le u},Q_{\le u}\rangle|P_{>u},Q_{>u}\rangle
 \longmapsto W_{1,s}|P,Q\rangle
\]
has error $e^{-AL}$ under Algorithm~\ref{alg:extend}, retaining the
restrictions' original positions, provided
$B=L^5$, $u\ge B^2/4$, $u<s\le2u$, $v_0\le3u$, and
$u\le M\le sv_0\le e^{O(L)}$. The circuit uses an encoder for
$ (s-u+2\lceil u/B\rceil)\times\min(v_0,\lceil2M/u\rceil)$,
width-$v_0$ Fourier calls of total capacity $O(M/B)$,
$ML^{O(1)}$ other gates, and $R_a$ calls satisfying~\eqref{eq:old4.2}
with $D=s+v_0$, excluding the supplied encoder.
\end{lemma}

\subsection{Recursive circuit and its cost}
\label{sec:fourier-recursive-algorithm}\label{sec:fourier-accounting}

The circuit maintains the invariant
\begin{equation}\label{eq:encode-invariant}
 \begin{gathered}
 \operatorname{Encode}(m;s,v):\quad
 |P,Q\rangle|\mathrm{pos}\rangle\longmapsto W_{1,s}|P,Q\rangle|\mathrm{pos}\rangle,\\
 |\lambda|\le\min(m,sv),\qquad\ell(\lambda)\le s,\qquad\lambda_1\le v.
 \end{gathered}
\end{equation}

Here $\mathrm{pos}$ records original positions. Let $B=L^5$,
$\mathsf{Rect}_{s,v}$ denote Lemma~\ref{lem:old4.7}'s encoder, and
$\mathsf{SmallQFT}_m$ the direct circuit of Appendix~\ref{sec:small-fourier}.
The base encoder uses only direct QFTs. The reversible operation
$\mathsf{Trans}$ transposes both tableaux and applies $\sigma(P)\sigma(Q)$;
$\mathsf{SplitRows}_u$ separates rows at $u$, retaining their positions.
All local errors are $e^{-A'L}$ for sufficiently large fixed $A'$.

\begin{algorithm}[htbp]
\caption{Compilation of the inverse QFT}\label{alg:old4}
\begin{algorithmic}[1]
\Require $1\le w\le m$, global precision $L,A$; registers $X=(P,Q)$ of width $\le w$ and length $k\le m$.
\Ensure Circuit implementing $F_k^\dagger|P,Q\rangle$ to error $e^{-AL}$.
\State $B\gets L^5$.
\If{$m\le B^4$}
 \State \Return $\mathsf{SmallQFT}_m^\dagger$
\EndIf
\State Initialize position masks $\mathrm{pos}$ from $k$.
\State \Call{Encode}{$m,m,w;X,\mathrm{pos}$}; append $V_m^\dagger$ \Comment{\eqref{eq:old4.1}}
\State Uncompute $\mathrm{pos}$ from $k$; \Return the circuit.
\Procedure{Encode}{$m,s,v;X,\mathrm{pos}$}
 \State $M\gets\min(m,sv)$
 \If{$s<v$}
  \State Append $\mathsf{Trans}$; \Call{Encode}{$m,v,s;X,\mathrm{pos}$}
  \State Append $V_s\operatorname{Sgn}V_v^\dagger$ on $X$.
 \ElsIf{$s\le B^2$}
  \State Append $\mathsf{Rect}_{s,v}$ using direct QFTs.
 \Else
  \State $u\gets\lceil s/2\rceil$; apply $\mathsf{SplitRows}_u$ to obtain upper paths $X_U$, lower paths $Y$, and upper positions $\mathrm{pos}_U$.
  \State \Call{Encode}{$m,u,v;X_U,\mathrm{pos}_U$}
  \State Append Algorithm~\ref{alg:extend} with $(u,s,v,M)$, supplying the recursive \textsc{Encode} procedure at fixed capacity $m$.
 \EndIf
 \EndProcedure
\end{algorithmic}
\end{algorithm}
The extension decodes the residual alphabet of size $2\Delta$, where
$\Delta=\lceil u/B\rceil$ (Figure~\ref{fig:row-extension}). The alphabet
split $S_r$ retains letters $\le r$ and both masks in $z$, and subtracts
$r$ from residual letters. Its inverse merges the words and clears the
split masks. The reversible operation $\mathsf{Insert}$ places $Y$
below the boundary at the recorded positions; merged row indices then
recover and clear the old row-cut masks. The length flag is computable;
Equation~\eqref{eq:old5.5} separately bounds the component outside the required width subspace.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
    cell/.style={draw=black,line width=.4pt},
    note/.style={font=\small,align=left,inner sep=2pt},
    heading/.style={font=\small,align=center}]
  % The grid coordinates specify only illustrative Young diagram cells.
  \begin{scope}[x=10pt,y=-10pt]
    \foreach \i/\n in {0/7,1/7,2/6,3/5,4/4,5/3}{
      \foreach \j in {1,...,\n}{
        \ifnum\i<4 \fill[black!20] (\j-1,\i) rectangle (\j,\i+1);\fi
        \draw[cell] (\j-1,\i) rectangle (\j,\i+1);
      }}
    \draw[dashed,line width=.55pt] (-.2,4)--(7.2,4);
    \draw[decorate,decoration={brace,mirror,amplitude=3pt}] (-.2,0)--(-.2,4)
      node[midway,left=5pt,font=\small] {$u$};
    \draw[decorate,decoration={brace,mirror,amplitude=3pt}] (-.2,4)--(-.2,6)
      node[midway,left=5pt,font=\small] {$s-u$};
    \node[note,anchor=west] at (7.4,1.7) {Encoded upper part};
    \node[note,anchor=west] at (7.4,5) {Explicit lower rows};
    \node[heading,anchor=south] at (3.5,-.3) {(a) Input shape};
  \end{scope}
  \begin{scope}[shift={(270pt,0pt)},x=10pt,y=-10pt]
    \foreach \i/\n in {0/5,1/5,2/4,3/3}{
      \foreach \j in {1,...,\n}{
        \ifnum\i<2\fill[black!20] (\j-1,\i) rectangle (\j,\i+1);\fi
        \draw[cell] (\j-1,\i) rectangle (\j,\i+1);
      }}
    \draw[dashed,line width=.55pt] (0,0) rectangle (5,4);
    \draw[decorate,decoration={brace,amplitude=3pt}] (5.2,0)--(5.2,2)
       node[midway,right=5pt,font=\small,align=left] {Residual ($2\Delta$ rows)};
    \draw[decorate,decoration={brace,amplitude=3pt}] (5.2,2)--(5.2,4)
       node[midway,right=5pt,font=\small,align=left] {Lower ($s-u$ rows)};
    \node[heading,anchor=south] at (2.5,-.3) {(b) Residual and lower rows};
    \node[heading,anchor=north] at (2.5,4.2) {Width $\le v$};
  \end{scope}
\end{tikzpicture}\par\smallskip
{\small $v=\min(v_0,\lceil 2M/u\rceil)$ on the subspace specified in~\eqref{eq:old5.5}.\par}
\medskip
\begin{tikzpicture}[
    block/.style={draw,line width=.55pt,font=\small,align=center,
      inner sep=4pt,text width=67pt,minimum height=42pt},
    arrow/.style={-{Latex[length=4.5pt,width=3.5pt]},line width=.55pt},
    note/.style={font=\footnotesize,inner sep=2pt,align=center},node distance=9pt]
  \node[block,fill=black!5] (upper) {Upper\\encoding};
  \node[block,right=of upper] (split) {Deform and\\split alphabet};
  \node[block,right=of split] (decode) {Decode words\\over $[2\Delta]$};
  \node[block,right=of decode] (insert) {Insert rows\\and re-encode};
  \node[block,right=of insert] (merge) {Merge; undo\\deformation};
  \draw[arrow] (upper)--(split);
  \draw[arrow] (split)--(decode);
  \draw[arrow] (decode)--(insert);
  \draw[arrow] (insert)--(merge);
  \draw[arrow] (split.north) -- ++(0,14pt) -| (merge.north);
  \node[note,anchor=south] at ($(split.north)!0.5!(merge.north)+(0,14pt)$)
       {Retained words and positions (no decoding)};
  \node[note,below=15pt of insert] (lower) {Lower tableaux and positions};
  \draw[arrow] (lower.north)--(insert.south);
\end{tikzpicture}
\caption{Row extension (Algorithm~\ref{alg:extend}). Shapes are schematic; see~\eqref{eq:old5.5} for the error bound.}
\label{fig:row-extension}
\end{figure}

\begin{algorithm}[htbp]
\caption{Appending lower rows}\label{alg:extend}
\begin{algorithmic}[1]
\Require $u,s,v_0,M$ as in Lemma~\ref{lem:old4.5}, global $L,A$; encoded upper words $X$, lower paths $Y$, positions $\mathrm{pos}$, and residual encoder $\mathcal E$.
\Ensure $W_{1,u}|P_{\le u},Q_{\le u}\rangle|Y\rangle\mapsto W_{1,s}|P,Q\rangle$.
\State $B\gets L^5$; $\Delta\gets\lceil u/B\rceil$; $r\gets u-2\Delta$; $p\gets s-r$
\State $v\gets\min(v_0,\lceil2M/u\rceil)$; $t\gets e^{\pi L^2/\Delta}$
\State Apply $S_rT_{t,u}$ to $X$, yielding retained letters and position masks $z$, and residual words $Z$.
\State Compute $f=\mathbf1_{\{\max(\ell_1,\ell_2)>2\Delta v\}}$, where $\ell_1,\ell_2$ are the lengths in $Z$.
\State Append $C_{f=0}(\mathsf{Rect}_{2\Delta,v}^\dagger T_{t,2\Delta}^\dagger)$ on $Z$.
\State Append $C_{f=0}(\mathsf{Insert})$ on $(Z,Y)$, then $C_{f=0}(T_{t,p}\mathcal E(p,v))$ on the merged paths.
\State Append $C_{f=0}(T_{t,s}^\dagger S_r^{-1})$; clear internal masks as above.
\end{algorithmic}
\end{algorithm}

All basis changes in Algorithm~\ref{alg:extend} use capacity $M$,
$D=s+v_0$, and width $v_0$ (or $v$ on residual words).
Products act from right to left; $C_{f=0}$ applies the indicated map
only when the retained flag equals zero.

\begin{proof}[Proof of Proposition~\ref{prop:old4.1}]
The rectangle, transposition, and extension lemmas prove the three
branches of~\eqref{eq:encode-invariant}. Induction on area after
orientation proves the encoder, hence the inverse Fourier circuit.

An oriented rectangle of area $H=sv_0$ has subareas $uv_0,pv$, each
at most $(1/2+O(1/B))H$, with sum $(1+O(1/B))H$. Nonleaf rectangles
have height $\ge B^2/4$, width at most three times their height, and
sides at most their capacity $M$, as required by
Lemma~\ref{lem:old4.6}. Transposition occurs only when $s<v_0\le w$;
both the new width $s$ and the conversion width $v_0$ remain $\le w$.

The depth is $O(L)$, and each level's total area is at most
$(1+O(1/B))^{O(L)}=O(1)$ times its root area. Although the initial
area is $mw$, every second child satisfies
\[
 pv\le(s-u+2\Delta)(2M/u+1)=O(M).
\]
Summing the upper-child chain and its attached subtrees gives
$\sum M=O(mL^2)$. Leaves have area $\le B^4$ and polynomial cost in
$L$. At each internal node the QFT calls, including conversions, have total capacity $O(M/B)$; including $V_m^\dagger$, this totals
$O(mL^2/B)\le m/2$. A capacity-$m_i$ call has width $\le\min(w,m_i)$.

Equation~\eqref{eq:old4.2} gives $\sum a^2\le mL^{O(1)}$.
For extension, $M/D\le v_0$ and $D\ge\sqrt M$; for permutation
encoding, $M/r\le v$ and $M/r\le\sqrt{3M}$. Thus
$\max a\le\min(w,\sqrt m)L^{O(1)}$. All other gates, including
routing and controls, total $mL^{O(1)}$. There are at most $e^{O(L)}$
local errors; a sufficiently large fixed $A'$ makes their sum at most
$e^{-AL}$ by~\eqref{eq:composition}.
\end{proof}

\subsection{Why a row extension works}
\label{sec:fourier-localization}

For $t\ge1$ and integers $0\le r<s$, split each word at letter $r$,
retain the smaller letters and both masks in $z$, and subtract $r$ from
the remaining letters. The induced tableau isometry $U_{t;s,r}$ satisfies
\begin{equation}
 S_rW_{t,s}=(I_z\otimes W_{t,s-r})U_{t;s,r}.
 \label{eq:old5.4}
\end{equation}
Lemma~\ref{lem:alphabet-factorization} proves its existence and compatibility
under successive splits.

\begin{lemma}[Row-cut estimate]\label{lem:old5.3}
Let $M,w,u,s,\Delta$ be positive integers with $1\le\Delta\le u/8$
and $u<s\le2M$. Put $r=u-2\Delta$, $t>1$, and
$v=\min(w,\lceil2M/u\rceil)$. On tableau pairs of size at most $M$
and shape contained in $s\times w$, let $\mathsf{Insert}$ append the original steps
below row $u$ beneath the $2\Delta$ residual upper rows, at their
recorded positions. Let $Q_{>v}$ project onto residual tableaux of width
greater than $v$. With inputs identified by row restriction and masks,
\begin{equation}
 \|U_{t;s,r}-(I\otimes\mathsf{Insert})(U_{t;u,r}\otimes I)\|
 +\|Q_{>v}U_{t;u,r}\|
 \le\frac{\operatorname{poly}(M)t^{-\Delta}}{\sqrt{1-t^{-2}}}.
 \label{eq:old5.5}
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:old4.5}]
Equation~\eqref{eq:old5.4} identifies the boundary with $W_{t,2\Delta}$.
A residual tableau of width at most $v$ has at most $2\Delta v$ cells, so the
length-overflow projector satisfies $\Pi_{\rm len}\preceq Q_{>v}$.
Equation~\eqref{eq:old5.5} therefore bounds both overflow and the
component outside the decoder's input subspace; the length test alone does not imply the width bound. The decoder has capacity
$2\Delta v=O(M/B)$. Lower paths have width
$\le\min(v_0,M/(u+1))\le v$, and their recorded positions permit
reversible insertion and mask erasure.

The first term of~\eqref{eq:old5.5} compares the inserted paths with
the full residual. Since $p=s-r$, encoding, merging, and inverse
basis change give
\[
 S_r^{-1}(I\otimes W_{t,p})U_{t;s,r}=W_{t,s},\qquad
 T_{t,s}^\dagger W_{t,s}=W_{1,s}.
\]
Here $D=s+v_0\ge\max(s,v_0,\sqrt M)$,
$D|h|=O(BL^2)$, and $|h|=L^2/\Delta\le1$ since $\Delta\ge B/4$,
so~\eqref{eq:old4.2} applies. The row-cut error is
$e^{-\pi L^2+O(L)}$. Equations~\eqref{eq:exceptional} and
\eqref{eq:composition} give error $e^{-AL}$, with all masks used by the inverse operations
and flags zero on the ideal component.
\end{proof}

\subsection{Implementation of the permutation encoding}
\label{sec:fourier-permutation-encoding}

The orbit of a word with distinct letters spans a regular representation of $S_k$ under permutations of its tensor factors. This gives an approximate implementation of $V_s$ for sufficiently large $s$. Repeatedly deforming,
restricting to half the alphabet, and undoing the deformation reduces
$s$. For $t>1$ and $\ell(\lambda)\le j\le c$, projection of both words in
$W_{t,c}|P,Q\rangle$ onto $[j]$ gives a positive multiple of
$W_{t,j}|P,Q\rangle$ with squared coefficient
\begin{equation}\label{eq:old5.6}
 \begin{aligned}
 &\frac{s_\lambda(1,t^{-2},\ldots,t^{-2(j-1)})}
 {s_\lambda(1,t^{-2},\ldots,t^{-2(c-1)})}
 =\prod_{(a,l)\in\lambda}
 \frac{1-t^{-2(j+l-a)}}{1-t^{-2(c+l-a)}}\\
 &\hspace{4cm}\ge(1-t^{-2(j+1-\ell(\lambda))})^{|\lambda|}.
 \end{aligned}
\end{equation}
Appendix~\ref{sec:fourier-split-proof} proves this formula. The final
inverse extension removes rows that are empty on the specified Fourier support.

\begin{algorithm}[htbp]
\caption{Permutation encoding}\label{alg:old5}
\begin{algorithmic}[1]
\Require $r,v,M$ as in Lemma~\ref{lem:old4.6}, global $L,A$; a permutation-register state of length $k\le M$ whose Fourier support lies in $r\times v$.
\Ensure $V_r$ of~\eqref{eq:old4.1} to error $e^{-AL}$.
\State $B\gets L^5$; $r'\gets r+\lceil r/B\rceil$
\State $J\gets\min\{j\ge0:M/\sqrt{2^jr'}\le2^{-\lceil2(A+2)L\rceil}\}$; $s\gets2^Jr'$
\State Prepare $s^{-k/2}\sum_{x\in[s]^k}|g,gx,x\rangle$; initialize masks from $k$.
\State Compute $f_0=\mathbf1_{\{x\text{ not injective}\}}$; clear $g$ controlled on $f_0=0$.
\For{$j=0,\ldots,J-1$}
 \State $t\gets\exp(4\pi BL^2/s)$
 \State Apply $T_{t,s}$ controlled on $f_0=\cdots=f_j=0$.
 \State Compute $f_{j+1}=\mathbf1_{\{\text{some letter}>s/2\}}$ on that branch.
 \State Apply $T_{t,s/2}^\dagger$ controlled on $f_0=\cdots=f_{j+1}=0$.
 \State $s\gets s/2$ \Comment{successful component given by~\eqref{eq:old5.6}}
\EndFor
\State Apply Algorithm~\ref{alg:extend} in reverse with parameters $(r,r',v,M)$ and $\mathcal E=\mathsf{Rect}$, controlled on all flags zero.
\State Uncompute external masks from $k$; \Return the paired words.
\end{algorithmic}
\end{algorithm}

Each halving uses $D=3s$, width $v$, and capacity $M$. Matching
letters in an injective pair $(gx,x)$ reconstructs and clears $g$.
The inverse extension has empty lower paths because the input Fourier
support has height at most $r$. Appendix~\ref{sec:fourier-alphabet-proof}
bounds initialization, failed flags, and resources. All loop bounds
and alphabet sizes are classical; reversal gives $V_r^\dagger$ with
the same error on its ideal image.

% Source component: 05_transport.tex

\section{Coherent changes of the Hecke basis}\label{sec:transport}

The Fourier recursion needs the vectors $W_{t,s}|P,Q\rangle$ with their
prescribed phases. We first transport their basis lines, then cancel the
phase on each line. Site reassociation and alphabet bisection reduce the
transport to the collective interactions in~\eqref{eq:old1.6}.

\begin{lemma}[Hecke basis change]\label{lem:old8.1}
Fix $A_0>0$.
For $M,r,w,D\le e^{O(L)}$, $D\ge\max(r,w,\sqrt M)$, $h\in[-1,0]$, and $D|h|\le L^{O(1)}$, the map $W_{1,r}|P,Q\rangle\mapsto W_{e^{-\pi h},r}|P,Q\rangle$ on tableau pairs of size $\le M$, height $\le r$, and width $\le w$, and its inverse have error $e^{-A_0L}$ using $ML^{O(1)}$ gates and calls to $\mathcal H_\pm(K,j,D)$ with
\begin{equation}\label{eq:old8.1}
 \sum K\le ML^{O(1)},\qquad j\le r,\quad K\le M,\quad K/D\le M/r.
\end{equation}
The retained $h$ is digitally encoded, and call errors $e^{-A_1L}$ suffice for sufficiently large fixed $A_1$.
\end{lemma}

\begin{definition}[Regularized connection operators]\label{def:old6.1}
Order the defining word before the reversed dual word, omitting blanks.
For a site block $A$, let $F^A_{uv}$ be the sum of
$|u\rangle\langle v|$ on defining sites and $-|v\rangle\langle u|$
on dual sites. For consecutive disjoint blocks $A,B,C$ and a bisection
$I=I_0\sqcup I_1$ into consecutive alphabet intervals, set
\[
 \Omega^I_{AB}=\sum_{u,v\in I}F^A_{uv}F^B_{vu},
 \qquad N_A=\sum_{u\in I_1}F^A_{uu}.
\]
For $h\in\mathbb R$, define the connection operators by
\begin{align}
 \Phi_I:\quad iY'&=h\left(\frac{\Omega^I_{AB}}x+
              \frac{\Omega^I_{BC}}{x-1}\right)Y,
              &&0<x<1,\label{eq:old6.1}\\
 C_{A,B}:\quad iY'&=\frac h x e^{ixN_B}\Omega^I_{AB}e^{-ixN_B}Y,
              &&0<x<\infty.\label{eq:old6.2}
\end{align}
Each maps incoming coefficients to outgoing coefficients after factoring
out the endpoint frame $P_x(H)=x^{-ihH}$. At a finite endpoint, $x$
denotes its distance and $hH$ its residue; at infinity use
$H=\Omega^{I_0}_{AB}+\Omega^{I_1}_{AB}$. Block indices on $\Phi_I$
and the dependence on $I,h$ on $C_{A,B}$ are suppressed.
For singleton $I$ only $\Phi_I$ is used. Existence and truncation error
are proved in Lemma~\ref{lem:connection-truncation}.
\end{definition}

Figure~\ref{fig:transport-tree} distinguishes the site reassociation $\Phi_I$
from alphabet splitting by the $C_{A,B}$ operators. The binary twist
identity relates transports on the two site trees (Lemma~\ref{lem:old6.4}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
    edge/.style={line width=.65pt},
    arrow/.style={-{Latex[length=4.5pt,width=3.5pt]},line width=.65pt},
    note/.style={font=\footnotesize,align=center,inner sep=2pt}]
  \node[font=\small] at (233,156) {Site blocks $A,B,C$; alphabet intervals $I=I_0\sqcup I_1$};
  % Top: trees before alphabet bisection.
  \begin{scope}[shift={(109,96)}]
    \draw[edge] (0,40)--(-20,20)--(-37,0) (-20,20)--(-7,0) (0,40)--(37,0);
    \foreach \x/\lab in {-37/A,-7/B,37/C}{\node[font=\small,anchor=north] at (\x,-2) {$\lab$};}
    \fill (0,40) circle (1.55pt) (-20,20) circle (1.55pt);
    \node[note,anchor=east] at (-24,20) {$AB$};
  \end{scope}
  \begin{scope}[shift={(357,96)}]
    \draw[edge] (0,40)--(20,20)--(37,0) (20,20)--(7,0) (0,40)--(-37,0);
    \foreach \x/\lab in {-37/A,7/B,37/C}{\node[font=\small,anchor=north] at (\x,-2) {$\lab$};}
    \fill (0,40) circle (1.55pt) (20,20) circle (1.55pt);
    \node[note,anchor=west] at (24,20) {$BC$};
  \end{scope}
  \draw[arrow] (161,117)--node[above,font=\small] {$\Phi_I$} node[below,note]{reassociate sites} (305,117);
  \draw[arrow] (109,77)--(109,48);
  \draw[arrow] (357,77)--(357,48);
  \node[note,anchor=west] at (119,64) {split alphabet\\$C_{A,B}C_{AB,C}$};
  \node[note,anchor=east] at (347,64) {split alphabet\\$C_{B,C}C_{A,BC}$};
  % Bottom: two actual copies of each site tree, one per alphabet half.
  \foreach \x/\lab in {62/I_0,156/I_1}{
    \begin{scope}[shift={(\x,6)}]
      \draw[edge] (0,31)--(-14,15)--(-25,0) (-14,15)--(-4,0) (0,31)--(25,0);
      \foreach \xx/\ll in {-25/A,-4/B,25/C}{\node[note,anchor=north] at (\xx,-2) {$\ll$};}
      \node[note,anchor=north] at (0,-17) {$\lab$};
    \end{scope}
  }
  \foreach \x/\lab in {310/I_0,404/I_1}{
    \begin{scope}[shift={(\x,6)}]
      \draw[edge] (0,31)--(14,15)--(25,0) (14,15)--(4,0) (0,31)--(-25,0);
      \foreach \xx/\ll in {-25/A,4/B,25/C}{\node[note,anchor=north] at (\xx,-2) {$\ll$};}
      \node[note,anchor=north] at (0,-17) {$\lab$};
    \end{scope}
  }
  \draw[arrow] (188,23)--node[above,font=\small] {$\Phi_{I_0}\Phi_{I_1}$} (278,23);
\end{tikzpicture}
\caption{The binary twist identity~\eqref{eq:old6.3}. The lower trees denote interval-restricted connection operators on the same registers.}
\label{fig:transport-tree}
\end{figure}

\begin{lemma}[Basis transformation up to phases]\label{lem:old6.2}
For $s,M\le e^{O(L)}$, $h\in[-1,0]$, a fixed product $S(h)$ of the connections~\eqref{eq:old6.1}--\eqref{eq:old6.2}, undoing the dual reversal, has $S(0)=I$ and
\[
 S(h)W_{1,s}|P,Q\rangle=e^{i\phi_{P,Q}(h)}W_{e^{-\pi h},s}|P,Q\rangle,
 \qquad\phi_{P,Q}(0)=0,
\]
for tableau pairs of size $\le M$, height $\le s$. It uses $O(L^2)$ levels of site reassociations and alphabet bisections, independent of the data.
\end{lemma}

\begin{lemma}[Phase correction]\label{lem:old6.3}
Under the hypotheses of Lemma~\ref{lem:old6.2}, a product of $O(L^2)$
calls to $S(a)$, its complex conjugate, and their inverses, at retained
$a\in[h,0]$, implements
$W_{1,s}|P,Q\rangle\mapsto W_{e^{-\pi h},s}|P,Q\rangle$
to error $e^{-A_0L}$ for any fixed $A_0>0$.
\end{lemma}

To construct the phase correction, write $S(a)v=e^{i\phi(a)}w(a)$, where $v,w(a)$
are real in word coordinates. Then $Q(a)=S(a)^{\mathsf T}S(a)$
satisfies $Q(a)v=e^{2i\phi(a)}v$.
Partition the oriented interval $[0,h]$ dyadically towards zero, ending
with a piece of length at most $1/(32K)$, where $K=e^{O(L)}$ is a bound
from Lemma~\ref{lem:old6.6}. For each piece $[a,b]$ and odd
$p=\Theta(L)$, put $a_j=a+(b-a)\sin^2(\pi j/(2p))$.
For every polynomial $P$ of degree less than $p$,
\begin{equation}\label{eq:phase-cancellation}
 P(b)-P(a)+2\sum_{j=1}^{p-1}(-1)^{j+1}P(a_j)=0.
\end{equation}
Thus the product
\begin{equation}\label{eq:phase-corrected-circuit}
 \widetilde T_h
 =S(h)\prod_{[a,b]}\prod_{j=1}^{p-1}Q(a_j)^{(-1)^{j+1}}
\end{equation}
cancels the polynomial approximation to each phase increment.
The $Q(a_j)$ are diagonal on the input basis; use increasing piece and
node indices. Transposes are implemented as
$S^{\mathsf T}=(\overline S)^\dagger$, with $h$ retained.

Appendix~\ref{app:transport} bounds the remainder and proves these lemmas.
Section~\ref{sec:interactions} supplies the collective evolutions required
by~\eqref{eq:old8.1}.

% Source component: 06_interactions.tex

\section{Simulating collective interactions}\label{sec:interactions}

Coupling both words to a shared auxiliary register realizes the target Hamiltonians using degree-four commutators of generators of tensor-power unitaries. The ideal
evolution restores the auxiliary vacuum. A superposition of basis changes controls the intermediate matrix norms and group sizes.

\begin{proposition}[Collective interactions from tensor powers]\label{prop:old9.1}
Let $K,j,D$ be positive integers with $j\le D$ and $K,D\le e^{O(L)}$, and fix $A>0$. On two words over $[j]$
of lengths at most $K$ and Schur--Weyl widths at most $D$, the map
\[
 |x,\psi\rangle\longmapsto |x\rangle e^{-ixH_\pm/D}|\psi\rangle,
 \qquad x\in[-1,1],
\]
where $H_\pm$ are the swap and contraction sums in~\eqref{eq:old1.6},
has error $e^{-AL}$. It uses $KL^{O(1)}$ other gates and tensor-power
calls $R_b$ of~\eqref{eq:tensor-power} satisfying
\begin{equation}\label{eq:old9.1}
 \sum_{\rm calls}b^2\le KL^{O(1)},\qquad
 \max_{\rm calls}b\le\max(1,K/D)L^{O(1)}.
\end{equation}
The time $x$ is retained; error includes all workspace. Each compiled
call, including a controlled call, is counted and requires error
$e^{-A'L}$ for a sufficiently large fixed $A'$.
\end{proposition}

\subsection{Constructing the coupling}\label{def:old9.2}

Each pulse acts within small letter groups, but the induced interaction
must couple every pair of letters. Figure~\ref{fig:sparse-covariance}
shows how the product $V=F_1WF_2$ yields dense auxiliary covariance.
The precise identity is proved in Lemma~\ref{lem:old9.3}.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,
    cell/.style={draw=black!65,line width=.35pt},
    note/.style={font=\footnotesize,align=center,inner sep=2pt}]
  \node[font=\small] at (233,103) {Auxiliary matrices $F_1,F_2$; two groups of two letters ($s=4$)};
  \foreach \x/\lab in {15/F_1,247/F_2}{
    \begin{scope}[shift={(\x,66)},x=15pt,y=-15pt]
      \foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
        \pgfmathtruncatemacro{\same}{(\i<2&&\j<2)||(\i>=2&&\j>=2)}
        \ifnum\same=1\fill[black!20] (\j,\i) rectangle ++(1,1);\fi
        \draw[cell] (\j,\i) rectangle ++(1,1);
      }}
      \draw[line width=.8pt] (0,2)--(4,2) (2,0)--(2,4);
      \node[font=\normalsize,anchor=south] at (2,-.14) {$\lab$};
      \node[note,anchor=north] at (2,4.1) {block diagonal};
    \end{scope}
  }
  \begin{scope}[shift={(131,66)},x=15pt,y=-15pt]
    \foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
      \pgfmathtruncatemacro{\same}{mod(\i,2)==mod(\j,2)}
      \ifnum\same=1
        \fill[black!20] (\j,\i) rectangle ++(1,1);
        \ifnum\i>1\ifnum\j>1
          \node[font=\small,inner sep=0pt] at (\j+.5,\i+.5) {$-$};
        \else\node[font=\small,inner sep=0pt] at (\j+.5,\i+.5) {$+$};\fi
        \else\node[font=\small,inner sep=0pt] at (\j+.5,\i+.5) {$+$};\fi
      \fi
      \draw[cell] (\j,\i) rectangle ++(1,1);
    }}
    \draw[line width=.8pt] (0,2)--(4,2) (2,0)--(2,4);
    \node[font=\normalsize,anchor=south] at (2,-.14) {$W_2\otimes I_2$};
    \node[note,anchor=north] at (2,4.1) {Walsh mixing\\$\pm1/\sqrt{2}$};
  \end{scope}
  \begin{scope}[shift={(363,66)},x=15pt,y=-15pt]
    \fill[black!20] (0,0) rectangle (4,4);
    \foreach \i in {0,...,3}{\foreach \j in {0,...,3}{\draw[cell] (\j,\i) rectangle ++(1,1);}}
    \draw[line width=.8pt] (0,2)--(4,2) (2,0)--(2,4);
    \node[font=\normalsize,anchor=south] at (2,-.14) {$V$};
    \node[note,anchor=north] at (2,4.1) {dense support};
  \end{scope}
  \node[font=\normalsize] at (103,36) {$\times$};
  \node[font=\normalsize] at (219,36) {$\times$};
  \node[font=\normalsize] at (335,36) {$=$};
  \fill[black!20] (15,-28) rectangle ++(10,10);\draw[cell] (15,-28) rectangle ++(10,10);
  \node[note,anchor=west] at (29,-23) {allowed entries};
  \draw[cell] (135,-28) rectangle ++(10,10);
  \node[note,anchor=west] at (149,-23) {zero entries};
  \node[font=\small,anchor=west] at (15,-46)
    {$V_{uv}^{\dagger}V_{ij}\ket{\Omega}=\dfrac{\delta_{ui}\delta_{vj}}{s}\ket{\Omega}$\qquad ($\ket{\Omega}$: auxiliary vacuum)};
\end{tikzpicture}
\caption{Auxiliary covariance from block-diagonal matrices and a Walsh transform (Lemma~\ref{lem:old9.3}).}
\label{fig:sparse-covariance}
\end{figure}

Write $\lceil u\rceil_2$ for upward rounding to a power of two. Let
$c_0$ be the pulse-count exponent for degree four in
Theorem~\ref{thm:old7.1}, and choose
\begin{equation}\label{eq:old9.2}
 \begin{gathered}
 h=\lceil L^{c_0}\rceil,\qquad m=(h+L+2)L^2,\qquad
 s=\lceil\max(D,4m)\rceil_2,\\
 r=\min\{s,\lceil\max(1,K/s)\rceil_2\},\qquad g=s/r.
 \end{gathered}
\end{equation}
Each word has length at most $sr$: its length is at most $K$ and also
at most $jD\le s^2$. Enlarge the alphabet to
$\mathbb C^2\otimes\mathbb C^g\otimes\mathbb C^r$, initially placing
all data in set $0$. Each set has $g$ groups of $r$ letters. Write
\[
 P_\gamma=I_2\otimes|\gamma\rangle\langle\gamma|\otimes I_r,
 \qquad \Pi(X)=\sum_{\gamma=1}^gP_\gamma XP_\gamma
\]
for the group projections and the pinching map $\Pi$, which sets intergroup blocks to zero.
Use $R_A=E^A$ and $R_B=E^B$ for swaps, or $R_B=-(E^B)^{\mathsf T}$
for contractions, and put
\[
 T_R=R^{\mathsf T}/r,\qquad J_R(Z)=r\operatorname{Tr}(T_RZ).
\]
Trace and transpose concern alphabet indices. A matrix $M$ on these
indices acts physically as $M$ for $R=E$, and as $\overline M$ for
$R=-E^{\mathsf T}$.

For $a=1,2$, put independent position and momentum coordinates on each
entry of the $(1,0)$ block within every group:
\begin{equation}\label{eq:old9.3}
 \mathsf Q_{a,uv}=\frac{q+iq'}{\sqrt{2r}},\qquad
 \mathsf P_{a,uv}=\frac{p+ip'}{\sqrt{2r}},\qquad
 p=-i\partial_q,\quad p'=-i\partial_{q'}.
\end{equation}
All other entries vanish. The auxiliary vacuum is
$\Omega=\bigotimes_q\pi^{-1/4}e^{-q^2/2}$.
Let $F_a$ be the nonzero $s\times s$ block of
$(\mathsf Q_a-i\mathsf P_a)/\sqrt2$. Its entries are creation operators,
so $F_e^\dagger\Omega=0$ and
$F_e^\dagger F_f\Omega=\delta_{ef}\Omega/r$ for allowed entries $e,f$.
Set $W=W_g\otimes I_r$, where
$(W_g)_{xy}=(-1)^{x\cdot y}/\sqrt g$; let $M_1$ exchange the two sets
and $M_2=I_s\oplus W^\dagger$. The elementary pulses are $e^{-itH}$,
where
\begin{equation}\label{eq:old9.4}
 H=J_R(M_a^\dagger ZM_a),\qquad
 Z=\lambda X+\overline\lambda X^\dagger,
 \quad X\in\{\mathsf Q_a,\mathsf P_a\},\quad\lambda\in\{1,i\}.
\end{equation}
In the coordinate basis of $X$, each group undergoes a tensor-power
unitary. The integral derivative formula for matrix exponentials shows
that these pulses preserve the Schwartz domain.

\begin{lemma}[Degree-four commutator identity]\label{lem:old9.3}
For the construction in Section~\ref{def:old9.2}, put
\[
 G_R=\left[J_R\!\begin{pmatrix}0&F_1\\0&0\end{pmatrix},
 J_R\!\begin{pmatrix}0&0\\WF_2&0\end{pmatrix}\right].
\]
For every input state $\psi$ supported on set $0$ tensored with the vacuum,
\begin{equation}\label{eq:old9.5}
 \begin{aligned}
 \operatorname{Re}[G_{R_A}^\dagger,G_{R_B}](\psi\otimes\Omega)
 &=\left(s^{-1}\sum_{u,v\le s}(R_A)_{vu}(R_B)_{uv}\psi\right)\otimes\Omega\\
 &=\begin{cases}
 (H_+\psi/s)\otimes\Omega,&R_B=E^B,\\
 (-H_-\psi/s)\otimes\Omega,&R_B=-(E^B)^{\mathsf T}.
 \end{cases}
 \end{aligned}
\end{equation}
Here $\operatorname{Re}X=(X+X^\dagger)/2$, and $H_\pm$ act on $[s]$.
After multiplication by $-i$, the left-hand generator is a bounded real
combination of a constant number of degree-four Lie monomials in the
skew-adjoint generators $-iH$ of~\eqref{eq:old9.4}.
\end{lemma}
\begin{proof}
For commuting auxiliary entries,
$[J_R(X),J_R(Y)]=J_R([X,Y])$. Hence
\[G_R=J_R(\operatorname{diag}(F_1WF_2,-WF_2F_1)).\]
Only its first block acts on set-$0$ data. For $V=F_1WF_2$, matching contractions
leave $r$ intermediate indices, each of Walsh weight $1/g$, giving
\[
 V_{uv}^\dagger V_{ij}\Omega
 =\delta_{ui}\delta_{vj}\frac{r}{gr^2}\Omega
 =\delta_{ui}\delta_{vj}\frac{\Omega}{s}.
\]
This proves both adjoint orders in~\eqref{eq:old9.5}. Expressing each
block by its Hermitian combinations in~\eqref{eq:old9.4} and taking
the skew-Hermitian part gives the real Lie polynomial.
\end{proof}

\subsection{Controlling and implementing the pulses}

The ideal coupling is invariant under the corresponding simultaneous basis changes on the two word registers.
Averaging over these changes bounds intermediate moments while the
register encoding the choice of basis is preserved.

\begin{lemma}[Approximate unitary designs {\cite[Lemma 3 and Corollary 7]{BHH16}}]\label{lem:old9.4}
Fix a finite inverse-closed set of two-qubit gates with algebraic entries
generating a dense subgroup of $\mathrm{SU}(4)$. For integers $b\ge2$, $t\ge1$,
$s=2^b$, and $0<\delta<1$, a product of
$\operatorname{poly}(b,t,\log(1/\delta))$ independent uniformly chosen
gates, at uniformly chosen adjacent pairs on a line of $b$ qubits,
has distribution $\nu$ satisfying
\[
 \left|\mathbb E_{U\sim\nu}M(U)-\mathbb E_{U\sim\mathrm{Haar}}M(U)\right|
 \le\delta,\qquad
 M(U)=\prod_{a=1}^{u}U_{i_aj_a}\overline{U_{k_a\ell_a}},\quad u\le t.
\]
The polynomial depends only on the gate set.
\end{lemma}
Testing matrix units in the cited moment-channel bound gives the
entrywise estimate. Controlled single-qubit rotations prepare a superposition of gate and location choices; controlled implementation adds $\operatorname{poly}(b)$ cost.

Let $\mathcal B_U$ apply $I_2\otimes U$ to both words for $H_+$, and
its conjugate to the second word for $H_-$. A step starts in
\begin{equation}\label{eq:design-input}
 \psi_0=\sum_\zeta\sqrt{p_\zeta}|\zeta\rangle
 \mathcal B_{U_\zeta}|\psi_{\rm data}\rangle\otimes\Omega,
\end{equation}
where $(p_\zeta,U_\zeta)$ is the design distribution. The following
estimate justifies both the product formula and the finite pulse circuits.

\begin{lemma}[Moments along short pulse sequences]\label{lem:old9.5}
Choose~\eqref{eq:old9.2} and a $4m$-design of error $e^{-CmL}$ for
sufficiently large $C$. In~\eqref{eq:design-input}, let the input be a unit vector supported on set $0$, with word lengths $\le sr$ and widths $\le s$. After at most $h$
pulses independent of the design seed~\eqref{eq:old9.4} of durations $|t|\le L^{-B}$,
for sufficiently large $B=B(c_0)$, the state $\psi$ satisfies
\begin{align}
 \|[H_1,[\ldots,H_l]]\psi\|&\le e^{O(L)}L^{O_{c_0}(l)},
 &&1\le l\le L+1,\label{eq:old9.6}\\
 \|\operatorname{Tr}(Y^{2L})\psi\|&\le e^{O(L)}L^{O_{c_0}(L)},
 &&Y=Z\ \text{or}\ \Pi(M_aT_RM_a^\dagger).\label{eq:old9.7}
\end{align}
A length-one bracket is $H_1$. The bounds allow reference systems.
\end{lemma}

Choose sufficiently large fixed constants $C_*,C_1,C_2$ as in
Appendix~\ref{app:moments}; use grid spacing at most $e^{-C_1L}$.
Put $b=2r\lceil L^{C_*}\rceil$, $q=\lceil2L^{C_*}\rceil$, and
$N=\lceil L^{C_2}\rceil$. Allocate all $g$ groups when $K\ge s$,
and $hK$ sparse address slots otherwise.

\begin{algorithm}[htbp]
\caption{Simulation on the padded alphabet $[s]$}\label{alg:old7}
\begin{algorithmic}[1]
\Require The parameters above, two set-$0$ words $X$ of lengths $\le\min(K,sr)$ and widths $\le D$, and retained $y$ with $|y|\le s/D$.
\Ensure $|y,\psi\rangle\mapsto |y\rangle e^{-iyH_\pm^{(s)}/s}|\psi\rangle$ with error $e^{-AL}$.
\State Set $\eta=1$ for swaps and $\eta=-1$ for contractions.
\State From $y$, reversibly evaluate Algorithm~\ref{alg:old6} for
$Y=-i\eta\sgn(y)\operatorname{Re}[G_{R_A}^\dagger,G_{R_B}]$,
$k=4$, $\nu=0$, at its formal scale $\sigma=(|y|/N)^{1/4}$.
\For{$\ell=1,\ldots,N$}
 \State Prepare the seed, basis change, and vacuum of~\eqref{eq:design-input}.
 \State Implement each resulting pulse~\eqref{eq:old9.4} by Algorithm~\ref{alg:grouped-pulse}.
 \State Reverse those preparations. \Comment{ideal step: $e^{-iyH_\pm^{(s)}/(Ns)}$}
\EndFor
\State Uncompute the time arithmetic.
\end{algorithmic}
\end{algorithm}

\begin{algorithm}[htbp]
\caption{Implementation of a pulse on separate groups}\label{alg:grouped-pulse}
\begin{algorithmic}[1]
\Require $(R,a,Z,t)$ specifying~\eqref{eq:old9.4}, group dimension $b$, and repetition count $q$ as above. Group $\gamma$ has length $k_\gamma$ and matrix $Z_\gamma$, the $2r\times2r$ block of $P_\gamma ZP_\gamma$.
\Ensure Approximate $e^{-itJ_R(M_a^\dagger ZM_a)}$ when every group satisfies $k_\gamma\le b^2$ and $\|\operatorname{pad}_b(tZ_\gamma/q)\|\le1$.
\State Apply the physical $M_a$, route by group, and use the coordinate basis of $Z$.
\For{each allocated group $\gamma$}
 \State Compute its length $k_\gamma$ and flag $f_\gamma=\mathbf1_{\{k_\gamma>b^2\}}$.
 \State On $f_\gamma=0$, compact into capacity $b^2$ and compute the Hermitian matrix
 $A_\gamma=\operatorname{pad}_b(-tZ_\gamma/q)$ for $R=E$, or
 $\operatorname{pad}_b(tZ_\gamma^{\mathsf T}/q)$ for $R=-E^{\mathsf T}$.
 \State Apply $C_{f_\gamma=0}(R_b(A_\gamma)^q)$; uncompute the matrix, compaction, and flag.
\EndFor
\State Reverse the coordinate change, routing, and physical basis change.
\end{algorithmic}
\end{algorithm}

Here $\operatorname{pad}_b$ rounds conjugate-paired entries and pads by
zeros; empty groups use zero matrices. The circuit checks only the length bound.
Equation~\eqref{eq:old9.7} bounds components violating the matrix-norm bound; on these components the circuit $R_b$ need not approximate the target.
Equation~\eqref{eq:old9.5} justifies reversing the seed and vacuum
preparations.

For the original alphabet, take $y=xs/D$. Swaps preserve $[j]$.
For contractions let $V=(-1)^{N_{A,\mathrm{out}}}$, counting letters of
word $A$ outside $[j]$. The average
$\tfrac12(H_-^{(s)}+VH_-^{(s)}V)$ preserves $[j]$ and restricts there
to $H_-^{(j)}$: one-outside-index terms cancel and two-outside-index
terms annihilate the input. Implement this average by the $k=1$ case
of Theorem~\ref{thm:old7.1}, using Algorithm~\ref{alg:old7} for its
pulses. Appendix~\ref{app:moments} proves the error and resource bounds;
Appendix~\ref{app:positive} gives the alternative using collective swaps.

% Source component: 03_matrix_rotations.tex

\section{Tensor-power unitaries via matrix multiplication}
\label{sec:matrix}\label{sec:matrix-rotations}

To prove Lemma~\ref{lem:old10.1}, use the circuit in
Figure~\ref{fig:tensor-power}: the encoding makes $U^{\otimes k}$ a
linear substitution on Gaussian polynomials, while the saved tableau
index is unaffected.

\begin{figure}[!htbp]
\centering
{\small\textbf{(a)}\quad Matrix-controlled tensor-power circuit\par\smallskip
\begin{quantikz}[row sep=.22cm,column sep=1.0cm]
 \lstick{$\ket{H}$} & \gate[2]{\begin{gathered}\text{Compute}\\[-1pt]\widetilde U\approx e^{iH}\end{gathered}} & \qw & \gate[2]{\begin{gathered}\text{Uncompute}\\[-1pt]\widetilde U\end{gathered}} & \rstick{$\ket{H}$}\qw \\
 \lstick{$\ket{0}$} & \qw & \gate[3]{\begin{gathered}\text{Matrix-product}\\\text{shears}\\[-1pt]\text{\scriptsize panel (b)}\end{gathered}} \wire[l][1]["\scriptstyle\widetilde U"']{q} & \qw & \rstick{$\ket{0}$}\qw \\
 \lstick{$\ket{0}$} & \gate{\text{Vacuum}} & \wire[l][1]["\scriptstyle w"']{q} & \gate{\text{Vacuum}^{\dagger}} & \rstick{$\ket{0}$}\qw \\
 \lstick{$\ket{\psi}$} & \gate[2]{\text{Encode}} & \wire[l][1]["\scriptstyle z"']{q} & \gate[2]{\text{Encode}^{\dagger}} & \rstick{$U^{\otimes k}\ket{\psi}$}\qw \\
 \lstick{$\ket{0}$} & \qw & \wire[l][1]["\scriptstyle{\lambda,P}"']{q} & \qw & \rstick{$\ket{0}$}\qw
\end{quantikz}\par\smallskip
\footnotesize Encode: Schur basis change, occupation numbers and Gaussian coordinates.\par}
\medskip
{\small\textbf{(b)}\quad Ideal coordinate updates ($z,w\in\mathbb C^{a\times a}$, $U=e^{iH}$)\par\smallskip
\begin{quantikz}[row sep=.25cm,column sep=.40cm]
 \lstick{$z$} & \gate[2]{w\gets w+\overline U z} & \gate[2]{z\gets z-U^{\mathsf T}w} & \gate[2]{w\gets w+\overline U z} & \swap{1} & \rstick{$\overline U z$}\qw \\
 \lstick{$w$} & \qw & \qw & \qw & \targX{} & \rstick{$-U^{\mathsf T}w$}\qw
\end{quantikz}\par}
\caption{Tensor-power circuit (Algorithm~\ref{alg:old8}), with ideal output labels. Each shear uses a matrix product; Lemma~\ref{lem:rounded-shears} bounds the finite-grid error.}
\label{fig:tensor-power}
\end{figure}

For an occupation number $u\ge0$, define
\begin{equation}\label{eq:old10.1}
 f_u(z)=\frac{z^u e^{-|z|^2/2}}{\sqrt{\pi u!}},\qquad z\in\mathbb C.
\end{equation}
For an $a\times a$ array $\mathbf u=(u_{ji})$ of total count at most
$l\le a^2$, let $B_a|\mathbf u\rangle=\prod_{j,i}f_{u_{ji}}(z_{ji})$
in $L^2(\mathbb C^{a\times a})$ with Lebesgue measure. Column $i$
represents a tableau row, and index $j$ represents a letter. An empty
column is a Gaussian vacuum.

\begin{lemma}[Polynomial action]\label{lem:polynomial-action}
The occupation-number encoding $B_a$ is an isometry. On a symmetric row,
$U^{\otimes m}$, $U\in U(a)$, becomes $f(z)\mapsto f(U^{\mathsf T}z)$.
The three shears
\[
 w\leftarrow w+\overline U z,\qquad
 z\leftarrow z-U^{\mathsf T}w,\qquad
 w\leftarrow w+\overline U z,
\]
followed by exchange send $(z,w)$ to
$(\overline U z,-U^{\mathsf T}w)$. Their wavefunction action is
$f(z,w)\mapsto f(U^{\mathsf T}z,-\overline U w)$, implementing the
required substitution and preserving the auxiliary Gaussian vacuum.
\end{lemma}

\begin{lemma}[Reversible matrix products]\label{lem:old10.2}
For fixed $\tau>\omega$ and integers $a,p\ge1$, the exact product of two retained
$a\times a$ integer matrices with signed $p$-bit entries can be written
into a fresh register in
$O_\tau(a^\tau\poly(p+\log(2a)))$ gates, with all other work registers restored to zero.
\end{lemma}

The encoding circuit in Figure~\ref{fig:tensor-power} applies the Schur transform,
retains $\lambda,P$, replaces $P$ by the tableau $P_{\rm row}(\lambda)$ numbered in row order, and applies the inverse Schur transform. For
each symmetric row it computes the sorted multiset $\mu_i$ coherently,
uses it to reverse the state preparation in Lemma~\ref{lem:old2.16}, and converts $\mu_i$ to counts $u_{ji}$.
Lemma~\ref{lem:old10.7} encodes these counts on the finite Gaussian grid.
The inverse restores $P$ and clears the saved shape. Both directions
use two Fourier calls.

\begin{algorithm}[htbp]
\caption{Matrix-controlled tensor-power unitary}\label{alg:old8}
\begin{algorithmic}[1]
\Require Retained $H=H^\dagger\in\mathbb C^{a\times a}$ with $\|H\|\le1$;
a word $X$ of length $k\le l\le a^2$; target error $e^{-AL}$.
\Ensure $|H,k,\psi\rangle\mapsto|H,k\rangle(e^{iH})^{\otimes k}|\psi\rangle$ with error $e^{-AL}$.
\State Set $\kappa=\lceil CL\rceil$ for a sufficiently large fixed $C$;
compute $\widetilde U$ with $\|\widetilde U-e^{iH}\|\le2^{-2\kappa}$.
\State Apply $\mathsf{Encode}$ and prepare the auxiliary Gaussian array $w$.
\State Apply the shears of Lemma~\ref{lem:polynomial-action} using
$\widetilde U$, then exchange $z,w$.
\State Reverse the vacuum preparation, apply $\mathsf{Encode}^{\dagger}$,
and uncompute $\widetilde U$ from $H$.
\end{algorithmic}
\end{algorithm}
In Figure~\ref{fig:tensor-power}, the matrix register stores
$\widetilde U$, not an oracle for $U$. Each shear is a rounded modular
addition on the grid specified by $\kappa$; Lemma~\ref{lem:rounded-shears}
gives its implementation and error bound.

\begin{proof}[Proof of Lemma~\ref{lem:old10.1}]
Schur--Weyl duality shows that $U^{\otimes k}$ fixes $P$.
Every adjacent transposition within a row of $P_{\rm row}$ acts as
$+1$ by~\eqref{eq:old2.1}; after substituting $P_{\rm row}$, the word
therefore belongs to $\bigotimes_i\operatorname{Sym}^{\lambda_i}(\mathbb C^a)$.
The sorted multiset is constant on each symmetric row, so computing
it supplies the control required by the inverse state preparation.
This proves the occupation conversion, with total count $k\le a^2$.
Lemma~\ref{lem:polynomial-action} gives the ideal middle circuit.
Lemma~\ref{lem:rounded-shears}, including its comparison of actual finite
encoders with cell averages, gives the same action to error $e^{-AL}$
after increasing the local precision. Reversing the encoders restores
the word and clears all ancillary registers.

The encoding and its inverse use four Schur transforms, hence four
Fourier calls of capacity $l$ by Lemma~\ref{lem:schur-reduction}.
Routing and Gaussian operations cost $a^2L^{O(1)}$. Taylor evaluation
and the three shears cost $a^\tau L^{O_\tau(1)}$ by
Lemma~\ref{lem:old10.2}. Equation~\eqref{eq:composition} adds their local
errors; the bound is uniform in retained $H,k$ by the block-diagonal
norm identity in Section~\ref{sec:error-estimates}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:polynomial-action}]
Polar integration gives $\langle f_u,f_v\rangle=\delta_{uv}$.
The multinomial theorem sends a pure symmetric tensor $v^{\otimes m}$ to
$\pi^{-a/2}e^{-\|z\|^2/2}(v^{\mathsf T}z)^m/\sqrt{m!}$.
These tensors span the symmetric power, and
$(Uv)^{\mathsf T}z=v^{\mathsf T}U^{\mathsf T}z$.
Multiplying the shear matrices gives the coordinate map; its inverse
substitutes $U^{\mathsf T}z$ in the data and a unitary transform in the
auxiliary Gaussian.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old10.2}]
Fix a rational identity of side $v$ and rank $R<v^\tau$ as in
\eqref{eq:rational-exponent}, and pad $a$ to a power of $v$.
Clear its fixed denominators, recurse on blocks, and perform the exact
divisions. The number of arithmetic operations is
\[
 O_\tau\!\left(\sum_{j<\lceil\log_v a\rceil}R^j(a/v^j)^2+1\right)
 =O_\tau(a^\tau).
\]
Linear combinations add $O_\tau(1)$ bits per level; multiplication
at a leaf doubles the bit length once. Thus operands have
$O_\tau(p+\log(2a))$ bits. Lemmas~\ref{lem:old2.1} and~\ref{lem:old2.2}
give the reversible cost and erase intermediates.
\end{proof}

\begin{lemma}[Exact rational identity {\cite[Cor.~4.4]{Pas26}}]
\label{lem:rational-identity}
For every fixed $\tau>9/4$, computable integers $v\ge2$ and $R<v^\tau$
and rational coefficients specify an exact bilinear algorithm for
multiplying $v\times v$ matrices using $R$ scalar multiplications.
Consequently $\omega$ in~\eqref{eq:rational-exponent} is at most $9/4$.
\end{lemma}

\appendix

% Source component: app_circuits.tex

\section{Circuit primitives and error bounds}\label{app:circuits}

\subsection{Reversible arithmetic and routing}\label{sec:reversible-arithmetic}

\begin{lemma}[Reversible evaluation {\cite{Ben73}}]\label{lem:old2.1}
A size-$T$ Boolean circuit for $f$ (including input/output wires) gives $|x,y,0\rangle\mapsto|x,y\oplus f(x),0\rangle$ in $O(T)$ gates. A bijection with size-$T$ circuits in both directions can be evaluated in place at the same cost.
\end{lemma}

\begin{lemma}[Elementary functions {\cite{Bre76}}]\label{lem:old2.2}
On $p$-bit dyadic inputs, arithmetic, square root, logarithm, exponential, sine, cosine and arctangent on fixed compact domains admit $\poly(p)$ bit complexity for absolute error $2^{-p}$. Division requires divisor magnitude at least $2^{-p}$. Binary scaling extends this to positive $p$-bit logarithm and square-root inputs and arguments of magnitude $O(p)$ for exponential and trigonometric functions.
\end{lemma}

For the extended domains, scale, halve and square, or reduce modulo $2\pi$, using $O(p)$ extra bits. Apply Lemma~\ref{lem:old2.1} to the evaluations, with fixed outputs on invalid strings.

\begin{lemma}[Controlled elementary gates {\cite[Sec.~4.3]{NC10}}]
\label{lem:old2.3}
Controlling a one- or two-qubit unitary on one extra qubit costs
$O(1)$ one- and two-qubit gates, preserving its specified phase.
Consequently, a rotation by an angle held in a $p$-bit register can
be implemented with $O(p)$ fixed-angle controlled rotations.
\end{lemma}

\begin{lemma}[Sorting networks {\cite{Bat68}}]\label{lem:old2.4}
For $m\ge2$ there is an explicitly constructible, data-independent
sorting network with $O(m\log^2m)$ comparators.
\end{lemma}

\begin{lemma}[Reversible routing]\label{sec:routing}\label{lem:reversible-routing}
An array of $m$ records of $a$ bits can be stably sorted and the sorting
undone in $O(m(a+\log(2m))\log^2(2m))$ elementary gates, retaining
comparison bits between the two operations. Compaction, sorted joins,
and segmented prefix sums have the same bound up to a logarithmic
factor. For coherent list lengths totaling at most $m$, algorithms on
each list can use fixed dyadic capacity schedules with logarithmic
overhead.
\end{lemma}
\begin{proof}
Append original positions to break ties. Replace each comparator in
Lemma~\ref{lem:old2.4} by a reversible comparison and controlled swap;
reverse the network after processing the sorted data. Prefix operations
use a fixed binary tree, retaining its intermediate sums.
For lengths in $(u/2,u]$, at most $\lfloor2m/u\rfloor$ lists occur.
Reserve that many capacity-$u$ slots at each dyadic $u\le2m$, route
records by scale, and reverse the routing. The reserved capacity is
$O(m)$ per scale, and there are $O(\log(2m))$ scales.
\end{proof}

\begin{lemma}[Finite gate synthesis~\cite{DN06}]\label{lem:synthesis}
Fix a finite inverse-closed set $\mathcal G$ of one- and two-qubit gates
whose circuits on $k$ qubits can approximate every element of
$\mathrm{SU}(2^k)$ arbitrarily well for $k=1,2,3$.
Assume that for each $G\in\mathcal G$, a deterministic classical algorithm,
given $p$, approximates the real and imaginary parts of every entry of $G$
to absolute error at most $2^{-p}$ in time polynomial in $p$.

Any uniform circuit family in Definition~2.1 admits uniform synthesis
over $\mathcal G$. For a circuit of $T\ge 1$ gates and $0<\delta<1/2$,
the synthesized circuit uses $O_{\mathcal G}(T\,\mathrm{polylog}(T/\delta))$
gates and one additional qubit initialized to zero. Its error is at most
$\delta$ in the sense of (2.1), including the phase and the return of the
additional qubit to zero. This guarantee also applies to controlled operations.
\end{lemma}

\begin{proof}
For a target gate $U\in\mathrm{U}(d)$, $d\in\{2,4\}$, use the same flag
qubit throughout and replace $U$ by $U\oplus U^\dagger\in\mathrm{SU}(2d)$.
On flag zero this acts as $U$ with its specified phase.
With $m=\lceil 1/\delta\rceil$, apply Solovay--Kitaev synthesis to each
embedded gate to operator-norm error $1/(mT)$. The ideal embedded gates
leave the flag at zero, so (A.1) bounds the total error by $1/m\le\delta$.

For the fixed library, hard-code constant-accuracy nets as finite lists
of gate words. Definition~2.1 and the hypothesis
on $\mathcal G$ supply the target and library matrices to the working
precision required by the synthesis algorithm. Using finite-precision
arithmetic with slack in the approximation tests, the compiler selects
the gate words from the instance and the binary integer $m$. It can then
print their gate descriptions at any requested precision $p$ without
changing the words. The synthesis takes polynomial time in $T$, the parameter bit lengths,
$\log m$, and $p$. Padding with inverse pairs if necessary makes the
output length at least $T$ without changing the asymptotic gate bound.
This gives the uniformity required in Definition~2.1.
\end{proof}

\subsection{Fourier transforms and state preparation}\label{sec:small-fourier}

\begin{lemma}[Symmetric-group QFT {\cite[Thms.~1.1, 4.2, 4.3]{RRZ26}}]
\label{lem:old2.5}
For $k\ge2$ and $0<\delta\le1/2$, the transform $F_k$ in Young's orthogonal basis
in~\eqref{eq:old1.2}, in coset-digit and tableau-path encodings, has a
uniform implementation using
$O(k^{5/2}\polylog(k/\delta))$ one- and two-qubit gates and
$O(k\log k+\polylog(k/\delta))$ qubits.
Its error, including the returned zero workspace and the prescribed
induction phases, is at most $\delta$ in operator norm.
\end{lemma}

For base capacities $k\le L^{O(1)}$, convert encodings by reversible
polynomial-size circuits. In an image list the last coset digit is
$g(k)$; remove the cycle $(g(k),\ldots,k)$ and recurse. Convert tableau
paths by scanning successive corners. A base circuit for superpositions of lengths at most $m$
call is the fixed product of circuits for $0\le k\le m$, each controlled
on its length; this extra factor is polynomial in $L$.

\begin{lemma}[QFT over $\mathbb Z_{2^p}$ {\cite[Sec.~5.1]{NC10}}]\label{lem:old10.3}\label{sec:fourier-amplification}
For $p\ge1$, the map
$|j\rangle\mapsto2^{-p/2}\sum_{k=0}^{2^p-1}e^{2\pi ijk/2^p}|k\rangle$
uses $O(p^2)$ elementary gates. Its inverse uses the negative phase.
Centered grids are obtained by explicit diagonal phases and shifts
at the same cost.
\end{lemma}

\begin{lemma}[Amplitude amplification {\cite[Thm.~2]{BHMT02}}]
\label{lem:old10.4}
Let a unitary preparation send its initialized input to
$\sin\theta\,|\varphi\rangle+\cos\theta\,|\varphi^\perp\rangle$,
where $0\le\theta\le\pi/2$ and the two unit vectors lie in orthogonal
success and failure subspaces. The usual product of the input and
success reflections, with its global sign retained, has success
component $\sin((2r+1)\theta)|\varphi\rangle$ after $r\ge0$ rounds.
It uses $2r+1$ preparation/inverse calls and $O(r)$ reflections.
\end{lemma}

\begin{lemma}[Continuous Fourier transform {\cite[Ch.~5]{SS03}}]
\label{lem:old10.5}
The map
\[
 \mathcal Ff(\xi)=(2\pi)^{-1/2}\int_{\mathbb R}e^{-ix\xi}f(x)\,dx
\]
extends to a unitary on $L^2(\mathbb R)$, also for Hilbert-space-valued
functions. On Schwartz functions,
$\mathcal F(f')=i\xi\mathcal Ff$ and
$(\mathcal Ff)'=-i\mathcal F(xf)$.
\end{lemma}

\subsection{Elementary norm estimates}\label{sec:error-estimates}
With compatible zero-ancilla embeddings suppressed, telescoping on the ideal intermediate subspaces gives
\begin{equation}\label{eq:composition}
 \|U_r\cdots U_1-V_r\cdots V_1\|\le\sum_i\|U_i-V_i\|.
\end{equation}
Multiplication by $U^\dagger$ gives the same error for the inverse on the ideal image. Tensoring with an identity preserves the norm. If the operations retain a common label $x$, their error operator is block diagonal, with norm $\sup_x\|U_x-V_x\|$. For an isometry $V$, contractions $A,B$ and an orthogonal projector $\Pi$,
\begin{equation}\label{eq:exceptional}
 \|(A-B)V\|\le\|(A-B)\Pi V\|+2\|(I-\Pi)V\|.
\end{equation}
The second term bounds the contribution from outside the specified input subspace;
$\Pi$ is used only in the analysis.

\begin{lemma}[Induced channel error {\cite[Ch.~9]{NC10}}]\label{lem:channel-error}
For isometries $U,V$ with $\|U-V\|\le\delta$, the induced channels obey
$\|\mathcal U-\mathcal V\|_\diamond\le2\delta$.
\end{lemma}
\begin{proof}
For any reference system, write the difference of output density
operators as $(U-V)\rho U^\dagger+V\rho(U^\dagger-V^\dagger)$.
The trace norm is at most $2\delta\|\rho\|_1$.
\end{proof}

% Source component: app_representations.tex

\section{Representation-theoretic identities}\label{app:representations}

\label{sec:representations}
The following standard identities fix the bases and normalizations used in the circuits.

\begin{lemma}[Young's orthogonal form {\cite{Sag01}}]
\label{lem:young-orthogonal}
Let $\lambda\vdash k$ and $[\lambda]=\mathbb C[\SYT(\lambda)]$.
There is a real orthogonal representation $\rho^\lambda$ of $S_k$ with
\begin{equation}
 \rho^\lambda(s_i)|T\rangle
 =a^{-1}|T\rangle+\sqrt{1-a^{-2}}\,|s_iT\rangle,
 \qquad a=c_T(i+1)-c_T(i),
 \label{eq:old2.1}
\end{equation}
where $s_i=(i,i+1)$, $c_T(i)$ is column minus row of entry $i$, and
$s_iT$ exchanges entries $i,i+1$. If the exchange is not standard,
the second term is zero; then $a=1$ in a row and $a=-1$ in a column.
\end{lemma}

\begin{lemma}[Schur orthogonality {\cite{Sag01}}]
\label{lem:schur-orthogonality}
For a finite group $\Gamma$ and a complete set of inequivalent unitary
irreducibles $\rho^\alpha$ of dimensions $d_\alpha$,
\[
 \frac1{|\Gamma|}\sum_{g\in\Gamma}
 \rho^\alpha(g)_{ij}\overline{\rho^\beta(g)_{uv}}
 =\frac{\delta_{\alpha\beta}\delta_{iu}\delta_{jv}}{d_\alpha}.
\]
Thus the matrix coefficients $\sqrt{d_\alpha/|\Gamma|}\rho^\alpha(g)_{ij}$
form an orthonormal basis for counting measure; in particular,
\eqref{eq:old1.2} is unitary.
\end{lemma}

\begin{lemma}[Schur--Weyl duality {\cite[Sec.~4.2.4]{GW09}}]
\label{lem:schur-weyl}
For $k,d\ge1$, the tensor-power action of $U(d)$ and permutations of the tensor factors by $S_k$ commute, with decomposition
\begin{equation}
 (\mathbb C^d)^{\otimes k}
 \cong\bigoplus_{\substack{\lambda\vdash k\\\ell(\lambda)\le d}}
 V_\lambda^d\otimes[\lambda],
 \label{eq:old2.2}
\end{equation}
Here $V_\lambda^d$ has highest weight $\lambda$, and $[\lambda]$ is
the irreducible $S_k$ representation on standard tableaux of shape
$\lambda$. Each pair occurs once.
\end{lemma}

\begin{lemma}[Unitary branching {\cite[Sec.~8.1.1]{GW09}}]
\label{lem:unitary-branching}
Let $\lambda$ be a partition with at most $d\ge2$ rows, padded by
zeros. Its irreducible $U(d)$ representation restricts to the upper-left
$U(d-1)$ as
\[
 V_\lambda^d\big|_{U(d-1)}
 \cong\bigoplus_{\lambda_i\ge\nu_i\ge\lambda_{i+1}\ (1\le i<d)}
 V_\nu^{d-1},
\]
with multiplicity one. Iteration labels a basis by semistandard tableaux
of shape $\lambda$ over $[d]$.
\end{lemma}

\begin{lemma}[Positive horizontal-strip coefficients
{\cite[Eq.~(53), Lemma~5, Eq.~(58), and Sec.~5]{BFG25}}]
\label{lem:gt-strip}
Let $\nu/\alpha$ be a horizontal strip of size
$m=|\nu|-|\alpha|>0$, where $\alpha,\nu$ are partitions and a horizontal
strip has at most one cell in each column. In the positive
Gelfand--Tsetlin convention, the conditional amplitude for the next
refinement entry to occupy an available cell in row $i$ is
\begin{equation}
 \left(
 \frac{\displaystyle\prod_{j=1}^{\ell(\nu)}
       (\nu_j-j-\alpha_i+i)}
 {\displaystyle m\prod_{\substack{1\le j\le\ell(\nu)\\j\ne i}}
       (\alpha_j-j-\alpha_i+i)}
 \right)^{1/2}.
 \label{eq:old2.3}
\end{equation}
Partitions are zero-padded. For a semistandard tableau $G$, multiplying these amplitudes over its
equal-letter strips gives its positive refinement vector $v_+(G)$.
\end{lemma}

\begin{lemma}[Weyl character formula {\cite{Sta99}}]
\label{lem:weyl-character}
For a partition $\lambda$ with at most $d$ rows, padded by zeros, the
character of its irreducible $U(d)$ representation is the Schur polynomial
\begin{equation}
 s_\lambda(x_1,\ldots,x_d)
 =\frac{\det(x_i^{\lambda_j+d-j})_{i,j=1}^d}
 {\det(x_i^{d-j})_{i,j=1}^d},
 \label{eq:alternant}
\end{equation}
evaluated at the eigenvalues $x_1,\ldots,x_d$. Coincident variables are
interpreted by polynomial continuation.
\end{lemma}

\begin{lemma}[Exterior-power Pieri rule
{\cite{FH91}\cite{Sta99}}]
\label{lem:exterior-pieri}
For $\lambda_1\ge\cdots\ge\lambda_d$ in $\mathbb Z$ and $0\le r\le d$,
let $V_\lambda^d$ be the irreducible $U(d)$ representation of highest
weight $\lambda$.
Tensoring $V_\lambda^d$ by $\bigwedge^r\mathbb C^d$, or by its dual,
gives one copy of each dominant highest weight
$\lambda+\sum_{i\in I}e_i$, or $\lambda-\sum_{i\in I}e_i$,
respectively, with $I\subseteq[d]$ and $|I|=r$.
Here $e_i$ is the $i$th coordinate vector. Adding $c(1,\ldots,1)$
to a highest weight tensors its representation by $\det^c$; duality
sends $\lambda$ to $(-\lambda_d,\ldots,-\lambda_1)$.
\end{lemma}

\begin{lemma}[Quadratic Casimir {\cite{GW09}}]
\label{lem:casimir}
On the irreducible $U(d)$ representation of dominant integral highest
weight $\lambda$, let $E_{ij}$ denote the action of the matrix unit
of the complexified Lie algebra. Then
\begin{equation}
 \sum_{i,j=1}^dE_{ij}E_{ji}=c(\lambda)I,
 \qquad c(\lambda)=\sum_{i=1}^d\lambda_i(\lambda_i+d+1-2i).
 \label{eq:casimir}
\end{equation}
\end{lemma}

\begin{lemma}[Schur's lemma {\cite{FH91}}]
\label{lem:schur-lemma}
For finite-dimensional irreducible complex representations $V,W$ of
the same group, an intertwiner $A:V\to W$ is zero unless $V,W$ are
isomorphic, and every intertwiner $A:V\to V$ is a scalar multiple of
the identity.
\end{lemma}

% Source component: app_refinements.tex

\section{Binary partitions and conditional probabilities}
\label{sec:refinement-appendix}
\label{app:refinements}

Each conditional probability is a determinant ratio obtained by replacing
one row of an interpolation matrix. A block tridiagonal realization lets
us update it in two sweeps. We prove the preparation and update bounds
from these two facts before constructing the interpolation system.

For $\Delta(x)=\prod_{i<j}(x_j-x_i)$, row multilinearity and column
leading coefficients give, for real $a,t$,
\begin{equation}
 \sum_{z\in\{0,1\}^m}t^{\sum_i z_i}\Delta(x+az)
 =\det\bigl[x_i^k+t(x_i+a)^k\bigr]_{\substack{1\le i\le m\\0\le k<m}}
 =(1+t)^m\Delta(x).
 \label{eq:old3.3}
\end{equation}
This proves normalization and the binomial count used in
Algorithm~\ref{alg:old2}.

\begin{lemma}[Binary partition]\label{lem:old3.3}
Let $N\ge32n$ be a power of two. For retained contiguous lists $x$ of
strictly increasing integers in $[-n,n]$, of total length at most $n$,
the state $\bigotimes_x\sum_z\sqrt{P_x(z)}|z\rangle$ of~\eqref{eq:old3.2}
has preparation error $5nN^{-6}$ and gate cost $O(n\polylog N)$,
coherently in the lists and boundaries.
\end{lemma}

\begin{lemma}[Conditional probabilities]\label{lem:old3.4}
Under the list assumptions of Lemma~\ref{lem:old3.3}, put $a=(1-N^{-12})/2$ and $Q_x(z)=2^{-|x|}\Delta(x+2az)/\Delta(x)$. A fixed Boolean computation evaluates all conditional probabilities of
zero successively, each within $N^{-12}$ and using only preceding bits,
with total cost $O(n\polylog N)$ for every prefix under $\prod_x Q_x$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:old3.3}]
Set $\xi=N^{-12}$. Equation~\eqref{eq:old3.3} normalizes $Q_x$.
Every factor in $Q_x$ is $\xi$ plus $1-\xi$ times the corresponding
factor in $P_x$ of~\eqref{eq:old3.2}; hence
$Q_x\ge(1-\xi)^{\binom{|x|}{2}}P_x$. Over all lists, the states with nonnegative square-root amplitudes have overlap at least $(1-\xi)^{\binom n2}$, so
their distance is at most $nN^{-6}$.

Compute each conditional probability $u$ with Lemma~\ref{lem:old3.4},
clip its approximation to $[0,1]$,
and prepare $(\sqrt u,\sqrt{1-u})$ with arithmetic error $N^{-6}$.
The conditional-probability error contributes at most $\sqrt2N^{-6}$,
because $(\sqrt u-\sqrt v)^2\le|u-v|$.
Square root and arctangent evaluation
(Appendix~\ref{sec:reversible-arithmetic}) suffices: divide the smaller
amplitude by the larger and complement the angle if needed. Total error is
\[
 nN^{-6}+n(1+\sqrt2)N^{-6}\le5nN^{-6}.
\]
The completed bit string determines the Boolean history, whose reversal
clears workspace. Retained lists give a block-diagonal error bound.
The circuit acts as the identity on blank sites.
\end{proof}

\begin{lemma}[Interpolation formula for the conditional law]
\label{lem:refinement-interpolation}
Let $x_1<\cdots<x_m$ be integers in $[-n,n]$, $1\le m\le n$, and
let $N\ge32n$ be a power of two. Put $\xi=N^{-12}$, $a=(1-\xi)/2$.
Define the $2m\times m$ matrix $E$, indexed by $(i,s)$ with $s=\pm a$, by
\begin{equation}
 \begin{aligned}
 d_i&=\prod_{k\ne i}(x_i-x_k),&
 r_i(s)&=s\prod_{k\ne i}\left(1+\frac{s}{x_i-x_k}\right),\\
 E_{is,j}&=\frac{\prod_{k\ne j}(x_i+s-x_k)}{d_i}
         =\frac{r_i(s)}{x_i+s-x_j}.
 \end{aligned}
 \label{eq:old3.5}
\end{equation}
For a prefix $p=(p_1,\ldots,p_q)$, row $i$ of $A_p$ is
$E_{i,(2p_i-1)a}$ if $i\le q$, and $(E_{i,-a}+E_{i,a})/2$ otherwise. For $Q_x$ in Lemma~\ref{lem:old3.4},
\begin{equation}
 \begin{gathered}
 Q_x(p)=2^{-q}\det A_p,\qquad
 Q_x(z_i=0\mid p)=\tfrac12(EA_p^{-1})_{(i,-a),i}
 \quad(i=q+1\le m),\\
 \bigl\|(A_p[J,J])^{-1}\bigr\|\le N^{28}
 \qquad(\varnothing\ne J\subseteq[m]),\qquad \|E\|\le N^3.
 \end{gathered}
 \label{eq:old3.6}
\end{equation}
Here $Q_x(p)$ is the prefix marginal and $A_p[J,J]$ is a principal
submatrix. Independent lists are handled by direct sums.
\end{lemma}

\begin{lemma}[Block tridiagonal system for interpolation]
\label{lem:local-interpolation-system}
For the matrices $E,A_p$ of Lemma~\ref{lem:refinement-interpolation},
put $L_0=\log_2N$. A block tridiagonal system $H_p$ with $\poly(L_0)$
variables per site, including $v_i,u_{i,-a},u_{i,a}$, computes
$u=\widetilde E v$ with $\|\widetilde E-E\|\le N^{-80}$ and imposes
\begin{equation}
 \begin{cases}
 u_{j,(2p_j-1)a},&j\le|p|,\\
 (u_{j,-a}+u_{j,a})/2,&j>|p|
 \end{cases}
 =f_j.
 \label{eq:old3.7}
\end{equation}
Here $f_i$ is the designated right-hand-side coordinate; auxiliary right-hand
sides are zero. Appending $p_i$ changes only $(H_p)_{ii}$. Coefficients
use $O(L_0^2)$ bits and are computable with $O(n\poly(L_0))$ Boolean
gates. For an absolute $C$ and $B=2^{CL_0^2}$, every prefix and interval
$I$ of whole sites satisfy
\[
 \|H_p\|\le B,\qquad \|(H_p[I,I])^{-1}\|\le B.
\]
Blank sites can be identity blocks.
\end{lemma}

\begin{algorithm}[htbp]
\caption{Conditional probabilities by block elimination}\label{alg:old3}
\begin{algorithmic}[1]
\Require A power of two $N\ge32n$, $a=(1-N^{-12})/2$; the $n$-site
systems $H_p$ and bound $B$ of Lemma~\ref{lem:local-interpolation-system};
prefix bits supplied in order.
\Ensure Compute the next conditional probability of zero within $N^{-12}$
before using bit $p_i$.
\State Let $\mathcal R$ round each block to dyadics within norm $B^{-6}$.
Set $H=H_{\varnothing}$, $R_n=0$, $F_1=0$; $R_i,F_i$ are right and
left elimination corrections.
\For{$i=n,n-1,\ldots,2$}
 \State $R_{i-1}\gets\mathcal R(H_{i-1,i}(H_{ii}-R_i)^{-1}H_{i,i-1})$
\EndFor
\For{$i=1,\ldots,n$}
 \State Compute $\frac12[(H_{ii}-F_i-R_i)^{-1}]_{u_{i,-a},f_i}$,
 rounded to $B^{-6}$ and clipped to $[0,1]$.
 \State Use $p_i$ to update $H_{ii}$ by~\eqref{eq:old3.7}.
 \If{$i<n$}
  \State $F_{i+1}\gets\mathcal R(H_{i+1,i}(H_{ii}-F_i)^{-1}H_{i,i+1})$
 \EndIf
\EndFor
\end{algorithmic}
\end{algorithm}
This fixed Boolean computation is evaluated reversibly in state
preparation, with quantum controls $p_i$ and no measurements.

\begin{proof}[Proof of Lemma~\ref{lem:old3.4}]
With $f=e_i$ and auxiliary right-hand sides zero, the local system gives
$u=\widetilde E\widetilde A_p^{-1}e_i$, where $\widetilde A_p$ selects
or averages rows of $\widetilde E$. Equation~\eqref{eq:old3.6} and the
resolvent identity give $\|\widetilde A_p[J,J]^{-1}\|\le2N^{28}$ and
\[
 \|\widetilde E\widetilde A_p^{-1}-EA_p^{-1}\|
 \le(1+N^3N^{28})N^{-80}\,2N^{28}\le N^{-20}.
\]
In exact arithmetic, the two sweeps give $(H_p^{-1})_{ii}$: the right
correction uses the unvisited suffix, and the left correction incorporates
precisely the supplied prefix. Thus Algorithm~\ref{alg:old3} evaluates
the conditional in~\eqref{eq:old3.6}, to error $N^{-20}$.

Each rounding perturbs only the receiving diagonal block, at most twice
per site. Every computed inverse is therefore a block of an interval
inverse with perturbation norm at most $2B^{-6}$. The resolvent identity
bounds its norm by $2B$ and its error by $4B^{-4}$. Adding $N^{-20}$
and output rounding gives at most $N^{-12}$.

Stored blocks have norm at most $2B^3+1$, dimension $\poly(L_0)$, and
$O(L_0^2)$ bits per entry. Use exact rational arithmetic before rounding.
Pivoted elimination with fraction reduction has polynomial bit cost:
Schur-complement entries are ratios of minors, with bit lengths
$O(r(b+\log r))$ for order $r$ and $b$-bit integer entries after
clearing powers of two. Two sweeps of $n$ blocks give the claimed cost.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:refinement-interpolation}]
Complete the row choices and set $y_i=x_i+s_i$. The resulting matrix
is the Lagrange evaluation map from $x$ to $y$, conjugated by
$\diag(d_i)$. Hence $\det A=\Delta(y)/\Delta(x)>0$. Averaging
unvisited rows gives the prefix identity. Replacing row $i$ by
$E_{i,-a}$ multiplies the determinant by that row times column $i$
of the inverse, giving the conditional formula.

Interpolation from $y$ back to $x$ gives
\[
 |(A^{-1})_{ji}|
 =\prod_{k\ne i}\frac{|x_i-x_k|}{|y_i-y_k|}
   \frac{\prod_{k\ne i}|x_j-y_k|}{|d_j|}
 \le \xi^{-2}m^2\cdot em.
\]
Each nearest-neighbor factor in the first product is at most $\xi^{-1}$;
the remaining $|k-i|/(|k-i|-1)$ factors telescope. In the second,
unmatched factors have ratio at most one, while common factors satisfy
\[
 \prod_{k\ne j}\left(1+\frac1{2|j-k|}\right)
 \le\exp\left(\sum_{r=1}^{m-1}\frac1r\right)\le em.
\]
These bounds also allow zero shifts. Multi-affinity of determinants and
cofactors makes an averaged inverse a positive determinant-weighted
average of completed inverses. Zero shifts outside $J$ give identity
rows, so the inverse block on $J$ is $(A_p[J,J])^{-1}$, of norm
at most $em^4\xi^{-2}\le N^{28}$. Finally, $|E_{is,j}|\le em$
gives $\|E\|\le N^3$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:local-interpolation-system}]
We realize the reciprocal kernel~\eqref{eq:old3.5} by geometric series
and propagate their moments between neighboring sites. The inverse
bound will follow from~\eqref{eq:old3.6}.

For direction $\sigma\in\{-1,1\}$, visit sites in increasing order of
$t_i=n+\sigma x_i$. At site $i$, partition the integers in $[0,t_i)$
into maximal dyadic intervals $I=[l,l+w)$, where $w$ is a power of two
dividing $l$, subject to $w=1$ or $l+2w\le t_i$.
There are $O(1)$ intervals at each scale: maximality makes the parent
fail and hence $l>t_i-4w$. Intervals persist or merge as $i$ advances.

Retain at each site the moments
\[
 M_{I,k}=\sum_{j:t_j\in I}t_j^k v_j,\qquad 0\le k\le100L_0.
\]
Nearest-neighbor equations add preceding moments for intervals inside
$I$ and the preceding site's term $t_j^kv_j$. Initialize lists at zero
and pad unused positions. Both directions use $\poly(L_0)$ variables
per site, giving a block tridiagonal system.

For $t_j\in I$ and $s\in\{0,\pm a\}$, set
$d=t_i+\sigma s-l$ and $r=(t_j-l)/d$. Then $d\ge1/2$ and $0\le r\le1/2$.
The expansions
\[
 \frac1{x_i+s-x_j}=\frac{\sigma}{d}\sum_{k\ge0}r^k,
 \qquad
 \log|x_i+s-x_j|=\log d-\sum_{k\ge1}\frac{r^k}{k}
\]
have tails at most $2N^{-100}$ after degree $100L_0$.
The binomial theorem expresses their weighted sums through the retained
moments. On $v=1$, subtracting the logarithmic sum at $s=0$ from that
at $s$ gives $\log(r_i(s)/s)$ within $4nN^{-100}$.
Exponentiating and multiplying by $s$ gives $\widetilde r_i(s)$.
Writing $S_{i,s,\sigma}$ for the reciprocal sum against $v$ in direction
$\sigma$, impose
\begin{equation}
 u_{i,s}=\widetilde r_i(s)
 \left(\frac{v_i}{s}+\sum_{\sigma=\pm1}S_{i,s,\sigma}\right),
 \qquad s=\pm a.
 \label{eq:old3.8}
\end{equation}
Together with~\eqref{eq:old3.7}, these define $H_p$.

Powers, unit-input moments and expanded coefficients are bounded by
$2^{O(L_0^2)}$: degrees are $O(L_0)$ and bases $O(N)$. Integer spacing and $|\log(1+t)|\le2|t|$ for $|t|\le1/2$ bound
the exponent for $r_i(s)$ by $O(L_0)$. Since $|r_i(s)|\le en$, series
truncation gives entrywise error $O(n^2N^{-100})$.
Compute unit-input moments and rational coefficients exactly before
rounding. Using $O(L_0^2)$ bits adds at most $N^{-90}$ per entry for
logarithms, exponentials and dyadic coefficients
(Appendix~\ref{sec:reversible-arithmetic}), giving
$\|\widetilde E-E\|\le N^{-80}$ with the claimed bit cost.

Restricting to a site interval sets incoming moments to zero and gives
the principal restriction of $\widetilde E$. For arbitrary right-hand sides,
solve the moment and output equations with $v=0$. Each incoming moment
propagates into at most one interval per site, giving norm $2^{O(L_0^2)}$.
Subtract these outputs from $f$, solve with the restricted
$\widetilde A_p$, whose inverse has norm at most $2N^{28}$, and
substitute back.
This bounds the interval inverse by $B=2^{CL_0^2}$. The coefficient
bounds also give $\|H_p\|\le B$ after increasing $C$.
\end{proof}

% Source component: app_fourier_details.tex

\section{Representation identities for the Fourier recursion}
\label{app:fourier-details}

\subsection{Hecke normalization}

\begin{lemma}[Seminormal form of the Hecke algebra {\cite[Thms.~3.22--3.23]{Ram97}}]
\label{lem:old5.1}
Let $k\ge1$ and $t>0$. The complex algebra generated by
$T_1,\ldots,T_{k-1}$ with relations
\[
 T_iT_{i+1}T_i=T_{i+1}T_iT_{i+1},\qquad
 T_iT_j=T_jT_i\ (|i-j|>1),\qquad
 (T_i-t)(T_i+t^{-1})=0
\]
has basis $\{T_g:g\in S_k\}$, where $T_g$ is any reduced product for
$g$. Its simple modules are indexed by $\lambda\vdash k$ and have an
orthonormal basis $\{|P\rangle:P\in\SYT(\lambda)\}$ with action
\begin{equation}
 T_i|P\rangle=\frac{t^a}{[a]_t}|P\rangle
 +\sqrt{1-[a]_t^{-2}}\,|s_iP\rangle,
 \qquad [a]_t=\frac{t^a-t^{-a}}{t-t^{-1}},\quad [a]_1=a,
 \label{eq:old5.1}
\end{equation}
where $c_P(j)$ is the column minus the row of entry $j$, $s_i=(i,i+1)$,
and $a=c_P(i+1)-c_P(i)$. The exchanged term is omitted when $s_iP$
is not standard. The matrix units in this normalization are continuous
functions of $t>0$.
\end{lemma}
\begin{proof}
The cited form has diagonal entry $p_a=t^a/[a]_t$ and exchange entry
$t^{-1}+p_a$. Opposite legal exchanges are positive with product
$1-[a]_t^{-2}$; rescale to their geometric mean. Each rescaling ratio depends only on the crossed cell pair, so inverse
crossings cancel around loops.
The cited completeness and the Young form at $t=1$ identify the modules;
inverting their continuous change-of-basis matrix gives continuous
matrix units. This fixes the normalization and phases used here.
\end{proof}

\begin{lemma}[Hecke algebra action on tensor powers {\cite{Jim86}\cite[Sec.~4.4]{Ber12}}]
\label{lem:old5.2}
Let $s\ge1$, $k\ge0$, and $t>0$. On $(\mathbb C^s)^{\otimes k}$,
let $T_i$ act on sites $i,i+1$ by
\begin{equation}
 T|ij\rangle=\begin{cases}
 t|ii\rangle,&i=j,\\
 |ji\rangle+(t-t^{-1})\mathbf1_{i>j}|ij\rangle,&i\ne j
 \end{cases}
 \label{eq:old5.2}
\end{equation}
for letters $i,j\in[s]$. These operators represent the algebra of Lemma~\ref{lem:old5.1}.
Only modules indexed by $\ell(\lambda)\le s$ occur. If $D$ is a
positive diagonal letter matrix with entries $x_1,\ldots,x_s$, then
$D^{\otimes k}$ acts on the multiplicity space of $\lambda$ with trace
$s_\lambda(x_1,\ldots,x_s)$, the Schur polynomial in~\eqref{eq:alternant}.
For $k=0$, use the one-dimensional representation and the empty partition.
\end{lemma}
\begin{proof}
This is the tensor action of~\cite{Jim86,Ber12}, with the reciprocal
parameter in~\cite[Sec.~4.4]{Ber12}. On each weight space, path-projector
ranks are continuous integers, hence constant. Lemmas~\ref{lem:schur-weyl} and~\ref{lem:weyl-character} at
$t=1$ therefore give the assertion for all $t>0$.
\end{proof}

\subsection{Alphabet splitting and row cuts}
\label{sec:fourier-split-proof}\label{sec:fourier-rowcut-proof}

\begin{lemma}[Factorization by an alphabet split]\label{lem:alphabet-factorization}
For integers $s\ge1$, $0\le r<s$, and $t\ge1$, split both words in
$W_{t,s}$ of Definition~\ref{def:old4.2} at letter $r$. Retain letters
at most $r$ and both position masks in $z$, and subtract $r$ from the
remaining letters. There is a unique isometry $U_{t;s,r}$ satisfying
\eqref{eq:old5.4}. The same factorization holds when the largest letters
are retained; successive splits agree with their combined split.
\end{lemma}
\begin{proof}
Fix retained letters and masks $z$ in a generator product and sum
intermediate masks. Mixed exchanges have
value-independent coefficients and preserve the larger-letter
subsequence, leaving a combination of generator products on that
subsequence. Weight preservation gives equal residual lengths and a
scalar multiple of the smaller-alphabet weight. Matrix-unit expansion
gives unique $U_{t;s,r}$, isometric because both encodings are isometric.
The argument also retains largest letters; uniqueness makes successive
splits agree with a combined split.
\end{proof}

For the principal-specialization calculations in this appendix, fix
$t>1$ and write $q=t^{-2}$ and
$Z_c(\lambda)=s_\lambda(1,q,\ldots,q^{c-1})$.
Restricting the alphabet restricts both generators and matrix units.
The quotient of their weighted traces is $Z_j(\lambda)/Z_c(\lambda)$;
the hook-content product, or cancellation in~\eqref{eq:old5.7}, gives
\eqref{eq:old5.6}.

The row-cut proof has two parts: control the residual shapes, then
compare amplitudes on matching shapes. The following lemmas supply
exactly these two facts.

\begin{lemma}[Distribution of residual prefix shapes]\label{lem:old5.4}
For $t>1$, $q=t^{-2}$, the pullback of a projector onto a residual prefix shape in~\eqref{eq:old5.4} is diagonal in the tableau basis, with diagonal entries depending only on the original prefix shape in the corresponding word register. Deleting the smallest letter from $[c]$, $c\ge2$, gives $\mu$ interlacing $\lambda$ ($\lambda_i\ge\mu_i\ge\lambda_{i+1}$), with
\begin{equation}\label{eq:old5.8}
 p(\mu\mid\lambda)=q^{|\mu|}Z_{c-1}(\mu)/Z_c(\lambda),\qquad
 \Pr(\mu_i>\lambda_{i+1})\le q^i/(1-q).
\end{equation}
Here $Z_c(\lambda)=s_\lambda(1,q,\ldots,q^{c-1})$; deleting the largest letter instead uses $q^{(c-1)(|\lambda|-|\mu|)}$ in place of $q^{|\mu|}$.
\end{lemma}

\begin{lemma}[Last-row deletion]\label{lem:old5.5}
Let $c\ge2$, $t>1$, $q=t^{-2}$ and $P,Q\in\SYT(\lambda)$ with
$\ell(\lambda)\le c$. Project $W_{t,c}|P,Q\rangle$ onto words having
letter $c$ precisely at the entry positions in row $c$ of $P,Q$, and
delete those positions. The result is
$\gamma_c(P,Q)W_{t,c-1}|P',Q'\rangle$, where $P',Q'$ delete row $c$,
$\gamma_c(P,Q)>0$, and
\begin{equation}
 \gamma_c(P,Q)^2=\prod_{i<c}g_{c-i}(P|_{i,c},Q|_{i,c}).
 \label{eq:old5.9}
\end{equation}
The restriction $P|_{i,c}$ is the sequence of row labels obtained by
deleting all rows except $i,c$, and likewise for $Q$. Each positive
function $g_d$ is a product of $O(1+\lambda_i\lambda_c)$ factors
$(1-q^j)^{\pm1}$ with $j\ge d$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:old5.3}]
Assume Lemmas~\ref{lem:old5.4}--\ref{lem:old5.5}, proved below.
We bound the component with residual width greater than $v$ and the change caused by each appended
row, then sum the latter bounds.

\emph{Residual width.} Set $\beta_i=\min(v,\lambda_i)$ and
$\delta=\lambda-\beta$. If nonempty, $\delta$ has height $<u/2$ because $|\lambda|\le M$.
Realize $\lambda$ with initial type $\delta$ and remaining type $\beta$:
at $t=1$ their highest-weight tensors have weight $\lambda$; commuting
disjoint-block and total central projectors have constant joint rank,
so this copy persists. Lemma~\ref{lem:old5.4} makes the residual law
shape-dependent and gives the first block its normalized $\delta$ weight.
Unless that block contains a letter $>r$, interlacing bounds residual
width by $v$. Equation~\eqref{eq:old5.6} bounds the exception by
$Mq^{u/4}$, also covering empty $\delta$.

\emph{Amplitude comparison.} Fix $u<c\le s$. Compare $U=U_{t;c,r}$ with $V$, which deletes row $c$, applies
$U_{t;c-1,r}$, and reinserts that row. Interlacing makes insertion legal.
We filter both maps to matching original and residual row lengths,
obtaining contractions $\overline U,\overline V$, and use
\[
 \|U-V\|\le\|U-\overline U\|+
 \|\overline U-\overline V\|+\|\overline V-V\|.
\]
For each path, time, and $i>\Delta$, let $P_j,Q_j$
test length $j$ in original row $r+i$ and residual row $i$. For $X=U,V$,
\[
 \left\|X-\sum_jQ_jXP_j\right\|^2
 =\left\|\sum_jP_jX^\dagger(I-Q_j)XP_j\right\|
 \le\frac{rq^i}{1-q}.
\]
Indeed, $X^\dagger Q_jX$ is diagonal by Lemma~\ref{lem:old5.4}
(conditioning on deleted steps for $V$); sum its deletion bounds at
$r+i-1,\ldots,i$. These filters commute and contract, so imposing all
matches changes each map by $O(M^2\sqrt{rq^\Delta/(1-q)})$,
bounding the first and third terms above.

Lemma~\ref{lem:old5.5}, extracting prescribed bottom letters before
or after splitting, gives
\[
 \gamma_{c-r}(Y)\langle z,Y|\overline U|X_0\rangle
 =\gamma_c(X_0)\langle z,Y|\overline V|X_0\rangle.
\]
Interlacing bounds every residual bottom length below by the original
length; the prefix minimum bounds it above by the prescribed count.
Equality fixes the entry positions in the bottom row; the shortened pair fixes everything
else by orthogonality. In~\eqref{eq:old5.9}, matching rows cancel the factors for
$i>r+\Delta$ against those for $i-r$. The remaining factors $1-q^l$ have $l\ge\Delta$. Thus $D_o\overline U=\overline V D_i$
for positive diagonal operators with $O(M^2)$ factors
$(1-q^l)^{\pm1/2}$ per entry. Taking logarithms yields
$\|I-D_o\|+\|I-D_i\|=O(M^2q^\Delta)$ when $M^2q^\Delta<1/2$;
otherwise use the trivial bound. Since the filtered maps are contractions,
\[
 \|\overline U-\overline V\|
 \le\|I-D_o\|+\|I-D_i\|.
\]
The triangle inequality and summation over $c=s,\ldots,u+1$ give
\eqref{eq:old5.5}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old5.4}]
Put $D=D_{t,c}$ and let $\mathcal H_l$ be the represented $l$-site algebra.
By matrix multiplication and transposition, the reduced density operator of either word register for any state in the image of~\eqref{eq:old5.3} belongs to $D^{\otimes k}\mathcal H_k$.
This property passes to prefixes since
\[
 \mathcal H_l=\mathcal H_{l-1}+\mathcal H_{l-1}T_{l-1}\mathcal H_{l-1},
 \qquad \operatorname{Tr}_2(T(I\otimes D))_{ii}
 =tq^{i-1}+(t-t^{-1})\sum_{j<i}q^{j-1}=t.
\]
The span follows by positioning the last symbol in a reduced word;
the partial trace is diagonal and its outside factors pull through.
Conditional on prefix shape $\lambda$, the density operator on the multiplicity space is
$D^{\otimes l}/Z_c(\lambda)$, independently of the path state, with
weight equal to the input prefix probability by~\eqref{eq:old5.1}.

Residual-type projectors commute with the original generators, which act
on the subsequence by a generator or scalar, possibly changing masks.
Their intersections with path and letter-count projectors have ranks that are continuous integer-valued functions of $t$. At $t=1$, branching (Lemma~\ref{lem:unitary-branching})
therefore determines these ranks, since deleted sites act trivially.
Evaluating the character proves the transition law. Polarization gives
diagonality;~\eqref{eq:old5.4} permits iteration.

The alternant formula gives
\begin{equation}
 Z_c(\lambda)=q^{\sum_i(i-1)\lambda_i}
 \prod_{i<j\le c}\frac{1-q^{\lambda_i-\lambda_j+j-i}}{1-q^{j-i}}.
 \label{eq:old5.7}
\end{equation}
When $\mu_i>\lambda_{i+1}$, subtraction of $e_i$ preserves interlacing.
The probability ratio is $q^i$, times factors at most one above row $i$
and factors $(1-q^{l+1})/(1-q^l)$ at distinct positive
$l=\mu_i-1-\mu_j+j-i$ below it. Inserting missing factors telescopes
the latter product to at most $(1-q)^{-1}$. Summing over this injection
proves the bound.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old5.5}]
A prefix of type $A$ contains at least $A_c$ copies of $c$.
Equality leaves $A^-=(A_1,\ldots,A_{c-1})$ with probability
\[
 p(A)=q^{(c-1)A_c}\frac{Z_{c-1}(A^-)}{Z_c(A)}
 =\prod_{i<c}\frac{1-q^{c-i}}{1-q^{A_i-A_c+c-i}}.
\]
Place the $l=\lambda_c$ bottom steps last and let $J$ append $c^l$.
By the splitting argument, $J^\dagger E_{PQ}^{(c)}J$ lies in the
smaller algebra. Intertwining prefix matrix units makes it
$\alpha E_{P'Q'}^{(c-1)}$, with $\alpha$ independent of the prefixes.
For $P=Q$, a prefix without $c$ has probability $p(\lambda^-)$
(padded by zero) and forces suffix $c^l$. Weighted traces give
$\alpha q^{(c-1)l}Z_{c-1}(\lambda^-)=p(\lambda^-)Z_c(\lambda)$,
hence~\eqref{eq:old5.3} gives
$\gamma_c=p(\lambda^-)/\sqrt{p(\lambda)}$ in the required product form.

Move bottom steps left to their prescribed times. At a crossing of
bottom step $b$ and step $a$ in row $i<c$, put $d=c-i$.
The prefix minimum makes the new $(x,c)$ amplitude zero for $x<c$.
Applying~\eqref{eq:old5.2} and~\eqref{eq:old5.1} makes the new $(c,x)$
amplitude the old $(x,c)$ amplitude times the positive square root of
\[
 1-[D]_t^{-2}=\frac{(1-q^{D-1})(1-q^{D+1})}{(1-q^D)^2},
 \qquad D=d+a-b\ge d+1.
\]
The inequality follows because row $i$ already contains $b$ cells.
Each inverted pair crosses once in either word, proving~\eqref{eq:old5.9}.
\end{proof}

\subsection{Transposition and rectangle encoding}
\label{sec:fourier-transposition-proof}\label{sec:fourier-rectangle-proof}

\begin{proof}[Proof of Lemma~\ref{lem:old4.4}]
Transposition negates $a$ in~\eqref{eq:old2.1}; exchanges negate
$\sigma(P)$. Signed transposition therefore negates every generator,
and multiplication with~\eqref{eq:old1.2} proves the formula.
Sorting parity on distinct keys computes the signs.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old4.7}]
Write $k=|\lambda|$, $h_j=\lambda_j^T$, and let $C_\lambda$ read columns.
Cases $s=1$ or $k=0$ are immediate. Append missing cells to $P$ in column
order, obtaining a standard tableau $S$ of shape $(v^s)$, since upper
and left neighbors are already present. Apply $(F_{sv}J_1)^\dagger$
with $S$ and the unique semistandard filling having letter $i$ throughout
row $i$. Its refinement is unique;~\eqref{eq:old2.2} gives action
$\det^v$ and prefix $P$. Each appended column segment is alternating
by~\eqref{eq:old2.1}. Apply
\begin{equation}
 \star|I^c\rangle_\wedge=\operatorname{sgn}(I,I^c)|I\rangle_\wedge,
 \qquad I\subseteq[s],\quad |I|=h_j.
 \label{eq:old4.3}
\end{equation}
The wedge is the normalized signed order sum; the sign concatenates
increasing lists. Implement it by sorting, applying order parity,
erasing the uniform order by Lemma~\ref{lem:old3.2}, complementing
against $[s]$, applying the displayed sign, and reversing decoding at
size $h_j$.

The pairing
$\bigwedge^{s-h_j}\mathbb C^s\simeq
\det\otimes(\bigwedge^{h_j}\mathbb C^s)^*$ removes $v$ determinant
factors. Lemma~\ref{lem:schur-lemma} places the resulting invariant in the span of
$W_{1,s}|P,T\rangle$. Lemma~\ref{lem:exterior-pieri} bounds the first $j$ alternating
blocks by width $j$; their size $\sum_{l\le j}h_l$ forces the first
$j$ columns of $\lambda$, hence $T=C_\lambda$.

To fix the phase, let $x_T$ be the row sequence of $T$.
Its highest-weight coefficient is positive:~\eqref{eq:old1.2}--\eqref{eq:old1.4}
identify it with the stable-permutation matrix entry from row order.
Reversing stable sorting crosses incomparable pairs, and reaching $T$
requires every exchange because length equals inversion count.
All exchange coefficients in~\eqref{eq:old2.1} are positive. Apply this to
$S,P,C_\lambda$: both vectors have positive coefficient at
$(x_P,x_{C_\lambda})$, since
$\operatorname{sgn}([h_j],[h_j]^c)=1$ and only highest weight contributes
in~\eqref{eq:old4.1}. The phase is therefore one.

Apply $F_kJ_1$ to the second word, replace $C_\lambda$ by $Q$, erase
$C_\lambda$ and column lengths using the other index's shape, and invert
$F_kJ_1$. Equation~\eqref{eq:old1.4} gives $W_{1,s}|P,Q\rangle$.
All three Fourier calls have width $v$; padded lists have length $O(sv)$.
\end{proof}

\subsection{Permutation encoding}
\label{sec:fourier-alphabet-proof}

\begin{proof}[Proof of Lemma~\ref{lem:old4.6}]
Let $\mathcal J_s$ be the initialization in Algorithm~\ref{alg:old5},
including its collision flag, and let $\Pi$ project onto injective words.
The component with zero collision flag is
$s^{-k/2}\operatorname{vec}(g\Pi)$. Compare with $V_s$ embedded with
zero ancillary registers. Each $k$-subset contributes a
regular representation, so~\eqref{eq:old4.1} gives
\[
 \mathcal J_s^\dagger V_s=F_k^\dagger\operatorname{diag}(c_\lambda)F_k,
 \qquad c_\lambda=
 \left(\frac{\binom sk f^\lambda}{\dim V_\lambda^s}
 \frac{\binom sk k!}{s^k}\right)^{1/2}\ge1-O(M^2/s).
\]
Indeed, $\Pi$ selects $\binom sk f^\lambda$ copies, and standardizing
letters by increasing column gives
$\dim V_\lambda^s\le f^\lambda\binom{s+k-1}{k}$.
Use $(1-j/s)/(1+j/s)\ge1-2j/s$ in these products; then
$\|\mathcal J_s-V_s\|^2=2\max_\lambda(1-c_\lambda)$.
Thus initialization has error $O(M/\sqrt s)$, including the retained
permutation on collision branches.

At each halving, $(s/2-r)/s\ge1/(4B)$ and~\eqref{eq:old5.6}
gives positive diagonal overlaps on the zero-flag component, with
squares at least
$1-Me^{-2\pi L^2}$. The same norm estimate applies. There are $O(L)$
halvings, using $D=3s$. At $r'$, both rectangles have area at most
$3\lceil r/B\rceil\min(v,\lceil2M/r\rceil)=O(M/B)$; Lemma~\ref{lem:old4.7}
therefore gives the remaining costs. Increasing the local accuracy constant and applying
\eqref{eq:composition} gives error at most $e^{-AL}$.
\end{proof}

% Source component: app_gaussian.tex

\section{Finite-grid Gaussian encodings}\label{app:gaussian}

We first approximate continuous states by cell averages, then implement
those approximations by finite unitaries. Cell averaging is a contraction;
only the actual preparation circuits are isometries.

\begin{lemma}[Finite grid]\label{lem:old10.6}
For an integer $\kappa\ge2$, put $M=2^{2\kappa}$ and
$h=\sqrt{2\pi/M}$. For $-M/2\le i,j<M/2$, define
\[
 x_j=(j+1/2)h,\qquad
 (Ef)_j=h^{-1/2}\int_{x_j-h/2}^{x_j+h/2}f(x)\,dx,\qquad
 D_{ij}=M^{-1/2}e^{-ix_ix_j}.
\]
Then $E:L^2(\mathbb R)\to\mathbb C^M$ is contractive, $D$ is unitary,
and for Hilbert-space-valued Schwartz functions,
\begin{equation}\label{eq:old10.2}
 \|DEf-E\mathcal Ff\|+\|E^\dagger Ef-f\|
 \le O(h)(\|f\|+\|xf\|+\|f'\|),
\end{equation}
where $\mathcal Ff(\xi)=(2\pi)^{-1/2}\int e^{-ix\xi}f(x)\,dx$.
The transform $D$ costs $O(\kappa^2)$ gates. The cell average of the
Gaussian $\pi^{-1/4}e^{-x^2/2}$ can be prepared with error $h\poly(\kappa)$
and cost $\poly(\kappa)$. For an integer $u\ge0$ and dyadic $J$ with
$J/2<u+1\le J$ and $\kappa J+h\le\pi/h$, the vector
$(E\otimes E)f_u$, with $f_u$ from~\eqref{eq:old10.1}, can be prepared
while retaining $u$ with error $h\poly(\kappa,J)$ and cost
$J\poly(\kappa)$. Preparation error includes zero workspace;
coordinatewise errors add by contractivity.
\end{lemma}
\begin{proof}
$D$ is a binary Fourier transform with diagonal phases. For
$g=E^\dagger Ef$, cellwise differentiation gives error $h\|f'\|$
inside the box; its exterior contributes $(h/\pi)\|xf\|$. Exact
integration gives
\[
 \sqrt h\,\mathcal Fg(x_i)=\operatorname{sinc}(hx_i/2)(DEf)_i,
 \qquad \operatorname{sinc}y=\sin y/y.
\]
Changing samples to cell averages costs
$h\|xg\|\le h(\|xf\|+h\|f\|)$ by Plancherel. On
$|y|\le\pi/2$, sinc is at least $2/\pi$ and
$|1-\operatorname{sinc}y|=O(|y|)$; removing it costs
$O(h)(\|f'\|+h\|f\|)$. Replacing $g$ by $f$ proves~\eqref{eq:old10.2}.

For preparation, truncate to a cell-aligned interval of radius
$\kappa+O(h)$ for the real Gaussian, or a square of radius
$\kappa J+O(h)$ for $f_u$. Let $V$ be its volume and
$d_0\in\{1,2\}$ its dimension. The inequality $x^u/u!\le e^x$ bounds their modulus by one; their
gradients are bounded by $\poly(\kappa,J)$ there, so samples $h^{d_0/2}f$ differ
from cell averages by $h\poly(\kappa,J)$. The same bound holds for
the tails: the exponential moment of half the squared radius is
$\sqrt2$ for the real Gaussian and $2^{u+1}$ for $f_u$.

Prepare uniform grid centers. With $p=4\kappa J$, use success amplitude
$\sqrt V\sin(\pi/(4p+2))f(x)$, whose modulus is at most one. The
success angle differs from $\pi/(4p+2)$ by
$O(h\poly(\kappa,J)/p)$, so $p$ amplitude-amplification rounds have
error $h\poly(\kappa,J)$, including the flag. Evaluate $f$ in polar
form to $O(\kappa+\log J)$ bits, computing $\log(u!)$ by $u$ additions.
Truncate logarithmic amplitudes below $-O(\kappa+\log J)$ and double
fractional precision at square-root endpoints. Uncomputing the
arithmetic gives cost $J\poly(\kappa)$; use $J=1$ for the real Gaussian.
\end{proof}

Put $E_a=E^{\otimes2a^2}$ and
$\Omega_a(w)=\prod_{j,i}f_0(w_{ji})$. The continuous occupation
embedding $B_a$ is defined in Section~\ref{sec:matrix}.

\begin{lemma}[Discretized occupation-number encoding]\label{lem:old10.7}
Let $\mathcal N_a$ span the nonnegative integer $a\times a$ occupation
arrays of total count $\le a^2$. For fixed $A_0,c>0$, $a\le e^{cL}$,
and $\kappa=\lceil CL\rceil$ with sufficiently large $C=C(A_0,c)$,
a unitary $U_a$ satisfies
\[
 \sup_{\psi\in\mathcal N_a,\ \|\psi\|=1}
 \|U_a|\psi,0\rangle-|0\rangle E_aB_a\psi\|\le e^{-A_0L}.
\]
It and its inverse use $a^2L^{O(1)}$ gates.
\end{lemma}
\begin{proof}
Retain counts and route them by dyadic $J$. Since
$\sum_{j,i}(u_{ji}+1)\le2a^2$, at most $4a^2/J$ entries have scale $J$.
Allocate this many slots per scale and use Lemma~\ref{lem:old10.6};
the total cost is $a^2L^{O(1)}$. Undo the routing.

To erase a count, choose the least power of two $N>a^2$ and prepare
uniform $m\in\mathbb Z_N$. The scalar version of the three shears,
with coordinate coefficient $e^{2\pi im/N}$, multiplies $f_u$ by
$e^{-2\pi imu/N}$. The positive-sign Fourier transform
\[
 |m\rangle\longmapsto N^{-1/2}\sum_{v=0}^{N-1}e^{2\pi imv/N}|v\rangle
\]
therefore reads $u$ without changing $f_u$; inverse readout clears
the retained count. These scalar shears use only arithmetic, and their
finite-grid estimate below does not assume an occupation encoder.

For a fixed count the error is $h\poly(a,\kappa)$.
Cauchy--Schwarz costs at most $\sqrt{a^2+1}$ on a superposition of count
values, giving a single-coordinate operator bound. The ideal factors
are cell averaging after orthonormal continuous embeddings, hence
contractions. Their errors telescope over the $a^2$ coordinates,
without a factor for the dimension of $\mathcal N_a$, to
$h\poly(a,\kappa)\le e^{-A_0L}$ for sufficiently large $C$.
The vector-valued estimates allow reference systems; multiplication by
$U_a^\dagger$ gives the reverse bound on $E_aB_a\mathcal N_a$.
\end{proof}

\subsection{Rounded shears}\label{sec:matrix-finite}

\begin{lemma}[Finite modular shears]\label{lem:rounded-shears}
For integers $a,p\ge1$, $\kappa\ge2$, a retained $a\times a$ matrix $H$
with $p$-bit entries
controls a fixed finite unitary $\widetilde{\mathcal S}_H$ consisting
of three rounded modular shears and exchange, with arithmetic workspace
erased. For $H=H^\dagger$, $\|H\|\le1$, put $U=e^{iH}$ and
$\mathcal S_Uf(z,w)=f(U^{\mathsf T}z,-\overline U w)$. Then
\[
 \sup_{\substack{\psi\in\mathcal N_a\\\|\psi\|=1}}
 \bigl\|\widetilde{\mathcal S}_H(E_a\otimes E_a)
       [(B_a\psi)\otimes\Omega_a]
 -(E_a\otimes E_a)\mathcal S_U[(B_a\psi)\otimes\Omega_a]\bigr\|
 \le h\poly(a,\kappa),
\]
where $h=\sqrt{2\pi}\,2^{-\kappa}$ and zero workspace is suppressed.
The estimate also holds for a supplied matrix within $h^2$ of any
unitary. The circuit is total on all control strings and costs
$O_\tau(a^\tau\poly(p+\kappa+\log(2a)))$ gates for fixed $\tau>\omega$.
With the actual occupation and vacuum preparations and their inverses,
it implements the occupation action of $U$ with error $e^{-A_0L}$
when $a\le e^{cL}$ and $\kappa=\lceil CL\rceil$ is sufficiently large.
All bounds are uniform in retained controls and reference systems.
\end{lemma}
\begin{proof}
Compute $\widetilde U$ by $O(\kappa)$ Taylor terms. On inputs satisfying the assumptions,
entrywise rounding error $\xi$ accumulates to $O(\kappa^2a\xi)$ in
operator norm, since $\|H\|\le1$. Thus $O(\kappa+\log a)$ fractional
bits ensure $\|\widetilde U-U\|\le h^2$. On other strings use the same
fixed schedule with modular arithmetic; no accuracy is asserted there.
Each shear computes its displacement from the control-grid centers,
rounds to integer grid units, and adds modulo $M=2^{2\kappa}$. It is
an exact permutation for every control matrix, reversed by subtracting
the same displacement. Lemma~\ref{lem:old10.2} supplies the matrix
products and uncomputes their workspace. No norm test is used.

For inputs satisfying the assumptions the control-grid radius is $O(a/h)$; replacing
coordinates by centers, rounding, and the matrix error together change
a translation by $O(ah)$. On unit superpositions of occupation states
of total degree $l\le a^2$, with the auxiliary vacuum,
\[
 \||x|f\|_2+\|\nabla f\|_2=O(a+\sqrt l).
\]
Indeed, $zf_u=\sqrt{u+1}f_{u+1}$ and
$\nabla f_u=\sqrt u(1,i)f_{u-1}
-(\operatorname{Re}z,\operatorname{Im}z)f_u$; sum squared bounds by
orthogonality. Every ideal shear and its inverse has bounded
real-linear norm, preserving these estimates at the three stages.

Integer translations commute with cell integration. Integrating the
gradient over the translation discrepancy costs $O(ah)\|\nabla f\|_2$.
Wraparound and omitted cells occur only at radius $\gtrsim1/h$, costing
$O(h)\||x|f\|_2$: first use an unbounded target grid, then discard
sources or destinations outside the box. Modular images of discarded
outgoing cells have no larger norm than their sources. Together with
\eqref{eq:old10.2}, this proves error $h\poly(a,\kappa)$.

It remains to justify decoding the finite arrays. Let $J$ be the actual
occupation encoder, $q$ the actually prepared vacuum, and $T$ the
ideal occupation action. Write $C_a=E_aB_a$ and $v=E_a\Omega_a$;
these last two maps are contractive. For any prescribed local error
$\delta$, the encoding and shear bounds give
\[
 \|J-C_a\|\le\delta,\qquad \|q-v\|\le\delta,\qquad
 \|\widetilde{\mathcal S}_H(C_a\otimes v)-(C_aT)\otimes v\|\le\delta.
\]
The triangle inequality, using that $J,q$ are normalized and $C_a,v$
are contractive, yields
\[
 \|\widetilde{\mathcal S}_H(J\otimes q)-(JT)\otimes q\|\le5\delta.
\]
Apply the exact inverse preparation circuits to obtain $T$ with the work registers restored to zero. This argument does not treat cell averaging as an isometry.

Taylor evaluation and the shears cost
$O_\tau(a^\tau\poly(p+\kappa+\log(2a)))$; routing and preparation cost
$a^2L^{O(1)}$. Increasing $C$ makes every required local error
$e^{-A_0L}/5$. All estimates hold for vector-valued coefficients;
retaining $H$ gives the coherent-control bound by block diagonality.
\end{proof}

% Source component: app_transport.tex

\section{Estimates for the Hecke basis change}\label{app:transport}

The first four lemmas identify the transported basis and control its
phases. The last two bound the gates needed for those transports.
We derive the three claims of Section~\ref{sec:transport} from these
lemmas before proving them.

\begin{lemma}[Regularization and truncation]\label{lem:connection-truncation}
Let $h\in[-1,0]$, and let $\Phi_I(h),C_{A,B}(h)$ be the operators of
Definition~\ref{def:old6.1} on a finite-dimensional space whose residue
matrices and integer-spectrum matrices $N_A$ have norm at most $e^{cL}$
for a fixed $c$. Their endpoint-regularized limits exist and are unitary.
For $0<\eta\le1/2$, replacing finite endpoint distances by $\eta$ and
the infinite endpoint by $\eta^{-1}$, while retaining all endpoint
frames, changes either operator by at most $e^{O_c(L)}\eta$.
\end{lemma}

\begin{lemma}[Binary twist]\label{lem:old6.4}
Let $h\in\mathbb R$, let $A,B,C$ be consecutive disjoint site
blocks in a pair of defining and dual words, and let $I=I_0\sqcup I_1$
be a consecutive alphabet bisection. For the regularized operators of
Definition~\ref{def:old6.1},
\begin{equation}
 C_{B,C}C_{A,BC}\Phi_I
 =(\Phi_{I_0}\Phi_{I_1})C_{A,B}C_{AB,C}.\label{eq:old6.3}
\end{equation}
\end{lemma}

\begin{lemma}[Two eigenvalue groups]\label{lem:old6.5}
Let $p\ge1$ be an integer, $u\in\mathbb R$, and let
$d_1,\ldots,d_p$ take two consecutive integer values. Put
$m_j=\#\{l:d_l=d_j\}$ and $\mathbf1=(1,\ldots,1)^{\mathsf T}\in\mathbb C^p$.
The solution $f:(0,\infty)\to\mathbb C^p$ of
\[
 f'=\left(i\operatorname{diag}(d)+\frac{iu}{x}\mathbf1\mathbf1^{\mathsf T}\right)f,
 \qquad f(x)=x^{ipu}\mathbf1+o(1)\quad(x\downarrow0)
\]
satisfies
\begin{equation}
 f_j(x)=e^{id_jx}x^{im_ju}\frac{\Gamma(1+ipu)}{\Gamma(1+im_ju)}
 \exp\left(\frac{\pi u}{2}\sum_l\operatorname{sgn}(d_j-d_l)\right)+o(1)
 \quad(x\to\infty).\label{eq:old6.4}
\end{equation}
\end{lemma}

\begin{lemma}[Holomorphic dependence]\label{lem:old6.6}
For $K\ge2$, a product of at most $K$ connections~\eqref{eq:old6.1}--\eqref{eq:old6.2}, with residue norms, $\|N_A\|$ and logarithmic dimension at most $K$, extends in $h=z$ holomorphically to
\[
 \Omega_K=\{|z|<2,\ |\operatorname{Im}z|<|\operatorname{Re}z|\}\cup\{|z|<1/(8K)\},
\]
with norm $\exp(O(\poly(K)))$.
\end{lemma}

\begin{lemma}[Collective matrix norms]\label{lem:old8.2}
On $N$ letters over $[b]$ of width at most $w$, the collective matrix $E$ of~\eqref{eq:old1.5} satisfies (transpose and trace on alphabet indices)
\begin{equation}\label{eq:old8.2}
 \|E^{\mathsf T}\|\le\max(b-1,w),\qquad 0\preceq E\preceq(b+w-1)I,\qquad \operatorname{Tr}(E^2)\preceq(b+w)NI.
\end{equation}
\end{lemma}

\begin{lemma}[Transport commutators]\label{lem:old8.3}
Let $M,r,w,D\le e^{O(L)}$ be positive integers with
$D\ge\max(r,w,\sqrt M)$. In a pair of words over $[r]$ of maximum
length $M$, consider either a level of reassociations
$((A_iX_i)Y_i)\mapsto(A_i(X_iY_i))$, where $X_i,Y_i$ are disjoint
consecutive blocks and $A_i$ their preceding prefix, or a level of
disjoint alphabet bisections in Definition~\ref{def:old6.1}.
The associated Hamiltonians are sums of $O(L)$ fixed Hermitian
matrices, each a sum over disjoint pairs of $\pm H_\pm/D$, possibly
conjugated by diagonal letter phases. Their skew-adjoint multiples
satisfy~\eqref{eq:old7.2} on the common invariant subspace where each
active parent has width at most $w$. Here the active parent is the
whole word for reassociation and either child block for alphabet
bisection. All norms include arbitrary reference systems.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:old8.1}]
\emph{Discretizing the connections.}
Lemmas~\ref{lem:old6.2}--\ref{lem:old6.3} give $O(L^4)$ rounds,
including conjugates and inverses. Truncate at $\eta=e^{-CL}$,
retaining the endpoint frames. For \eqref{eq:old6.1}, $u=\log(x/(1-x))$ gives coefficients $Dh(1-x),-Dhx$ on an $O(L)$ interval. The logistic function is bounded in $|\operatorname{Im}u|\le1$, so its derivatives are $O(p!)$.

For \eqref{eq:old6.2}, set $X_\theta=e^{i\theta N}\Omega^I_{AB}e^{-i\theta N}/D$. Transitions change $N$ by $0,\pm1$, giving
\begin{equation}
 X_x=\sum_{\theta\in\{0,2\pi/3,4\pi/3\}}
 \frac{1+2\cos(x-\theta)}3X_\theta.\label{eq:old8.3}
\end{equation}
On $x=x_0(1+\delta t)$ the Hamiltonian is $Dh\delta X_x/(1+\delta t)$, with frequency $x_0\delta$; its constant mode and endpoint frames use $\sum_\theta X_\theta/3$. Take $\delta=L^{-C_1}\le1/2$, partitioning $u$ into lengths $\delta$ and $x$ into relative lengths $\delta$. There are $O(L/\delta)$ pieces. Lemma~\ref{lem:old8.3} bounds coefficient sum by $O(LD|h|\delta)$. Extract the scale $LD|h|\delta$ in Theorem~\ref{thm:old7.1}; the logistic strip and $1+\delta t\ge1/2$ give its derivative assumptions. Subdivide frames likewise. Choosing $C_1$ last gives polynomially many pulses; $h=0$ is the identity.

\emph{Preservation of the input subspaces.}
Pieri and branching preserve width under site and alphabet restriction. Interval projectors commute with interval rotations. Regular pulses are generated by within-word permutations; completing all alphabet levels before descending a site tree preserves each child's shape. Reality identifies intermediate lines in $S^{\mathsf T}S$ with forward-transport lines, so the same subspace restrictions hold for the inverse and conjugate circuits.

\emph{Charging the circuit.}
Route pairs by occupied maximum $m>0$ into capacity $K=\min(M,2^{\lceil\log_2m\rceil})$. Since $m>K/2$ and there are at most $2M$ letters, $\lfloor4M/K\rfloor$ slots per capacity suffice. Retain positions, interval labels, and controls to reverse routing; a balanced alphabet level has at most two interval sizes. Total routing and capacity are $ML^{O(1)}$ per pulse. Parameters and generator norms are $e^{O(L)}$; Algorithm~\ref{alg:old6}'s degree-$O(L)$ polynomial has $O(L\log L)$-bit coefficients. Polynomial precision therefore suffices by Appendix~\ref{sec:reversible-arithmetic}. Summing local errors proves the claim; $D\ge r$ gives $K/D\le M/r$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old6.2}]
\emph{Tree independence.}
For a site tree $\mathcal T$, let $S_{\mathcal T}$ apply $C_{A,B}$
from root to leaves, bisecting the alphabet to singletons at each node. Descendant splits commute with ancestor operations within either alphabet half. Lemma~\ref{lem:old6.4} gives
$S_{A(BC)}\Phi_{[s]}=S_{(AB)C}$: smaller $\Phi$ factors descend to singleton intervals, where residues commute and the connection is the identity. By invariance under the total action, $\Phi_{[s]}$ commutes with the operations at ancestor nodes.

Join a defining left comb to a reversed-dual right comb, padding by blanks to powers of two. Balance by $((AX)Y)\mapsto(A(XY))$ for consecutive $X,Y$ and their prefix $A$, reflecting on the dual side. Reassociations at the same level commute. There are $O(L)$ rotation levels and $O(L)^2$ site/alphabet levels.

\emph{The image.}
Reassociation preserves $\operatorname{im}W_{1,s}$, so every tree gives
the same image. Use the tree wrapping matching sites around the middle pair. On invariant pairs $\sum_j|jj\rangle$, inner subtrees have zero total action. The outer coupling is $-\mathbf1\mathbf1^{\mathsf T}$. After multiplication by $e^{-ixN_B}$, Lemma~\ref{lem:old6.5} applies with $u=h$, $d_j=\mathbf1_{j\in I_1}$. Gamma ratios telescope to weights
$e^{\pi h(2j-s-1)/2}\propto t^{-(j-1)}$, $t=e^{-\pi h}$.

Make adjacent same-kind sites siblings. Their symmetric projector commutes with ancestors. For $i<j$, only the cut separating them acts on $|ij\rangle,|ji\rangle$, with coupling $\mathbf1\mathbf1^{\mathsf T}-I$. Multiplication by $x^{-ih}e^{-ixN_B}$ gives Lemma~\ref{lem:old6.5} with $u=-h$, $d=(-1,0)$, or $(0,1)$ on reversed dual sites. It sends $(1,1)$ to the $(1,t)$ eigenline of \eqref{eq:old5.2}; equal letters are unchanged.

Thus the image is Hecke-stable. Acting on
$\operatorname{vec}(\operatorname{diag}(1,t^{-1},\ldots,t^{1-s})^{\otimes k})$
by its matrix units spans $\operatorname{im}W_{t,s}$, giving
$\operatorname{im}W_{t,s}\subseteq S(h)\operatorname{im}W_{1,s}$.
Both spaces have dimension
$\sum_{k\le M}\sum_{\lambda\vdash k,\,\ell(\lambda)\le s}(f^\lambda)^2$;
unitarity of $S(h)$ therefore gives equality.

\emph{Individual basis lines.}
A prefix type is the irreducible
partition of the representation by permutations of the tensor factors on that prefix.
Rotations within a prefix preserve its type, so pulled-back prefix
Hecke generators preserve every classical type. Their central
projections vary continuously: locally invert the coordinates of a
basis of generator words. On each classical type their ranks are
constant, hence the projection remains zero or identity as at $h=0$.
The joint prefix types in both words have one-dimensional intersections,
indexed by $P,Q$, proving the asserted phase relation.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old6.3}]
Choose $K=e^{O(L)}$ from Lemma~\ref{lem:old6.6}. For real $v=W_{1,s}|P,Q\rangle$, write its continuous phase as $\phi(a)$, $\phi(0)=0$. Reality gives $S(a)^{\mathsf T}S(a)v=e^{2i\phi(a)}v$. The holomorphic function $f(z)=v^{\mathsf T}S(z)^{\mathsf T}S(z)v$ satisfies $f(z)\overline{f(\bar z)}=1$. Thus $\log f$ exists on star-shaped $\Omega_K$, with $|\operatorname{Re}\log f|\le\operatorname{poly}(K)$.

Bisect $[0,h]$ towards zero until the remainder has length $<1/(32K)$. Each piece $[a,b]$ has a concentric disk of radius $3|b-a|/4$ in $\Omega_K$. Positive Fourier coefficients of $\log f$ are twice those of its real part; hence the degree-$(p-1)$ Taylor error for $\phi$ is $\operatorname{poly}(K)O((2/3)^p)$. Root-of-unity summation proves~\eqref{eq:phase-cancellation}.
Apply $(S(a_j)^{\mathsf T}S(a_j))^{(-1)^{j+1}}$, then $S(h)$. Taking $p=\Theta(L)$ cancels every phase to $e^{-A_0L}$ uniformly; $S^{\mathsf T}=(\overline S)^\dagger$ implements the transpose.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:connection-truncation}]
The frames of Definition~\ref{def:old6.1} remove the finite poles;
the remaining bounded coefficient integrates to $e^{O_c(L)}\eta$.
At infinity its nonconstant terms are $e^{\pm ix}B(x)/x$, with
$\|B\|+x\|B'\|\le e^{O_c(L)}$. Integration by parts against the
unitary solution, whose derivative is $O(e^{O_c(L)}/x)$, bounds the
tail from $R$ to infinity by $e^{O_c(L)}/R$.
The finite propagators and frames are unitary for real $h$, so their
operator-norm limits are unitary.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old6.4}]
Write $H_{AB}=\Omega^I_{AB}$ and $D_{AB}=\Omega^{I_0}_{AB}+\Omega^{I_1}_{AB}$. On $0<y<x$ the connection
\[
 i\,dY=\left(N_B\,dy+N_C\,dx+h\left(H_{AB}\frac{dy}{y}
 +H_{AC}\frac{dx}{x}+H_{BC}\frac{dx-dy}{x-y}\right)\right)Y
\]
is flat: its form is closed and its coefficients commute by
$[H_{AB},H_{AC}+H_{BC}]=[H_{AB},N_A+N_B]=0$ and permutations. Gauge by $e^{i(yN_B+xN_C)}$. Let $E(x)$ be transport from $y=0$ to $x$, regularized by $P_y(H_{AB})$, $P_{x-y}(H_{BC})$, and let $V(R,a)$ denote \eqref{eq:old6.2}. Comparing paths in $a\le x\le R$, $b\le y\le x-b$, then taking $b\downarrow0$, gives
\begin{equation}
 V_{A,BC}(R,a)E(a)=E(R)V_{AB,C}(R,a).\label{eq:old6.5}
\end{equation}
The long-edge error is $O_{a,R}(b)$; the limiting generators commute with the inner residues, cancelling the endpoint powers of $b$. The transverse limits are
\begin{align*}
 E(a)&=P_a(H_{BC})^{-1}\Phi_I P_a(H_{AB}),\\
 E(R)&=C_{B,C}^{-1}P_R(D_{BC})^{-1}
 \Phi_{I_0}\Phi_{I_1}P_R(D_{AB})C_{A,B}.
\end{align*}
For the first, $y=au$ gives integrated error $O(a)$ and $P_{y/a}=P_yP_a^{-1}$. For the second, split at $T,R-T$. Dropping distant couplings near the ends costs $O(T/(R-T))$; the remaining endpoint factors have error $O(1/T)$. Integration by parts on the middle segment bounds its nonconstant modes by
\[
 O\left(T^{-1}+\int_T^{R-T}(1/y+1/(R-y))^2\,dy\right)=O(1/T).
\]
Constant modes give $\Phi_{I_0}\Phi_{I_1}$ with variable $y/R$ and $P_{T/R}=P_TP_R^{-1}$. Take $R\to\infty$, then $T\to\infty$. Substitute $V=P_R(D)CP_a(H)^{-1}+o(1)$ in \eqref{eq:old6.5}. Total $H$ and $D$ couplings commute with the corresponding $\Phi$ factors; half-interval symmetry commutes $C_{A,B}$ with $D_{AB,C}$. Cancelling the outer frames proves \eqref{eq:old6.3}; cf.~\cite{TL16,Xu18}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old6.5}]
Equal-$d_j$ components coincide. Removing $e^{ix\operatorname{diag}(d)}$ and using the endpoint estimate gives the expansion with unknown constants $c_j$. Laplace transformation yields
\[
 -\partial_z((z-id_j)\widehat f_j)=iu\sum_l\widehat f_l,
 \qquad (z-id_j)\widehat f_j=\Gamma(1+ipu)\prod_l(z-id_l)^{-iu}.
\]
For the second identity, the left products have equal derivatives and, by rescaling $x\mapsto x/z$, common asymptotic $\Gamma(1+ipu)z^{-ipu}+o(1)$; integrate their scalar equation with principal powers. Rescaling $x=v/\xi$ and bounded convergence give
$\lim_{\xi\downarrow0}\xi^{1+im_ju}\widehat f_j(id_j+\xi)=c_j\Gamma(1+im_ju)$.
The other factors have arguments $\pm\pi/2$, proving the formula.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old6.6}]
For Hermitian $\|H\|\le K$, the operator norm of
$(j\pm iz[H,\cdot])^{-1}$ on Hilbert--Schmidt space is at most $2/j$: $|j\pm iz\mu|\ge j/2$ on $\Omega_K$ for $|\mu|\le2K$. At a finite pole substitute
$Y=(\sum_{j\ge0}F_jx^j)x^{-izH}$, $F_0=I$.
The regular coefficient is $O(K)$, giving
$j\|F_j\|_{\rm HS}\le O(K)\sum_{l<j}\|F_l\|_{\rm HS}$ and majorant
$\sqrt{\dim}(1-x)^{-O(K)}$ at $x=1/2$.

For \eqref{eq:old6.2}, use $iY'=(N+zH/x)Y$. If $B$ is the $N$-block-diagonal part of $H$, set $F_0=I$ and
\[
 Y_p=\left(\sum_{j=0}^pF_jx^{-j}\right)e^{-ixN}x^{-izB},\qquad
 i[N,F_{j+1}]=jF_j-iz(HF_j-F_jB).
\]
For $j>0$ the preceding inverse determines diagonal blocks of $F_j$; integer gaps of $N$ determine off-diagonal blocks of $F_{j+1}$. Set the final diagonal blocks to zero. Each step costs $O((K+p)^2)$. For $p=\lceil6K\rceil$, the residual is
$\exp(\operatorname{poly}(K))x^{-p-1+2K}$; propagation to $1$ costs at most $x^{2K}$. Its integral gives a locally uniform holomorphic outgoing frame, identified with the prescribed frame by real-axis unitarity. Evolution on $[1/2,1]$ costs $e^{O(K)}$; inverse frames extend by $F(\bar z)^\dagger$. Multiplying the connections preserves the bound.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old8.2}]
Coupling shape $\lambda$ to a defining or dual letter, Pieri and \eqref{eq:casimir} give cross-term eigenvalues
\[
 2E^{\mathsf T}:2(\lambda_i+1-i),\qquad -2E:-2(\lambda_i+b-i).
\]
These prove the first two bounds. Trace $E^2\preceq(b+w)E$, using $\operatorname{Tr}E=NI$, for the third.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:old8.3}]
Write comb pairs $(X_j,Y_j)$ and preceding prefixes $A_j$. The $X_j,Y_j$ couplings are disjoint. For $A_j,X_j$, group $i<j$ by their highest differing binary digit; each dyadic interval couples its left half to the $X_j$ in its right half. This gives $O(L)$ disjoint sums; reflect for the dual comb. Invariance under the total action implies that reassociations at the same level commute. Alphabet splits use \eqref{eq:old8.3}; distinct site-pair/alphabet rectangles commute.

Put $A(p)_{uv}=\sum_c p_cF^c_{vu}/D$ for masks $p_c\in\{0,\pm1\}$. Each sum is an average of
$H=D\operatorname{Tr}(A(p)U^\dagger A(q)U)$, $pq=0$: give both blocks of each pair one independent sign to cancel cross terms. Use $U=I$ for rotations or $\operatorname{diag}(e^{i\theta\mathbf1_{u\in I_1}})$ for splits. Matrix-unit commutators give
\begin{equation}
 [H,A(v)]=[A(pv),U^\dagger A(q)U]+[A(qv),UA(p)U^\dagger].\label{eq:old8.4}
\end{equation}
Indeed, the two deltas in $[F_{ij},F_{ba}]=\delta_{jb}F_{ia}-\delta_{ia}F_{bj}$ yield the first bracket; exchanging disjoint blocks gives the second. Iteration yields at most $4^\ell(\ell+1)!$ traces, multiplied by $D$, with at most $\ell+1$ masked matrices. Each entry increases width by at most one. Splitting masks by sign and word, Lemma~\ref{lem:old8.2} bounds intermediate matrices by $O(1+\ell/D)$. A trace costs $r$ and there are $e^{O(L)}$ rectangles, proving \eqref{eq:old7.2}. Permutation and collective actions preserve the stated spaces.
\end{proof}

% Source component: app_extrapolation.tex

\section{Extrapolation for short evolutions}\label{app:extrapolation}

Expanding in the amplitude $s$, rather than physical time $t\in[0,1]$,
gives pulse counts independent of the oscillation frequency. We prove
accuracy first in a truncated free associative algebra, then on the input vectors.

\begin{theorem}[Short evolutions]\label{thm:old7.1}
Let $L\ge4$ and let $X_1,\ldots,X_q$, $q\le L^{O(1)}$, be
skew-adjoint operators whose unitary groups preserve a common dense
domain on which all pulse products below are smooth. For $\nu\ge0$,
define $U(s)=U_s(1)$ by
\[
 U_s'(t)=s^kY(t,\nu t)U_s(t),\qquad U_s(0)=I.
\]
Assume one of the following forms of $Y$:
\begin{equation}\label{eq:old7.1}
 \begin{gathered}
 k=1,\qquad Y(t,\theta)=\sum_j c_j(t,\theta)X_j,\qquad
 c(t,\theta)=\sum_{|m|\le1}a_m(t)e^{im\theta}\in\mathbb R^q,\\
 \sup_{t\in[-1,1]}\sum_m\|a_m^{(p)}(t)\|_1
       \le L^{O(p+1)}\quad(0\le p\le4L),
 \end{gathered}
\end{equation}
or $k=4$, $\nu=0$, and $Y$ is a constant sum of $O(1)$ commutators
of four generators with bounded real coefficients.

Algorithm~\ref{alg:old6} constructs a product $V(s)$ of at most
$L^{c_0}$ pulses $e^{sb_iX_{j_i}}$, with $\sum_i|b_i|\le L^{c_0}$,
uniformly in $\nu$. For every fixed $A>0$ and unit vector $\psi$,
\[
 \|(V(s)-U(s))\psi\|\le e^{-AL}\qquad (|s|\le L^{-C}),
\]
provided the following nested-commutator bound holds:
\begin{equation}\label{eq:old7.2}
 \|[X_{j_1},[\ldots,X_{j_l}]]\xi\|
 \le e^{O(L)}L^{C'l}\qquad(1\le l\le L+1).
\end{equation}
For $l=1$ the expression is $X_{j_1}\xi$. When $k=1$, require the
bound on the unit sphere of a common invariant subspace containing
$\psi$. When $k=4$, require it on $U(u)\psi$, $|u|\le|s|$, and after
at most $L^{c_0}$ pulses of total absolute duration at most $L^{-C'}$.
These vectors must lie in the common domain. Choose the constants in
this order: the pulse bound $c_0$, the moment bound $C'$, then $C$.
\end{theorem}

Choose $B$ as in Lemmas~\ref{lem:old7.3}--\ref{lem:old7.4}. Let $g(t)$ be the integral from $-\infty$ to $t$ of $[-v(1+v)]^{5L}\mathbf1_{[-1,0]}(v)$, normalized by $g(0)=1$. For $k=1$ put
\[
 S(t,\theta;x,w)=\prod_{i=1}^q \exp(sxw^k g(t)c_i(t,\theta)X_i).
\]
For $k=4$, compile each commutator term of $Y$ by replacing its leaves $X_i$ by $e^{swX_i}$ and each bracket $[P,Q]$ by $S_PS_QS_P^{-1}S_Q^{-1}$. Before expanding the brackets, multiply the first leaf exponent by $xg(t)$ times the term coefficient. $S$ is the product of these words in the specified term order. The compiler below returns an ordered product of exponentials with arithmetic expressions for the evolution times; the rightmost factor executes first.

\begin{algorithm}[htbp]
\caption{Extrapolation of product formulas}\label{alg:old6}
\begin{algorithmic}[1]
\Require Theorem~\ref{thm:old7.1}'s generators and parameters; formal scale $s$; elementary product formula $S$ defined above; constant $B$ from Lemmas~\ref{lem:old7.3}--\ref{lem:old7.4}.
\Ensure Ordered product of exponentials $V(s)$ of Theorem~\ref{thm:old7.1}.
\State $(a,b)\gets(1,\nu)/(1+\nu)$; $z\gets L^{-B}$; $J\gets\lceil2(L^2/z)^{k+1}\rceil$
\For{$j=1,\ldots,2L-1$}
 \State $w_j\gets z\sin^2(\pi j/(2L))$; $w\gets w_j$; $x\gets a+w$; $h\gets w^k$
 \For{$e=0,1$}
  \State $G_e\gets I$
  \For{$m=J,J-1,\ldots,1$}
   \State $(t,\theta)\gets(\max(-1,e-mhx),\nu e-mhb)$
   \State $G_e\gets S(t,\theta;x,w)G_e$
  \EndFor
 \EndFor
 \State $G(w_j)\gets G_1G_0^{-1}$ \Comment{cancels the common evolution before $t=0$}
\EndFor
\State \Return $\prod_{j=1}^{2L-1}G(w_j)^{(-1)^{j+1}}$ \Comment{increasing $j$ from left to right}
\end{algorithmic}
\end{algorithm}

The pulse count excludes evaluation of angles and implementation of each generator, whose gate costs are included in the calling circuit.

Negative frequencies are handled by exchanging the Fourier modes. If the
coefficients are initially given only on $[0,1]$, with
$\|a_m^{(p)}\|_1\le P^{p+1}$ and $P=L^{O(1)}$, extend them to negative
time by their order-$4L$ Taylor polynomial at zero multiplied by $g(Pt)$.
On $[-1/P,0]$, the polynomial's $p$th derivative is bounded by
$P^{p+1}\sum_{i\ge0}1/i!$.

\subsection{Proof from two approximation estimates}\label{sec:truncated-algebra} For $q$ formal generators $X_1,\ldots,X_q$ and integer $L\ge1$, let
$\mathcal A_L$ be the complex free associative algebra with all words of
length greater than $L$ set to zero. For $\rho>0$ define
\[
 \left\|\sum_\alpha c_\alpha X_\alpha\right\|_\rho
   =\sum_\alpha|c_\alpha|\rho^{|\alpha|}.
\]
Here $\alpha$ ranges over words, including the empty word. This norm is
submultiplicative. In the following lemmas, $U(1),V(1)$ denote the
truncated Dyson and pulse expansions in $\mathcal A_L$, respectively.

\begin{lemma}[Polygon cancellation {\cite[Lemma 1]{MDK26}}]
\label{lem:old7.2}
Let $L\ge1$ be an integer and let $z$ be a central formal variable.
For a formal power series $R(z)$ over a unital complex associative
algebra with constant term $R(0)=1$,
\[
 \prod_{j=1}^{2L-1}
 R\!\left(z\sin^2\frac{\pi j}{2L}\right)^{(-1)^{j+1}}
     \equiv1\pmod{z^L}.
\]
\end{lemma}

\begin{lemma}[Expansion of the grid product]\label{lem:old7.3}
Under Theorem~\ref{thm:old7.1}, the words $G(w_j)$ of Algorithm~\ref{alg:old6} at $s=1$, $w_j=z\sin^2(\pi j/(2L))$, $z=L^{-B}$, admit a polynomial $Q(w)$ in $\mathcal A_L$ with $Q(0)=U(1)$. For sufficiently large fixed $D$ and then $B$, $\rho=L^{-D}$,
\[
 \|Q(w)^{\pm1}\|_\rho=O(1)\ (|w|\le\rho),\qquad \|G(w_j)-Q(w_j)\|_\rho\le L^{O(L)}z^L,
\]
uniformly in $\nu\ge0$.
\end{lemma}

\begin{lemma}[Passage from formal series to operators]\label{lem:old7.4}
Let $U(s)$ be the target evolution in Theorem~\ref{thm:old7.1} and let
$V(s)$ be a product of at most $L^{c_0}$ pulses $e^{sb_iX_{j_i}}$
with $\sum_i|b_i|\le L^{c_0}$. Let $\psi$ be a unit vector satisfying
that theorem's invariant-domain and commutator bounds~\eqref{eq:old7.2},
including its specified ideal orbits and pulse continuations when $k=4$.
For fixed $D>0$, put $\rho=L^{-D}$. If the truncated series obey
\[
 \|V(1)-U(1)\|_\rho\le L^{-2L}
\]
in $\mathcal A_L$, then for every fixed $A>0$
there is a fixed $C$ such that
$\|(V(s)-U(s))\psi\|\le e^{-AL}$ whenever $|s|\le L^{-C}$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:old7.1}]
Apply Lemma~\ref{lem:old7.2} to $Q(w)Q(0)^{-1}$. With $Q$ replacing $G$,
the extrapolated product equals $Q(0)$ through degree $L-1$ in $z$ and has
$\rho$-norm $e^{O(L)}$ on $|z|\le\rho$. Cauchy's estimate and telescoping,
using Lemma~\ref{lem:old7.3} and the geometric series for inverses, give
\[
 \|V(1)-U(1)\|_\rho
 \le e^{O(L)}(z/\rho)^L+L^{O(L)}z^L\le L^{-2L}
\]
for large $B$. The loops have polynomially many pulses and polynomial total absolute duration at $s=1$.
Lemma~\ref{lem:old7.4} completes the proof.
\end{proof}

\subsection{Approximation of the grid evolution}

\begin{proof}[Proof of Lemma~\ref{lem:old7.3}]
We solve the grid recurrence formally, then bound the error in its
endpoint ratio.

Write $S=1+xhA$. The polynomial $A$ has positive word degree, vanishes
before $-1$, and equals $gY$ at $w=0$. For $k=4$, this follows from
$PQP^{-1}Q^{-1}-1=(PQ-QP)P^{-1}Q^{-1}$, which also preserves the factor
$xg$ introduced in the chosen leaf.

To solve the associated difference equation, set
$D_x=x\partial_t+b\partial_\theta$ and let $J_xf$ solve
$D_xJ_xf=xf$ with zero initial data at $-1$, extending the integrands by
zero to the left. Work modulo $w^{2L}$, with $x=a+w$. In Fourier mode $m$,
\[
 J_xf(t)=\int_{-1}^t e^{-imb(t-v)/x}f(v)\,dv,
 \qquad J_x=J_a+w(J_a/a)(I-\partial_tJ_x).
\]
The second identity follows by applying $D_a$. The zero mode is independent
of $w$. In every other mode, $J_a/a$ costs at most one derivative uniformly
in $\nu$: use the integral if $a\ge1/2$, and if $b>1/2$ integrate by parts
once to obtain $(f-J_af')/(imb)$. Time derivatives commute with the
integrals because $g$ vanishes to order $5L+1$ at $-1$ and at most $4L$
derivatives are used. Induction gives
\[
 \|[w^j]J_xf\|_\infty
       \le C^{j+1}\max_{q\le2j}\|f^{(q)}\|_\infty.
\]

Let $\chi(v)=v/(e^v-1)$, with $\chi(0)=1$, and use its Taylor series to
define
\begin{equation}
 \mathcal TF=J_x\chi(hD_x)(AF),\qquad
 E=\sum_{l=0}^L\mathcal T^l1.\label{eq:old7.3}
\end{equation}
Each application raises word degree, so $E=1+\mathcal TE$. Applying
$hD_x/\chi(hD_x)$ gives $(e^{hD_x}-1)E=xhAE$. At $w=0$, the equation
$E=1+J_a(gYE)$ is the exact evolution on $\theta=\nu t$, since $b/a=\nu$.
Set $E_e=E(e,\nu e)$ and $Q=E_1E_0^{-1}$, with the inverse taken in the truncated algebra, where it is polynomial. The common evolution over $[-1,0]$
cancels, so $Q(0)=U(1)$.

We now bound this formal solution. For $j<2L$ and $p\le2L-j$, summing over
words $\alpha$ and Fourier modes $m$ gives
\[
 \sum_{|\alpha|=l,m}
   \bigl\|[w^jX_\alpha e^{im\theta}]\partial_t^pE\bigr\|_\infty
       \le L^{O(j+l+p)}.
\]
There are at most $l$ integrations in \eqref{eq:old7.3}. At power $i$,
$J_x$ costs at most $2i$ derivatives and $\chi(hD_x)$ at most $i$.
Cauchy's estimate bounds the coefficients of $\chi$, and each angular derivative contributes a factor at most $l$, since Fourier modes add. Thus at most $2j+p\le4L$
derivatives reach the factors of $A$. Each letter, derivative, or unit of
power has polynomially many choices under the product rule and the pulse
list, and each costs $L^{O(1)}$ by \eqref{eq:old7.1} and
$\|g^{(q)}\|_\infty\le L^{O(q+1)}$. For the latter bound,
$[-4t(1+t)]^{5L}$ has integral $\gtrsim L^{-1/2}$ on $[-1,0]$, as seen by
restricting to $|t+1/2|\le1/(10\sqrt L)$, and the product rule bounds its
derivatives. This proves the coefficient estimate and gives
$\|E-1\|_\rho<1/2$ for $|w|\le\rho$.

Taylor-expand the translation of each $w^j$ coefficient to order
$2L-j-1$. The matched difference equation gives
\[
 \|E(t+xh,\theta+bh)-SE(t,\theta)\|_\rho
       \le L^{O(L)}w^{2L}.
\]
Since $w_j\ge z/L^2$, the grid starts at or before $-1$. Only
$O(1/(xh))$ steps are nontrivial. The same coefficient estimate gives
$\|S^{\pm1}\|_\rho\le1+O(xh)$, and hence bounded partial products.
Telescoping from $E=1$ bounds the error at both endpoints and in their ratio
by $L^{O(L)}w^{2L}/(xh)\le L^{O(L)}z^L$. Here $xh\ge w^4$ in both
cases: for $k=1$, $x\ge w$ gives $xh\ge w^2\ge w^4$; for $k=4$,
$\nu=0$, so $a=1$ and $xh=(1+w)w^4$.
\end{proof}

\subsection{From formal series to operator approximation on input states}

\begin{proof}[Proof of Lemma~\ref{lem:old7.4}]
We compare logarithmic derivatives, then integrate their difference.

For $W=U,V$, put $D_W=W'(u)W(u)^{-1}$. If $W$ is the evolution generated
by $uA(t)$, write $W_{b,a}$ for its propagator, identifying a pulse list with
a piecewise constant generator. Differentiation gives
\begin{align*}
 D_W&=\int_0^1W_{1,t}A(t)W_{1,t}^{-1}\,dt,\\
 W_{1,t}BW_{1,t}^{-1}
    &=B+u\int_t^1W_{1,v}[A(v),B]W_{1,v}^{-1}\,dv.
\end{align*}
Iterating the second identity yields
$D_W=\sum_{\ell=1}^Lu^{\ell-1}D_{W,\ell}+R_W$, where
$D_{W,\ell}$ is a homogeneous Lie polynomial of degree $\ell$. The
remainder contains $L+1$ generators conjugated by a suffix. By
\eqref{eq:old7.2} and the coefficient-sum bound
$\int\|A\|_1\le L^{c_0}$, increasing $c_0$ if necessary,
\[
 \|R_WU(u)\psi\|\le e^{O(L)}|u|^LL^{(c_0+C')(L+1)}
\]
once $C\ge c_0+C'$. For the $k=4$ target, use $D_U=4u^3Y$ directly on
the ideal orbit.

In the truncated algebra, $U(1)^{\pm1}$ and $V(1)^{\pm1}$ have bounded
$\rho$-norm, by $\int\|Y\|_\rho=O(1)$, the assumed accuracy, and the
geometric series. Differentiation at $u=1$ multiplies degree by at most $L$,
so
\[
 \sum_\ell\|D_{V,\ell}-D_{U,\ell}\|_\rho=O(L^{1-2L}).
\]
Replacing every word by its right-nested bracket multiplies a homogeneous
Lie polynomial of degree $\ell$ by $\ell$. Indeed, if $d$ denotes this
replacement, the Jacobi identity gives $d(AB)=[A,d(B)]$ for Lie $A$ and
nonempty $B$, and induction on $[A,B]$ proves the assertion. Hence
\eqref{eq:old7.2} bounds the action of the degree-$\ell$ difference on
$U(u)\psi$ by its weighted norm times
$\rho^{-\ell}e^{O(L)}L^{C'\ell}$. Integrating
\[
 (V^{-1}U)'=V^{-1}(D_U-D_V)U
\]
from $0$ to $s$ proves the claim when
$C>c_0+C'+D+2$ is sufficiently large in terms of $A$.
\end{proof}

% Source component: app_moments.tex

\section{Auxiliary moment and circuit bounds}\label{app:moments}

Equation~\eqref{eq:old9.6} controls the product formula, and
\eqref{eq:old9.7} bounds the components outside the specified input subspaces for the pulses. We first
finish the circuit proof, then prove these estimates from initial
averaging and short-time propagation.

\subsection{Circuit error and resources}

\begin{proof}[Proof of Proposition~\ref{prop:old9.1}]
The ideal commutator preserves widths and the auxiliary vacuum, and
commutes with the paired basis change. Each ideal step therefore
satisfies Lemma~\ref{lem:old9.5}; its finite-dimensional invariant space
suffices for Lemma~\ref{lem:old7.4}. Choose the pulse-count bound $h$,
then $B$, then $C_2$ so Algorithm~\ref{alg:old7} meets~\eqref{eq:old7.2}
for all retained times. The parity average restricting contractions
to $[j]$ satisfies the same condition: its summands are the single-pair
case of~\eqref{eq:old8.4} with $D=s$ and a diagonal sign.
Since $s/D\le L^{O(1)}$, its $k=1$ implementation adds polynomially
many padded calls.

For a group of width $w$,
\[
 \operatorname{Tr}[(\Pi(M_aT_RM_a^\dagger))^{2L}]
 \ge (w/r)^{2L}I,\qquad
 \operatorname{Tr}(Z^{2L})\ge\|Z\|^{2L}.
\]
The first operator is scalar on each shape; evaluating the first
diagonal entry on a highest-weight vector and using convexity proves
the bound, also for a dual entry $-w/r$. Markov's inequality and
\eqref{eq:old9.7} bound the norm of components with any group width
$>rL^{C_*}$ or $\|Z\|>L^{C_*}$ by
$e^{O(L)}L^{O_{c_0}(L)-C_*L}$. On the complement, each group has at
most $2r^2L^{C_*}\le b^2$ letters and its normalized pulse matrix
has norm at most $1/2$, since $q=\lceil2L^{C_*}\rceil$ and $|t|\le1$.

Let $\Pi_{\rm good}$ project onto these length and matrix-norm bounds
in the pulse coordinate basis. This projector is used only in the
analysis; the circuit computes just the length flag. Each $R_b$ is
unitary on the entire register space, so~\eqref{eq:exceptional} bounds its extra error off
the good subspace by $2\|(I-\Pi_{\rm good})\psi\|$. The pulse preserves
group lengths, allowing the flags to be uncomputed.

For every scalar quadrature, its commutator with a pulse is bounded
by $O(sr)$ using~\eqref{eq:old9.3}. Integration gives
$\|q\psi\|+\|p\psi\|\le e^{O(L)}$. On $4sr$ axes,
Lemma~\ref{lem:old10.6} therefore gives coordinate-change error
$e^{-C_1L+O(L)}$. Cell centers perturb a group matrix by
$O(\sqrt r e^{-C_1L})$ in Frobenius norm, and its tensor power by at
most $sr$ times that. Round with real diagonal and conjugate-paired
off-diagonal entries. The norm margin $1/2$ ensures that every digital
matrix in a cell meeting the good region is Hermitian of norm $\le1$.
The cell-averaging map is a contraction, so it does not increase the norm of the component outside the specified subspace. Times, coordinates, and grid generators have size $e^{O(L)}$;
thus $O(L)$ fractional bits and sufficiently large precision constants
make the sum of errors at most $e^{-AL}$ by~\eqref{eq:composition}.
The estimates are uniform in time controls and reference systems.

For $K\ge s$, processing all groups costs
$gb^2=srL^{O(1)}\le2KL^{O(1)}$. For $K<s$, $r=1$. Store nonzero
auxiliary-mode labels and addresses in a sorted table of capacity $hK$,
using zero for the vacuum. For each pulse, form the union of the stored addresses and the at most $K$ occupied addresses, initialize the additional entries to zero, apply the pulse, and remove zero entries.
The occupied addresses and unselected modes are unchanged, so the
union can be recovered and the update reversed; overflow acts trivially.
Starting empty adds at most $K$ entries per pulse, hence $hK$ slots
suffice. Seeds, Walsh transforms, routing, and arithmetic cost
$KL^{O(1)}$ in both regimes. Finally,
$r\le2\max(1,K/D)$ gives~\eqref{eq:old9.1}.
\end{proof}

\subsection{Initial moments}

\begin{lemma}[Initial auxiliary moments]\label{lem:old9.6}
Use~\eqref{eq:old9.2}. Let $\psi_0$ be~\eqref{eq:design-input} for unit
set-$0$ data of lengths $\le sr$, widths $\le s$, and a $4m$-design
of error $e^{-CmL}$, with sufficiently large $C$.
Let $P$ be a product of $d\le m+1$ operator-valued matrices $T_R$, quadratures
$\mathsf Q_a,\mathsf P_a$, and their adjoints. Allow nested pinchings
$\Pi$ on consecutive subproducts and fixed seed-independent numerical
matrices. Each numerical matrix partially permutes the set index and
is a tensor product of group and position contractions on each
transition. Within each pinching, at most one data factor lies outside
its inner pinchings. If $u$ data factors lie outside all pinchings, then
\begin{equation}\label{eq:old9.8}
 \mathcal E(P)=(P_{ij}\psi_0)_{ij},\qquad
 \|\mathcal E(P)\|^2
 =\langle\psi_0,\operatorname{Tr}(P^\dagger P)\psi_0\rangle
 \le2s(C_0d)^{C_0d}g^{2u}
\end{equation}
for an absolute $C_0$, with $0^0=1$ and Hilbert-space sum norm over
alphabet entries. The operators and $\Pi$ are those of
Section~\ref{def:old9.2}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:old9.6}]
The empty product is immediate. For Haar averaging, fix the set indices
($2^{O(d)}$ choices) and
let $T^{(1)},\ldots,T^{(b)}$ be the data factors. For $b\ge1$ define
the operator-valued moment (omit this data estimate when $b=0$)
\[
 M_{i,k}=\mathbb E_{U\sim\mathrm{Haar}}
       \left[\prod_{j=1}^{b}T^{(j)}(U)_{i_jk_j}\right]
       \in\mathcal B(\mathcal H_{\rm data}),\qquad i,k\in[s]^b.
\]
Here $T^{(j)}(U)=UT^{(j)}U^\dagger$ on the fixed set block, in the
original product order. Both choices of $T_R$ transform this way, so
the moment commutes with $U^{\otimes b}$ on alphabet indices. Put
$|\pi|=b-\#\operatorname{cycles}(\pi)$.
Schur--Weyl duality~\eqref{eq:old2.2} and disjoint sets $I_j\subseteq[s]$
of size $a=\lfloor s/b\rfloor\ge s/(2b)$ give
\begin{equation}
 M_{i,k}=\sum_{\sigma\in S_b}c_\sigma\prod_j\delta_{i_j,k_{\sigma(j)}},\qquad
 c_\pi=a^{-b}\sum_{\substack{i_j\in I_j\\k_{\pi(j)}=i_j}}M_{i,k}.\label{eq:old9.11}
\end{equation}
Disjointness isolates the operator coefficient $c_\pi$. We claim
$\|c_\pi\|\le(Cb)^{Cb}r^{-|\pi|}$ on the permitted data subspace.

Replace data factors by $S=rT_R$. In cycle order, a singleton costs $sr$. For a cycle of length $l\ge2$, compression to the prescribed indices and Cauchy--Schwarz give
\[
 \|\operatorname{Tr}(S_1\cdots S_l)\|
 \le\|\operatorname{Tr}(S_1S_1^\dagger)\|^{1/2}
 \left(\prod_{1<j<l}\|S_j\|\right)
 \|\operatorname{Tr}(S_l^\dagger S_l)\|^{1/2}
 \le3s^2r(Cs)^{l-2},
\]
using Lemma~\ref{lem:old8.2}. Reordering entries uses
$[S_{ij},S_{kl}]=\delta_{il}S_{kj}-\delta_{kj}S_{il}$; different words commute. Disjointness allows corrections only on consecutive edges of one cycle, shortening it and freeing one index at cost $a\le s$. Recursion costs at most $\prod_{l\le b}(1+2l^2)$. The unnormalized sum is therefore bounded by $(Cb)^{Cb}s^br^{b-|\pi|}$; division by $(ar)^b$ gives the claim.

Move annihilation parts of quadratures rightwards. The creation operators annihilate the vacuum bra, and \eqref{eq:old9.3} pairs opposite orientations with reversed endpoints and weight $1/r$. Thus auxiliary contractions give endpoint permutations $\nu$ weighted by $r^{-|\nu|}$, with additional group equalities and total multiplicity $(Cd)^{Cd}$.

Closing entries onto themselves leaves one position loop. Reconnection by $\pi,\nu$ adds at most $|\pi|+|\nu|$ loops; each traces contractions, so after permutation weights the position sum costs at most $r$. For group indices, delete data edges and identify endpoints of auxiliary edges and pinchings. Each pinched interval remains connected, since at most one edge outside its inner pinchings was deleted. At most $2u+1$ components remain; endpoint matchings identify further vertices and give even degrees. Follow an Euler tour and transpose numerical factors on backward edges.
Insert shared independent diagonal sign matrices in pairs to enforce
repeated-vertex equalities. Each resulting index sum is an average of
traces of products of operator-norm contractions on $\mathbb C^g$;
its magnitude is at most $g$. Thus all components contribute at most
$rg^{2u+1}=sg^{2u}$.

For the design, realize pinchings by averaging group signs, then combine consecutive numerical factors. The remaining index expansion has coefficient sum $e^{O(mL)}$. Its data degree is at most $4m$, so increasing the design precision constant absorbs the error in \eqref{eq:old9.8}.
\end{proof}

\subsection{Propagation through short pulses}\label{lem:moment-propagation}

\begin{proof}[Proof of Lemma~\ref{lem:old9.5}]
We reduce both estimates to traces of short matrix products.
During a pulse let $T'=M_aT_RM_a^\dagger$ and let $X'$ be conjugate
to $X$ in~\eqref{eq:old9.4}. Matrix-unit relations and
$[\mathsf Q_{uv},\mathsf P_{ij}^\dagger]=i\delta_{ui}\delta_{vj}/r$,
$[\mathsf Q_{uv},\mathsf P_{ij}]=0$ give
\begin{equation}\label{eq:old9.9}
 \begin{split}
 T'(t)&=e^{-itZ}T'e^{itZ},\qquad X(t)=X,\\
 X'(t)&=X'\mp\overline\lambda\int_0^t(\Pi T'(v))_{10}\,dv.
 \end{split}
\end{equation}
The signs correspond to $X=\mathsf Q_a,\mathsf P_a$; $10$ selects the
$(1,0)$ block. Differentiating verifies $i[H,\cdot]$, with $Z$ fixed.
A derivative replaces a data factor by its commutator with $Z$, or a
quadrature by a pinched data factor. Thus a length-$l$ commutator is
$r$ times at most $C^ll!$ traces of degree $O(l+1)$, of the form in
Lemma~\ref{lem:old9.6}, with at most one unpinched data factor.
The same property holds for $\operatorname{Tr}(Y^{2L})$, including
after removing an outer pinching.

\emph{Two approximation estimates.}
Choose $R_0=L^{C_1}$ with sufficiently large fixed $C_1$.
Weight a monomial of degree $d$ with $u$ unpinched data factors by
$R_0^dg^u$; denote the sum of weighted absolute coefficients by
$|\cdot|_*$. Truncate products above degree $m$. For a Heisenberg-evolved
matrix $F$, let $\widehat F$ be the polynomial obtained by applying
this truncation to~\eqref{eq:old9.9} at each pulse. We will show
\[
 |\widehat T_R|_*\le2R_0g,\qquad
 |\widehat X|_*\le2R_0,\qquad
 \delta(F)\le e^{O((h+1)L)}R_0^{-m/2},
\]
where, for the expressions $P$ of Lemma~\ref{lem:old9.6},
\[
 \delta(F)=\sup_{|P|_*\le1}
 \|F\mathcal E(P)-\mathcal E([\widehat F P]_{\le m})\|.
\]
We also use the crude bound $e^{O_c(jL)}$ for any product of $j\le cL$
scalar quadratures on the evolved state, proved below.

These estimates imply the desired trace bounds. For a pulled-back
trace $A$ of degree $d=O(L)$, put $v=A\psi_0$ and
$w=\widehat A\psi_0$. Replace the ket factors in
$\langle v,v-w\rangle$ from right to left. Each term is
$\langle B^\dagger v,F\widehat P\psi_0-\widehat{FP}\psi_0\rangle$.
The single-factor approximation error bounds the second factor with suffix weight $e^{O(dL)}$;
the bound on products of quadratures controls the first by $e^{O(dL)}$, since
all exact factors share one physical conjugation and data commute
with quadratures. There are $e^{O(dL)}$ terms, so
\[
 |\langle v,v-w\rangle|
 \le e^{O((h+d+1)L)}R_0^{-m/2}=o(1).
\]
Retaining the pinchings, Lemma~\ref{lem:old9.6} and
$\|\operatorname{Tr}(B)\psi_0\|\le\sqrt{2s}\|\mathcal E(B)\|$
give $\|w\|\le e^{O(L)}(2R_0)^d$. Hence
$\|v\|^2\le\|v\|\|w\|+o(1)$ proves~\eqref{eq:old9.6} and
\eqref{eq:old9.7}, after summing the traces.

\emph{Coefficient and approximation error bounds.}
Lemma~\ref{lem:old9.6} gives
$\|\mathcal E(P)\|\le e^{O(L)}R_0^{d/2}g^u$ for a monomial of
degree $d$. The weighted norm is submultiplicative, and pinching a
single unpinched data factor saves a factor $g$.
Equation~\eqref{eq:old9.9} sends the maximum of
$|\widehat T_R|_*/g$ and the quadrature norms from $v$ to at most
$(1+|t|)ve^{4|t|v}$ per pulse. Taking $B$ so
$hL^{-B}R_0\ll1$ bounds this maximum by $2R_0$ throughout.

Initially, only terms truncated at degree $m$ contribute to the approximation error,
and the preceding monomial estimate gives
$\delta(F)\le e^{O(L)}R_0^{-m/2}$. Propagate this by
\begin{equation}\label{eq:old9.10}
 \begin{split}
 \delta(AB)&\le\|A\|\delta(B)+|\widehat B|_*\delta(A),\\
 \delta(\Pi A)&\le g\delta(A),\qquad
 \delta(e^{itZ})\le |t|e^{|t||\widehat Z|_*}\delta(Z).
 \end{split}
\end{equation}
For the first inequality insert $A\mathcal E(\widehat BP)$; for the
second sum diagonal blocks; for the third differentiate
$e^{i(t-v)Z}\mathcal E(e^{iv\widehat Z}P)$.
In~\eqref{eq:old9.9}, apply the right exponential before the left,
so only bounded data matrices and contractions multiply errors.
Their bounds are $e^{O(L)}$, giving the stated approximation error after $h$ pulses.

Finally, for scalar quadratures set
$M_j=\max\|D_1\cdots D_j\psi\|$, $M_0=1$.
Vacuum pairings initially give $M_j\le e^{O(jL)}$.
Since $[D_i,H]$ is bounded data commuting with quadratures, its upper
derivative in absolute time is at most $je^{O(L)}M_{j-1}$.
Integration preserves this bound and completes the proof.
\end{proof}

% Source component: app_positive.tex

\section{Reduction to collective swap evolutions}\label{app:positive}

\begin{proposition}[Reduction to collective swap evolutions]\label{prop:oldA.1}
For positive integers $K,j,D$ with $j\le D$, $K,D\le e^{O(L)}$, and fixed $A>0$, the controlled
evolution $e^{-ixH_\pm/D}$ on two words over $[j]$ of lengths $\le K$
and Schur--Weyl widths $\le D$, with retained $x\in[-1,1]$, has error
$e^{-AL}$ using $KL^{O(1)}$ other gates and calls to
$\mathcal H_+(b^2,b,b)$ of~\eqref{eq:old1.6}. Their dimensions satisfy
$\sum b^2\le KL^{O(1)}$ and $\max b\le\max(1,K/D)L^{O(1)}$.
Each call requires error $e^{-A'L}$ for sufficiently large fixed $A'$.
All errors include ancillary registers.
\end{proposition}
\begin{proof}
Replace the Gaussian auxiliaries in Algorithm~\ref{alg:old7} by exterior
powers. The proof of Proposition~\ref{prop:old9.1} then applies once we
verify the vacuum identity, group pulses, and moment estimates.

\emph{Vacuum identity.}
For each auxiliary label and group use $r$ copies of
$\bigwedge^r\mathbb C^{2r}$, initialized in the normalized alternating
tensor of set-$1$ letters. Let $C_a$ sum their $E^{\mathsf T}/r$
blocks, with $(1,0)$ block $F_a$. Use pulses
\[
 H=J_R(M^\dagger C_aM),\qquad M=D_\theta M_a,\qquad
 D_\theta=I_s\oplus e^{i\theta}I_s,\quad
 \theta\in\tfrac\pi2\{0,1,2,3\}.
\]
Fourier summation isolates the cross blocks. An $F_a$ entry moves an
occupied letter to an empty row; its adjoint annihilates the initial
state and reverses only a matching move. The $r$ copies and scale
$r^{-2}$ give exactly the contractions in Lemma~\ref{lem:old9.3}.

\emph{Group pulses.}
In basis $M$ the coupling is $H_+/r$ or $-H_-/r$. The exterior
complement $\star|I\rangle=\sgn(I,I^c)|I^c\rangle$ satisfies
$\star E_{uv}\star^\dagger=\delta_{uv}I-E_{vu}$, by differentiating
$(Av)\wedge(Aw)=\det(A)(v\wedge w)$. Thus $\star^{\otimes r}$ changes
$-H_-/r$ to $H_+/r-n_gI$, where $n_g$ is the data length in the group.
Apply the required phase $e^{itn_g}$ before uncomputing $n_g$, since
\[
 e^{-it(H_+/r-n_gI)}=e^{itn_g}e^{-itH_+/r}.
\]
Complements cost $r^2L^{O(1)}$ per group by~\eqref{eq:old4.3}.
The alternating spaces are preserved and have width at most $r$.
Use $\mathcal H_+(b^2,b,b)$ with $O(b/r)$ subdivisions, retaining
sparse storage when $r=1$.

\emph{Moment estimates.}
For auxiliary entries $e_1,\ldots,e_v$, group indices with the same
auxiliary label and group into classes $\gamma$, preserving order.
Their scalar expectation in the alternating tensors is
\[
 \begin{aligned}
 &[t_1\cdots t_v]\prod_\gamma
 \det\!\left(\left[\prod_{i\in\gamma}e^{t_i e_i/r}\right]_{11}\right)^r\\
 &\qquad=[t_1\cdots t_v]\exp\!\left(r\sum_\gamma
 \Tr\log\left[\prod_{i\in\gamma}e^{t_i e_i/r}\right]_{11}\right).
 \end{aligned}
\]
Each trace identifies a cycle in a group. One factor $r$ per cycle
and $1/r$ per entry give $r^{-|\nu|}$, with at most $(Cv)^{Cv}$ orders
and cuts, proving the auxiliary estimate used in Lemma~\ref{lem:old9.6}.

For propagation write $T'=MT_RM^\dagger$, $C=C_a$, and
$K'=\Pi T'+C$. Matrix-unit relations give
\[
 \dot T'=-i[C,T'],\qquad \dot C=-i[\Pi T',C].
\]
These preserve the number of unpinched data factors. Since $\Pi C=C$
and $\Pi[C,T']=[C,\Pi T']$, $K'$ is constant. With $U=e^{-itK'}$,
differentiation verifies
\[
 C(t)=UCU^\dagger,\qquad
 T'(t)=Ue^{it\Pi T'}T'e^{-it\Pi T'}U^\dagger.
\]
A weighted coefficient bound $v$ grows by at most $e^{6|t|v}$.
Apply~\eqref{eq:old9.10} to $K',\Pi T'$; Lemma~\ref{lem:old8.2}
gives exact norms $e^{O(L)}$ and crude product bounds. This proves
\eqref{eq:old9.6} and the data part of~\eqref{eq:old9.7}.
The width and resource argument of Proposition~\ref{prop:old9.1}
now completes the reduction.
\end{proof}

\begin{corollary}[Gate bounds from collective swap simulation]\label{cor:old1.6}
Fix $p\ge2$. Suppose that for every $a\ge2$ and $0<\delta<1/2$, the
swap evolution controlled by the encoded time $\mathcal H_+(a^2,a,a)$
of~\eqref{eq:old1.6} has a uniform circuit using
$O(a^p\polylog(a/\delta))$ gates and error $\delta$, including workspace,
on the subspace specified by its width and length bounds. Then all three bounds in
Theorem~\ref{thm:main} hold with $p$ in place of $\tau$ in the circuit
model of Definition~\ref{def:circuit-model}.
\end{corollary}
\begin{proof}
Use the alternative reduction in Proposition~\ref{prop:old4.1} with
weight $G_p(m,w)=m\min(w,\sqrt m)^{p-2}$. Direct Fourier calls have
total weight at most $G_p/2$, and
$\sum a^p\le(\max a)^{p-2}\sum a^2\le G_pL^{O(1)}$.
There are no additional Fourier calls from segmentation, so the tree
and error analysis of Section~\ref{sec:complexity} applies also for
$p=2$. The one-letter-alphabet case is a scalar phase determined by
the retained lengths.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\end{document}